\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{lmodern}
\fi
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[expansion=false]{microtype}
\usepackage[dvipsnames]{xcolor}
\usepackage{booktabs,enumitem,array}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\usepackage[hyphens]{url}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,pdfauthor={Santiago Pineda Montoya},bookmarksnumbered=true,pdflang={en}]{hyperref}
\newcommand{\namedref}[2]{\hyperref[#2]{#1~\ref*{#2}}}
\newtheorem{central}{Theorem}

\newtheorem{centralcor}[central]{Corollary}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\W}{\mathrm W}
\newcommand{\ord}{\operatorname{ord}}

\allowdisplaybreaks[3]
\author{Santiago Pineda Montoya}
\address{Departamento de Matem\'aticas, Facultad de Ciencias, Universidad Nacional de Colombia, Medell\'in 050034, Colombia}
\email{sapinedamo@unal.edu.co}
\urladdr{\href{https://orcid.org/0000-0001-5736-6634}{ORCID 0000-0001-5736-6634}}
\date{December 16, 2026}
\title[Sparse coordinates in the Witt method]{Excess multiplicities and sparse coordinates\\ in a conditional rational \(abc\) bound}
\hypersetup{pdftitle={Excess multiplicities and sparse coordinates in a conditional rational abc bound},bookmarksdepth=2}
\numberwithin{equation}{section}
\begin{document}
\begin{abstract}
Let $a,b$ be coprime positive integers, $c=a+b$ and $R$ the
product of the distinct primes dividing $abc$.
We give an elementary factorization that charges the excess of each
valuation over one. Among $r$ exponent coordinates we can omit
$\theta r$ up to an absolute error smaller than five, with
$0.22736813<\theta<0.22736814$, while preserving a common lower
bound for the three integers. We combine this construction with
sixteen simultaneous reflections in a count of local Witt forms.
Assume the specified binary elimination and general arithmetic
vanishing inputs of Alp\"oge, Anonymous and Claude.
Writing $T_3(x)=2^{2^{2^x}}$, we obtain
$c<\max\{T_3(525.495),R^{42/41}\}$.
For integer $j\ge10$ and exponent $j/(j-1)$ we give a uniform
tower argument with leading coefficient $6\cdot1.267824/\log 2$.
A separate radical calculation allows equality at the critical
slope for diagonal curves with zero coefficient correction.
\end{abstract}
\maketitle
\setcounter{tocdepth}{1}
\tableofcontents

\section{Introduction}
\subsection{Which threshold is being compared?}
Write $\log$ for the natural logarithm. Let $a,b$ be positive
integers with $\gcd(a,b)=1$, put $c=a+b$, and set
\[
 H=\log c,\qquad
 \operatorname{rad}(x)=\prod_{p\mid x,\ p\ {\rm prime}}p
 \quad (x\in\mathbb Z_{>0}),\qquad R=\operatorname{rad}(abc).
\]
Define $T_0(u)=u$ and $T_{h+1}(u)=2^{T_h(u)}$ for real $u$ and
integers $h\ge0$. A threshold at index $j\ge2$ is useful here if
it bounds $c$ whenever $\log R\le(1-1/j)H$, including equality.

The rational statement of Alp\"oge, Anonymous and Claude
\cite[lines 15--18, 28--30 and 40]{AAC} gives
\[
 c\le T_3(12n+90)R^{1+1/(n+1)}\qquad(n=0,1,\ldots).
\]
At the matching exponent $n=j-2$ the radical term can already
equal $c$. This explains the distinction between a product and a
strict maximum. Sutherland's checks \cite{MIT} concern the original
statement. We use specific intermediate implications in a pinned
copy of the source \cite{AACcode} and state the inputs explicitly.
The resulting height estimates are conditional. In particular the
formal checks for the original statement do not cover the changes here.

The reflected count of \cite[Theorems~49.1 and~53.1]{PM} builds
on the substitution estimates of OpenAI \cite[Lemma~2.2 and
Proposition~3.1]{OA} and the common energy cutoff of
Yao \cite[Proposition~3.1]{Yao}. We treat the square separately
and allow the three charts to spend different amounts of the order
budget before multiplying the forms. The arithmetic improvement
comes from separating the largest allowed exponent from the number
of factors needed for a given triple.

\subsection{Main results}
For an integer $r\ge2$ write $\lfloor x\rfloor$ for the largest
integer at most $x$ and put
\[
 t_e^*=\left\lfloor\frac{r-1}{r-e}\right\rfloor,\qquad
 \pi_e=\min\left\{\frac12,\frac{2}{r+1}
                  \left(\frac{r-1}{t_e^*}-(r-e)\right)\right\}
 \quad(2\le e<r).
\]
Define $D_r=1+\lfloor\sum_{e=2}^{r-1}\pi_e\rfloor$ and
$\theta=3/16+\sum_{h=2}^{\infty}1/(h^2(h+1)^2)$. Put
$(x_0,x_1,x_2)=(a,b,c)$.
\begin{central}[Common deletion of exponent coordinates]\label{main:deletion}
For every such triple and every integer $r\ge2$ there exist a set
$E\subseteq\{2,\ldots,r\}$, positive integers $w_i$ and pairwise
coprime positive integers $u_{i,e}$ indexed by $0\le i\le2$, $e\in E$,
with
\begin{align*}
 |E|&=r-D_r,\qquad x_i=w_i\prod_{e\in E}u_{i,e}^{\,e},\\
 \sum_{i=0}^2\sum_{e\in E}(e-1)\log u_{i,e}
 &\ge\frac{r-1}{r+1}\big(\log(abc)-\log R\big),\\
 |D_r-\theta r|&<5,\qquad 0.22736813<\theta=\pi^2/3-49/16<0.22736814 .
\end{align*}
\end{central}
The proof in Section~\ref{sec:density} combines a single shifted
lattice for all primes with a bounded variation estimate.
The set $E$ may depend on the triple. The number of retained indices
depends only on $r$.

\paragraph{Local orders.}
Fix an odd prime $p$, an algebraically closed field of characteristic
$p$ and an integer $s\ge2$. A $p$-typical Witt vector of length $s$ has
slots $0,\ldots,s-1$. Its operations come from the integral polynomials
for which the ghosts $\sum_{i=0}^h p^i X_i^{p^{h-i}}$ add and multiply
componentwise, reduced afterwards to the field. Give slot $i$ weight
$p^i$ and energy $ip^i$. Add these quantities over the factors of each
monomial. A form is homogeneous for weight. Its energy is the largest
energy of its monomials. A chart $\Gamma$ is an invertible Witt-linear
map from a pair of new vectors to the original pair. For a form $F$
put $F_\Gamma(X,Y)=F(\Gamma(X,Y))$. Write $\ord_X$ for least weight in
$X$ and $v_{G_0}$ for least exponent of $G_0$ in the monomials of a
polynomial, with value $+\infty$ on zero. Use independent vectors
$G,X,Y$.

\begin{central}[Orders from sixteen simultaneous reflections]\label{main:orders}
Take three charts whose inverse first rows reduce to pairwise distinct
lines on the base slots. Choose one of the following triples and set
$L=\log s+\beta$.
\[
 (\beta,\rho,a_*)\in
 \{(2.700,1.267824,1.064),(2.754,1.2681443,1.074)\}.
\]
For an integer $D>0$ assume either
\[
 s\ge10^5,\quad D\ge3s^6p^{s-1},
 \qquad\text{or}\qquad
 s\ge10^{10},\quad D=Np^{s-1},\quad 3\mid N,\quad 24sL\le10^{-6}N
\]
with positive integral $N$ in the second case. There is a nonzero form
$F$ of weight $D$ and energy at most $1.019sD/L$ such that in every
chart
\[
 \ord_X F_\Gamma\ge\frac{D}{2}\left(1-\frac{a_*}{L}\right),\qquad
 v_{G_0}F_\Gamma(G^n,Y)\ge\frac{(n-1)D}{2}
                     \left(1-\frac{\rho}{L}\right)\quad(n\ge2).
\]
\end{central}
The proof in Section~\ref{sec:alt-square} does not prescribe a
nonzero evaluation. This is sufficient because we use elimination.

\paragraph{Arithmetic thresholds.}
Call a real number $U$ \emph{admissible at $j$} if every such triple
satisfies
\begin{equation}\label{eq:admit}
 c<\max\{T_3(U),R^{j/(j-1)}\}.
\end{equation}
We use the following hypotheses for the global statements.
We assume binary elimination in Section~\ref{sec:aac-extract}
and general arithmetic vanishing in Section~\ref{sec:aac-transfer},
including its application to arbitrary finite coordinate sets.
We call these two inputs the \emph{transfer hypotheses}. We prove
the derivative estimate and the certificate membership implication
in Lemmas~\ref{lem:aac-derivative} and~\ref{lem:aac-membership}.
The original scalar input in Section~\ref{sec:aac-extract} gives a separate comparison in Corollary~\ref{main:independent}.
\begin{central}[Conditional rational threshold]\label{main:height}
Under the transfer hypotheses the following choices are admissible.
For every integer $j\ge10$ one may take
\[
 U_*(j)=\frac{6\cdot1.267824}{\log 2}j+3\log_2 j+
           \log_2(3.14\cdot10^{12}j+4.60\cdot10^{14}).
\]
For the smaller indices and at the indicated larger indices one may take
\[
\begin{array}{c|rrrrrrrr}
 j&2&3&4&5&6&7&8&9\\\hline
 U&106&107&108&112&123&135&147&158\\[2pt]
 j&10&12&20&31&42&50&100\\\hline
 U&169&191&281&404&525.495&615&1167
\end{array}
\]
With all exponent coordinates retained, $525.867$ is admissible at $42$.
\end{central}
See Theorems~\ref{thm:newuniform} and~\ref{thm:finite} and
Proposition~\ref{prop:small}. In particular $R\le c^{41/42}$
implies $c<T_3(525.495)$ under the transfer hypotheses.

For nonzero rational numbers $A,B$ and integers $n_1,n_2\ge2$
put $n_3=\operatorname{lcm}(n_1,n_2)$ and
$\sigma=\sum_{i=1}^3 1/n_i$. For a prime $p$, write $v_p$ for
the exponent in the numerator less that in the denominator.
Let $\mathcal S$ be the set of primes at which at least one of
$n_1\mid v_p(A)$, $n_2\mid v_p(B)$ fails and put
$E_0=\sum_{p\in\mathcal S}\log p$.
\begin{centralcor}[Diagonal curves]\label{main:curve}
Let $x,y\in\mathbb Q^\times$ satisfy $Ax^{n_1}+By^{n_2}=1$.
Write $Ax^{n_1}=u/w$ in lowest terms with $w>0$ and set
$C_{\max}=\max\{|u|,|w-u|,w\}$. For any admissible $U$ at $j$,
\begin{align*}
 \sigma<1-1/j\quad &\Longrightarrow\quad
 C_{\max}<\max\{T_3(U),\exp(E_0/(1-1/j-\sigma))\},\\
 \sigma=1-1/j,\ E_0=0\quad &\Longrightarrow\quad C_{\max}<T_3(U).
\end{align*}
\end{centralcor}
Theorem~\ref{thm:curve} proves a sharper form by retaining valuation
classes. Its radical calculation is elementary. Applying the values
from Theorem~\ref{main:height} requires the transfer hypotheses.

\begin{centralcor}[Original scalar cost]\label{main:independent}
Assume binary elimination and the original scalar input in
Section~\ref{sec:aac-extract}. As $\delta\downarrow0$,
$\log R\le(1-\delta)\log c$ implies
\[
 c<T_3\left(\frac{6\cdot1.267824}{\log 2}\,\delta^{-1}
                     +4\log_2(1/\delta)+O(1)\right).
\]
\end{centralcor}
This follows from the second row of Corollary~\ref{cor:asym}.
The two scalar comparisons there use neither deletion nor the revised
vanishing argument. The pointwise table in Theorem~\ref{main:height}
retains the hypotheses stated above.

\subsection{Organization and notation}
Section~\ref{sec:aac-extract} fixes the normalized weights, the
derivative and the height recursion. Section~\ref{sec:sharper}
records the first small-weight calculation. Sections~\ref{sec:fourpairs}
and~\ref{sec:alt-square} develop the local counts. Sections~\ref{sec:excess}
and~\ref{sec:thinning} change the arithmetic step.
Sections~\ref{sec:synth} and~\ref{sec:curves} give the final costs
and the application. The letters for the triple and its height
are reserved in arithmetic statements. In the two sections devoted
to local counts all parameters are local to the specified chart
calculation. The final substitution is made explicitly in
Section~\ref{sec:synth}.
\section{Proof strategy and dependencies}\label{sec:strategy}
We convert local order bounds into an elimination certificate, allowing
the square and the higher powers to have different losses. The arithmetic
step uses only excess multiplicities. Deletion takes effect after
construction of the certificate, so that the exponent cutoff stays fixed.
The diagonal application uses only \eqref{eq:admit}.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,
  box/.style={draw=black!60,rounded corners=2pt,align=center,font=\small,inner sep=4pt,
              text width=39mm,minimum height=12mm},
  src/.style={box,draw=citeblue,dashed},hyp/.style={box,draw=linkred},
  key/.style={box,draw=black!70,thick,fill=black!5},
  arr/.style={->,thin},ext/.style={->,dashed,citeblue},maj/.style={->,thick,black!65}]
\node[src] (local) at (-5,0) {Substitution and rank\\\cite{PM,OA,Yao}};
\node[src] (lean) at (0,0) {Rational transfer\\\cite{AAC,AACcode}};
\node[box] (count) at (5,0) {Excess multiplicity\\Lemma~\ref{lem:excess-integer}};
\node[box] (four) at (-5,-2) {Four reflections\\Props.~\ref{prop:fourpairs}, \ref{prop:fourfloor}};
\node[hyp] (jet) at (0,-2) {Binary elimination\\\S\ref{sec:aac-extract}};
\node[key] (del) at (5,-2) {Theorem~\ref{main:deletion}\\Lemma~\ref{lem:thin}, Prop.~\ref{prop:density}};
\node[box] (eight) at (-5,-4) {Cyclic orders\\Props.~\ref{prop:asymmetric}, \ref{prop:alt-square}};
\node[box] (cert) at (0,-4) {Jets and certificate\\Lemmas~\ref{lem:aac-derivative}, \ref{lem:aac-hybrid}};
\node[hyp] (transfer) at (5,-4) {Arithmetic vanishing\\\S\ref{sec:aac-transfer}};
\node[box] (mesh) at (-5,-6) {Theorem~\ref{main:orders}\\Cor.~\ref{cor:alt-mesh}};
\node[box] (strong) at (0,-6) {Lemmas~\ref{lem:aac-membership}, \ref{lem:aac-two-rows}\\Theorem~\ref{thm:excess}};
\node[box] (special) at (5,-6) {Specialization\\Theorem~\ref{thm:thin}};
\node[box] (cost) at (0,-8) {Theorems~\ref{thm:newuniform}, \ref{thm:finite}\\Prop.~\ref{prop:small}};
\node[key] (height) at (0,-10) {Theorem~\ref{main:height}\\Rational bound};
\node[box] (rad) at (5,-10) {Radical estimate\\Theorem~\ref{thm:curve}};
\node[key] (app) at (2.5,-12) {Corollary~\ref{main:curve}\\Diagonal curves};
\node[hyp] (old) at (-5,-9.0) {Original scalar input\\\eqref{eq:aac-scalar}};
\node[key] (oldc) at (-5,-11) {Corollaries~\ref{cor:asym}, \ref{main:independent}\\Full scalar cost};
\draw[arr] (old)--(oldc);
\draw[arr] (eight.east) -- (cert.west);
\draw[arr] (cert.north west) -- (-2.5,-3) -- (-7.48,-3) |- (oldc.west);
\draw[ext] (local)--(four);
\draw[ext] (lean)--(jet);
\draw[ext] (lean.east) -- (2.5,0) |- (transfer.west);
\draw[arr] (count)--(del);
\draw[arr] (four)--(eight);
\draw[arr] (eight)--(mesh);
\draw[arr] (jet)--(cert);
\draw[arr] (cert)--(strong);
\draw[arr] (transfer)--(strong);
\draw[arr] (transfer)--(special);
\draw[arr] (strong)--(special);
\draw[maj] (del.east)--++(.36,0) |- (special.east);
\draw[maj] (mesh.south) |- (cost.west);
\draw[maj] (special.south) |- (cost.east);
\draw[maj] (cost)--(height);
\draw[maj] (height)--(app);
\draw[arr] (rad)--(app);
\end{tikzpicture}
\end{center}
Blue dashed arrows identify external inputs. Red outlines identify
the transfer hypotheses. Thin arrows record internal implications.
Heavy arrows trace the main estimates. The original scalar input and general vanishing belong to different branches. The full list uses the strict
threshold before specialization.

\section{Inserting the reflected local form into the rational transfer}
\label{sec:aac-extract}

We distinguish the public target of Alp\"oge, Anonymous and Claude
(AAC) \cite[lines 15--18, 28--30, 40 and 46--47]{AAC} from the
intermediate statements in the fixed revision of \cite{AACcode}.
All module locators below are one-based line numbers in the files
\texttt{Mxxxxx.lean} of \path{Arithmetic/project-11/src/P} at that
revision. The audit \cite{MIT} concerns the original target.
The changes of local form, valuation assignment and coordinate set
below are mathematical deductions conditional on stated inputs.
We make no inference about their formal verification from that audit.

\subsection{The strict threshold}
Let $a,b$ be positive coprime integers, $c=a+b$,
$R=\operatorname{rad}(abc)$ the product of the distinct primes
dividing $abc$, and $H=\log c>0$. Logarithms are natural unless a
base is indicated. Write $T_0(x)=x$ and $T_{i+1}(x)=2^{T_i(x)}$ for
$i\ge0$. For a positive integer $u$ let
$\ell(u)=\lfloor\log_2 u\rfloor+1$. We study the hypothesis
\begin{equation}\label{eq:aac-def}
 0<\delta<1,\qquad \log R\le (1-\delta)H,\qquad
 j=\lceil1/\delta\rceil .
\end{equation}
Then $j\ge2$ and $1/j\le\delta$. The public target
\cite[lines 15--18, 28--30 and 40]{AAC} gives
$c\le T_3(12n+90)R^{1+1/(n+1)}$ for $n\ge0$ integral.
Take $n=j-1$. Since
$(1+1/j)(1-1/j)=1-1/j^2$, division by $c^{1-1/j^2}$ and
raising to the power $j^2$ give $c\le T_3(12j+78)^{j^2}$.

The intermediate strict threshold for an integer $B\ge2$ is the
implication \cite[\texttt{M41697}, lines 104--105]{AACcode}
\begin{equation}\label{eq:aac-threshold}
 B\le H \quad\Longrightarrow\quad
 (1-1/j)H<\log R .
\end{equation}
It forces $H<B$ under \eqref{eq:aac-def}, including $\delta=1/j$.
If $B\le2^J$ for a positive integer $J$ and $J+1\le2^u$ for real $u$,
then $\log 2>1/2$ gives
\begin{equation}\label{eq:aac-tower}
 \log_2 c < 2^J/\log 2 < 2^{J+1}
 \le 2^{2^u},\qquad c<T_3(u).
\end{equation}
In particular $u=\ell(J)$ works because $J$ is integral.

\subsection{The local derivative, elimination and certificate}
Let $s\ge2$, $m=s-1$, and let $r,d,N$ be positive integers with
$2d\le N$. Define
\begin{equation}\label{eq:aac-kappa}
 \kappa=(2s+2)N(2m)!\,(N+1)^{2m},\qquad
 k=(r+2)^3(N+1)+4\kappa+2 .
\end{equation}
For the local statements fix a prime $p>\max\{r,\kappa\}$ and a
field $K$ of characteristic $p$. Write $\W_s(K)$ for the length-$s$
$p$-typical Witt ring. Its slots are indexed by $0\le t\le m$.
The addition and product polynomials are the integral polynomials
for which the ghost components
\[
 \operatorname{gh}_t(X)=\sum_{i=0}^{t}p^i X_i^{p^{t-i}}
\]
add and multiply componentwise over the universal integer polynomial
ring. Specialize their coefficients to $K$ only after this construction.
A slot $t$ has ordinary weight $p^t$ and normalized weight $p^{t-m}$.
On the slot ring $K[X_0,\ldots,X_m,Y_0,\ldots,Y_m]$ let $I$ be a
nonnegative integer multi-index, $|I|_p$ the sum of the ordinary
weights with multiplicities $I$ and $\nu(I)=|I|_p/p^m$.
A weight cap applies to every monomial in the support. Homogeneity
means equality of the specified weights throughout the support.
For two independent increment vectors $T_1,T_2$, write $T^I$ for
the corresponding slot monomial, and put
\[
 \partial^{[I]}Q=[T^I]Q(X+_W T_1,Y+_W T_2).
\]
This coefficient uses Witt addition, including all carries
\cite[\texttt{M36453}, lines 34--47 and 62--78]{AACcode}.

For $v=0,1,2$ use the following maps from new vectors to old ones,
with operations in the Witt ring,
\[
 C_0(U,V)=(U,V),\qquad C_1(U,V)=(V,U),\qquad
 C_2(U,V)=(U-V,V).
\]
The directional order of $Q$ in chart $v$ is the least ordinary
weight in $U$ of a monomial occurring in $Q(C_v(U,V))$.
For independent Witt variables $G,Z,Y$ and $e\ge1$, set
\[
 \lambda_{v,e}(Q)=p^{-m}\operatorname{ord}_{G_0}
                   Q(C_v(G^e Z,Y)).
\]
Here $\operatorname{ord}_{G_0}$ is the least exponent of the
indeterminate $G_0$ in the support. Both orders of zero are $+\infty$.
The factor $p^{-m}$ converts to slot weight units. There is no
division by $e$ in $\lambda_{v,e}$.
The matrices, evaluation and weights are those of
\cite[\texttt{M34780}, lines 14--37 and 106--117]{AACcode}.

\begin{lemma}[AAC derivative estimate]\label{lem:aac-derivative}
For every $Q,I,v,e$ as above one has
\begin{equation}\label{eq:aac-deriv}
 \lambda_{v,e}(\partial^{[I]}Q)
 \ge\lambda_{v,e}(Q)-(e+m+1)\nu(I).
\end{equation}
\end{lemma}
\begin{proof}
We give the argument of \cite[\texttt{M53904}, lines 51--54,
\texttt{M68349}, lines 11--44 and 54--148]{AACcode} for our
charts. In fact the loss $e+m$ suffices. Write $[x]=(x,0,\ldots,0)$.
Multiplication by $[x]$ scales slot $t$ by $x^{p^t}$, as is seen
by taking the ghost components of the proposed product over the
universal integer polynomial ring. There the ghost equations determine
successive slots uniquely, so the identity survives specialization.

Over any algebra of characteristic $p$, the product of two vectors
whose first $i$ and first $j'$ slots respectively vanish has its
first $\min(i+j',s)$ slots zero. To verify this, impose those zero
slots in the universal integer ring. The product of the two $t$th
ghost components is divisible by $p^{i+j'}$. For $0\le t<\min(i+j',s)$ suppose
the product slots of indices $h<t$ have coefficients divisible by $p$.
Their contributions to the $t$th ghost component are divisible by
$p^{h+p^{t-h}}$, hence by $p^{t+1}$. Subtract them to see that $p^t$
times the $t$th product slot has coefficients divisible by $p^{t+1}$.
The induction starts with the empty sum at $t=0$ and gives the claim
after reduction. In particular $([G_0]-G)^{m+1}=0$. Expanding
$(G+([G_0]-G))^{e+m}$ shows that
\[
 [G_0]^{e+m}=G^e D_0
\]
for a Witt vector $D_0$ polynomial in the slots of $G$, since each
nonzero term contains at least $e$ copies of $G$.

Set $S=[G_0]^{e+m}$ and
$(T'_1,T'_2)=C_v^{-1}(T_1,T_2)$. Suppose that $G_0^h$ divides
$Q(C_v(G^e Z,Y))$ for an integer $h\ge0$. Leave $G$ fixed and
replace $Z$ by $Z+D_0T'_1$ and $Y$ by $Y+ST'_2$. In Witt
coordinates the chart now evaluates at
\[
 C_v(G^e Z+ST'_1,Y+ST'_2)=C_v(G^e Z,Y)+S(T_1,T_2).
\]
Divisibility by $G_0^h$ persists because the substitution fixes $G_0$.
Extracting the coefficient of $T^I$ gives
\[
 G_0^h\ \bigm|\ G_0^{(e+m)|I|_p}
            (\partial^{[I]}Q)(C_v(G^e Z,Y)).
\]
Indeed the increment in slot $t$ was scaled by $G_0^{(e+m)p^t}$.
For nonzero substituted $Q$ take the largest possible $h$ and divide
orders by $p^m$. For zero substituted $Q$ every $h$ is allowed, so the
substituted derivative vanishes as well. Weakening the loss by
$\nu(I)\ge0$ gives \eqref{eq:aac-deriv}.
\end{proof}

\paragraph{Elimination input.}
Write $\iota_p(f)=f(X_0^{p^m},Y_0^{p^m})$ for the image of a
binary polynomial $f$ over $K$. If $Q\ne0$ is homogeneous of
normalized weight $N\ge1$, we assume there is a nonzero homogeneous
binary polynomial $f$ of ordinary degree $0\le\eta\le\kappa$ with
\[
 \iota_p(f)\in
 \big(\partial^{[I]}Q\mid\nu(I)\le4m+3\big).
\]
The parentheses denote the ideal in the full slot ring.
This is the dimension-two specialization of
\cite[\texttt{M18430}, lines 5 and 34--39,
\texttt{M85002}, lines 32--40]{AACcode}.
The dimension parameter there is $2$, independently of the
exponent cutoff $r$. Thus the degree bound is \eqref{eq:aac-kappa}
and the index bound is $2(2m)+1+2$. The ideal and the map are
defined in \cite[\texttt{M28689}, line 14,
\texttt{M58801}, line 18]{AACcode}.

\paragraph{The certificate to be constructed.}
Fix a field $K_p$ of characteristic $p$ for each prime $p$. Use
the same family in the certificate and in the general vanishing input
of Section~\ref{sec:aac-transfer}. The source uses
\texttt{w702044 p} in both places
\cite[\texttt{M41697}, lines 48--50, \texttt{M56484}, lines 98--101]{AACcode}.
The local construction works over every field of characteristic $p$. For \emph{each} $p>\max\{r,\kappa\}$ one
needs a binary $f$ over $K_p$ as above with a finite expression
$\iota_p(f)=\sum_i A^{(i)} B^{(i)}$. The multipliers $B^{(i)}$ have normalized
weight at most $\eta$. Each $A^{(i)}$ has normalized weight at most $N$,
weight in either vector separately at most $N-d$, and satisfies
\begin{equation}\label{eq:aac-jet}
 \lambda_{v,e}(\partial^{[I]}A^{(i)})\ge
 (e-1)d-(e+m+1)\big(4m+3+\nu(I)\big)
\end{equation}
for every $I$, all three charts and $1\le e\le r$.
These are exactly the product and jet conditions of
\cite[\texttt{M41697}, lines 36--38 and 48--50,
\texttt{M01690}, lines 15--24]{AACcode}. The local construction below supplies this certificate.

\subsection{The two-row cost and the original arithmetic input}
For the moment let $A_{\rm card}$ be any positive integer at most
$k$ bounding the numbers of coordinates, relations and columns
separately. The full system uses $A_{\rm card}=3r+5$.
Assume $s\le k$ and $2\le k$. For this scalar calculation $X,U,V$
denote positive integers. Define
\begin{align*}
 C&=70 A_{\rm card}, & X&=2000k^8+2, & U&=X^{20},\\
 V&=X^{22Cs+40},&
 z&=2\left\lfloor\sqrt{\ell(6Cs)}\right\rfloor+3, &
 q&=530(84s+94+\max\{s,2000\}).
\end{align*}
Put
\begin{align}
 A_*&=4\cdot2^{C(\ell(s)+1)s^2z^2}
        \big(128s^3z^2(Cs)^4U^4\big)^{Cs},\nonumber\\
 M_*&=(V+1)A_*^2,\qquad
 L_*=\big((100M_*^3)^{200}3^{100s^2}\big)^q,\nonumber\\
 F_*&=(L_*+1)V,\qquad
 B=\big(10^4 k^8(F_*+1)\big)^2+2 .
 \label{eq:aac-cost}
\end{align}
For a check of the parameters, the source takes vector length $s$,
row count $2$, common cardinality cap $A_{\rm card}$ and size $k$
\cite[\texttt{M09223}, lines 38--41]{AACcode}.
The outer substitution multiplies $A_{\rm card}$ by $4\cdot2+2=10$
and takes $1000k^8$ for the inner size. The next factor is
$2\cdot2+3=7$. The base for $U,V$ is therefore $X$ and the exponents
are $4\cdot2+12=20$ and $(4\cdot2+14)Cs+10(2+2)=22Cs+40$.
The square root uses $\ell(6Cs)$ while the exponent in $A_*$
uses $\ell(s)+1$. See \cite[\texttt{M09223}, lines 20--22,
\texttt{M67108}, lines 6--13]{AACcode}. The formula for $L_*$ follows
by substituting $s,M_*$ in \cite[\texttt{M12451}, line 6,
\texttt{M54950}, line 15, \texttt{M69332}, line 6]{AACcode}.
The transfer supplies both size parameters at $B-2$.
Increasing both to $B$ tightens the hypotheses on the scale and
on coefficient heights, so preserves its implication
\cite[\texttt{M38351}, lines 17--26]{AACcode}.

\paragraph{Original scalar input.}
Take $A_{\rm card}=3r+5$, an integer $j\ge2$ and the parameters
of \eqref{eq:aac-kappa}. Suppose $k\ge\max\{3r+5,s,2\}$, the
certificate above holds and
\begin{equation}\label{eq:aac-scalar}
 (N+12s^2+1)jr+6jd\le rd+2djr .
\end{equation}
The original AAC implication gives \eqref{eq:aac-threshold} with
\eqref{eq:aac-cost} for every positive coprime triple as defined
above. This is the specialization of \cite[\texttt{M41697},
lines 94 and 104--108, \texttt{M51623}, lines 28--33]{AACcode} to
the three index sets of sizes $3r+5,3,3r+2$ in
\cite[\texttt{M41697}, lines 15--16]{AACcode}.
We use this implication for the comparisons below.
Sections~\ref{sec:excess} and~\ref{sec:thinning} state the general
vanishing input, prove the certificate implication and deduce a
stronger sufficient condition without this scalar implication.

\begin{proposition}[Before the last rounding in AAC]
\label{prop:aac-before}
For the original AAC local choices, put
\[
 h_j=4j-\lfloor j/11\rfloor-2,\qquad
 E_j=2^{54}j^2(j+300)(2^{h_j}+1)^3 .
\]
The intermediate estimates of \cite[\texttt{M95433}, lines 21--27,
\texttt{M74499}, lines 89--112]{AACcode} imply
$c<T_3(\ell(E_j))$ under \eqref{eq:aac-def}. In particular
$\ell(E_{42})=563$.
\end{proposition}
\begin{proof}
Write $s_0=2^{h_j}+1$. The original choices are
\[
 s=s_0,\quad r=600j,\quad d=400s_0^2(2h_j+5),\quad
 N=2d+77\cdot40s_0^2 .
\]
The strict threshold with \eqref{eq:aac-cost} at these choices is
the intermediate assertion of \cite[\texttt{M09223}, lines 24--31,
\texttt{M38351}, lines 6--26, \texttt{M51623}, lines 25--30]{AACcode}.
For clarity, the source size estimate gives $k\le2^{48js_0}$
\cite[\texttt{M09223}, line 51, \texttt{M58480}, lines 54--95]{AACcode}.
Under this estimate, the height estimate of
\cite[\texttt{M67108}, lines 95--97,
\texttt{M06157}, lines 61--110]{AACcode} bounds $B$ by
$2^{2^{28}j^2(j+300)s_0^2 K_0}$ provided the positive integer $K_0$
satisfies
\[
 \big((100x^3)^{200}3^{100s_0^2}\big)^{530(84s_0+94+\max\{s_0,2000\})}
 \le x^{K_0}\qquad (x\in\mathbb Z,\ x\ge2^{s_0^2}).
\]
Since $j\ge2$, $h_j\ge6$ and $s_0\ge65$. Thus
$100^{200}\le2^{1400}\le x$ and $3^{100s_0^2}\le x^{200}$.
The inner product is at most $x^{1+600+200}=x^{801}$.
Since $94\le2s_0$ and $\max\{s_0,2000\}\le31s_0$,
$801\cdot530\cdot117<2^{26}$ permits $K_0=2^{26}s_0$.
This recovers the estimate before the final rounding of
\cite[\texttt{M74499}, lines 89--112]{AACcode}.
Substitution gives $B\le2^{E_j}$. Apply \eqref{eq:aac-tower}.
For $j=42$, $h_j=163$ and $2^{562}\le E_j<2^{563}$ by integer
multiplication.
\end{proof}

\subsection{Replacing the local input}
We use the following precise existence statement from
\cite[Theorems~49.1 and~53.1, row~III, pp.~184--185 and 216--219]{PM}.
For $s\ge10^{10}$, an odd prime $p$ and an integer $D\ge s^6p^{s-1}$,
take three invertible Witt-linear charts over
$\overline{\mathbb F}_p$ whose inverse first rows give three distinct
lines modulo $p$. Put $\rho=1.26792$ and $L=\log s+2.70$.
There is a nonzero form $Q$ of ordinary weight $D$ with directional
orders at least $D(1-1.0635/L)/2$ and, for every $e\ge2$, with
\begin{equation}\label{eq:aac-pm-power}
 \operatorname{ord}_{G_0} Q(C_v(G^e,Y))
 \ \ge\ (e-1)D(1-\rho/L)/2
\end{equation}
in every chart. Real lower bounds on orders mean their ceilings.
The absence of $Z$ in this statement requires a separate argument.

\begin{lemma}\label{lem:aac-hybrid}
Let $s\ge10^{10}$, $N=s^6$, $L=\log s+2.70$ and
$\rho=1.26792$. Suppose $r\ge2$ and the integer $d$ satisfies
\begin{equation}\label{eq:aac-local}
 1\le d\le \frac N2\left(1-\frac{\rho}{L}\right),\qquad
 d+1\le\frac N2\left(1-\frac{1.0635}{L}\right).
\end{equation}
Under the reflected existence statement and the elimination input, the certificate holds.
\end{lemma}
\begin{proof}
Fix $p>\max\{r,\kappa\}$, necessarily odd. The inverse first rows
of $C_0,C_1,C_2$ are $(1,0),(0,1),(1,1)$, giving distinct lines.
Apply the stated input at $D=Np^m$. The directional orders are at
least $(d+1)p^m$. In the identity and swap charts the two ordinary
weights of each monomial add to $Np^m$ and each is at least
$(d+1)p^m$. Thus each is at most $(N-d-1)p^m$.
For $2\le e\le r$, \eqref{eq:aac-pm-power} and
\eqref{eq:aac-local} give an order at least $(e-1)dp^m$.
For $e=1$ the required lower bound is zero.

\emph{Adding the independent factor.}
Work first over $K=\overline{\mathbb F}_p$. Every $Z\in\W_s(K)$
with $Z_0\ne0$ has an $e$th root for $1\le e\le r<p$.
To see this directly, the slot $i>0$ of a Witt product $UV$ is
\[
 U_0^{p^i}V_i+V_0^{p^i}U_i+
       \text{a polynomial in slots of index less than }i
\]
over $K$. Indeed, before reducing coefficients, write
$\operatorname{gh}_i(U)=p^iU_i+u$ and $\operatorname{gh}_i(V)=p^iV_i+v$ with $u,v$ depending
only on lower slots. In $\operatorname{gh}_i(UV)=\operatorname{gh}_i(U)\operatorname{gh}_i(V)$ the lower product
slots contribute no $U_i,V_i$. After division by $p^i$ the terms
containing a slot of index $i$ are $U_i v+V_i u+p^i U_i V_i$,
which reduce to the displayed terms. Induction in the number of
factors shows that the coefficient of $U_i$ in $(U^e)_i$ is
$eU_0^{(e-1)p^i}$. Choose $U_0$ with $U_0^e=Z_0$ in $K$ and
solve successively for $U_i$. The coefficients are nonzero because
$p\nmid e$ and $U_0\ne0$.

For this fixed $Z$, substitute $GU$ for $G$ in the power
divisibility. Since $(GU)^e=G^e Z$ and $(GU)_0=G_0U_0$, every
result is divisible by $G_0^{(e-1)dp^m}$. For each smaller
$G_0$-exponent, take coefficients in all remaining $G$ and $Y$
slots. The resulting polynomials in $Z$ vanish whenever $Z_0\ne0$.
A polynomial over an infinite field vanishing on the product
$K^\times\times K^{s-1}$ is zero, by induction using the
univariate root bound. Hence the divisibility holds with $Z$
indeterminate. This proves $\lambda_{v,e}(Q)\ge(e-1)d$.

\emph{The coefficient field.}
There are finitely many monomials of weight $D$. On their
coefficient vectors impose the two individual weight caps and
the divisibilities just obtained for $1\le e\le r$ and $v=0,1,2$.
Every condition is linear over $\mathbb F_p$, since the charts
and Witt operations have integral polynomials. Each substituted
monomial has finite support, so this is a finite matrix.
Its rank is the largest order of a nonzero minor and is unchanged
by field extension. The nonzero solution over $K$ therefore gives
a nonzero solution over $\mathbb F_p$, hence over $K_p$.
Use such a solution, still denoted by $Q$, for elimination.

\emph{Projection and jets.}
Expand the elimination identity as a finite sum
$\iota_p(f)=\sum_i(\partial^{[I_i]}Q)B^{(i)}$ with
$\nu(I_i)\le4m+3$. Drop zero terms. The Witt addition polynomial
in slot $t$ is homogeneous of ordinary weight $p^t$, by induction
in its ghost identity. It involves only the two copies of its own
vector. Thus coefficient extraction reduces the weight in each
vector by exactly the corresponding increment weight on every
surviving monomial \cite[\texttt{M28137}, lines 181--188]{AACcode}.
Consequently $A^{(i)}=\partial^{[I_i]}Q$ has normalized weight
$N-\nu(I_i)\ge0$ and both individual caps hold. The left side has
normalized weight $\eta$, so retain only the homogeneous component
of $B^{(i)}$ of weight $\eta-N+\nu(I_i)$, interpreted as zero if
negative. This weight is at most $\eta$, including when $\eta=0$.
This is the projection in \cite[\texttt{M58801}, lines 156--160,
\texttt{M58921}, lines 44--51]{AACcode}. Finally, twice applying
\eqref{eq:aac-deriv} yields
\begin{align*}
 \lambda_{v,e}(\partial^{[I]}A^{(i)})
 &\ge\lambda_{v,e}(A^{(i)})-(e+m+1)\nu(I)\\
 &\ge (e-1)d-(e+m+1)\big(\nu(I_i)+\nu(I)\big)\\
 &\ge (e-1)d-(e+m+1)\big(4m+3+\nu(I)\big).
\end{align*}
This proves \eqref{eq:aac-jet} and the certificate. Only existence
of the nonzero form was used. No evaluation of $Q$ at a prescribed
ordinary point is needed.
\end{proof}

\subsection{Integer upper bounds and the resulting height}
We give a short integer calculation of an exponent $J$ for
\eqref{eq:aac-tower}. Write $b_Y$ for an upper bound on
$\log_2 Y$ for the subscripted quantity $Y$. For the starred
variables of \eqref{eq:aac-cost} we omit the star in the subscript.
Start with
\begin{align*}
 b_\kappa&=\ell(2s+2)+\ell(N)+2m\big(\ell(2m)+\ell(N+1)\big),\\
 b_k&=2+\max\{3\ell(r+2)+\ell(N+1),\,b_\kappa+2,\,1\},\\
 b_X&=11+8b_k,\qquad b_U=20b_X,\qquad b_V=(22Cs+40)b_X .
\end{align*}
The factorial is bounded by $(2m)^{2m}$. Three summands cost at
most two bits beyond the maximum, and $2000k^8+2\le2^{11}k^8$.
Now set
\begin{align}
 b_A&=2+C(\ell(s)+1)s^2 z^2
  + Cs\big(7+3\ell(s)+2\ell(z)+4\ell(Cs)+4b_U\big),\nonumber\\
 b_M&=b_V+1+2b_A,\qquad
 b_L=q\big(200(7+3b_M)+200s^2\big),\nonumber\\
 b_F&=b_L+1+b_V,\qquad
 J=2(14+8b_k+b_F+1)+1 .
 \label{eq:aac-j}
\end{align}
These follow by taking binary logarithms in order and using
$100\le2^7$, $3\le2^2$, $10^4\le2^{14}$, and $Y+1\le2Y$
for $Y\ge1$. The last $+1$ absorbs the $+2$ after squaring a
number at least two. Hence $B\le 2^J$.

\begin{theorem}[Conditional rational bound from the reflected form]
\label{thm:aac-hybrid}
Assume the elimination and original scalar inputs above and
\cite[Theorem~53.1, row~III]{PM}. Under \eqref{eq:aac-def},
as $\delta\downarrow0$, we obtain
\begin{equation}\label{eq:aac-leading}
 c<T_3\left(\frac{3\cdot2.53584}{\log2}\frac1\delta+
                 4\log_2(1/\delta)+O(1)\right).
\end{equation}
For $\delta=1/42$ we have $c<T_3(528)$.
\end{theorem}
\begin{proof}
Put $\rho=1.26792$ and choose
\[
 h=\max\left\{34,\left\lceil\frac{2\rho j-1}{\log 2}\right\rceil\right\},
 \quad s=2^h,\quad N=s^6,\quad r=100j^2,\quad
 d=\left\lfloor\frac N2\left(1-\frac{\rho}{L}\right)\right\rfloor .
\]
Here $\rho,L$ are as in Lemma~\ref{lem:aac-hybrid}. We have
$s\ge10^{10}$ and $L\ge 2\rho j+1.70$. Since $L\le s$ and
$\rho-1.0635>0.2$, the gap in the two real bounds of
\eqref{eq:aac-local} is at least $N/(10L)>1$. Also $1\le d<N/2$.
Thus Lemma~\ref{lem:aac-hybrid} applies. The size $k$ in
\eqref{eq:aac-kappa} dominates $s,2,3r+5$ since $N\ge s$
and $(r+2)^3\ge3r+5$.

It remains to prove \eqref{eq:aac-scalar}. Divide it by $r$,
move the terms in $d$ to the right and write it as
\[
 j(N+12s^2+1)\le (2j+1-6j/r)d.
\]
Before rounding $d$, the right side minus $jN$ equals
\[
 \frac{N}{2L}
 \left[(1-6j/r)(L-\rho)-2\rho j\right].
\]
The bracket is increasing in $L$ and at $L=2\rho j+1.70$ is
\[
 1.70-\rho-0.12\rho-\frac{0.06}{j}(1.70-\rho)>0.26
 \qquad(j\ge2).
\]
Rounding costs at most $2j+1$. The remaining margin suffices,
because $j\le L\le s$ and
$0.13N/L\ge0.13s^5>12s^3+3s+1\ge j(12s^2+1)+2j+1$.
The transfer now gives \eqref{eq:aac-threshold} and hence
$c<T_3(\ell(J))$.

For the asymptotic calculation $\log_2s=2\rho j/\log2+O(1)$.
We have $C=O(j^2)$, $z^2=O(j)$ and $q=O(s)$.
The successive integer bounds give
\[
 b_\kappa,b_k,b_X,b_U=O(js),\qquad b_V=O(j^3s^2).
\]
Both nonconstant terms of $b_A$ are at most $O(j^4s^2)$.
It follows that $b_M=O(j^4s^2)$ and
$b_L,b_F,J=O(j^4s^3)$. Thus
$\ell(J)\le 3\log_2s+4\log_2j+O(1)$.
Using $j=1/\delta+O(1)$ proves \eqref{eq:aac-leading}.

For $j=42$ a separate choice avoids the rounding of $h$. Take
\[
 s=2^{152},\quad N=s^6,\quad r=95000,\quad L_0=108.058,\quad
 d=\left\lfloor\frac{N}{2}\left(1-\frac{\rho}{L_0}\right)\right\rfloor .
\]
Integrating $2/(1-x^2)=2\sum_{i\ge0}x^{2i}$ from $0$ to $1/3$
gives $\log2=2\sum_{i\ge0}3^{-2i-1}/(2i+1)$. Its first eight terms give
$152\log2+2.70>L_0$. Both right sides of
\eqref{eq:aac-local} increase with $L$. They hold at $L_0$
by the same gap estimate. For \eqref{eq:aac-scalar} the bracket
with $L_0$ equals
$(1-252/95000)(108.058-1.26792)-84\cdot1.26792>0.001$.
As $s=2^{152}$ the margin $0.001N/(2L_0)$ exceeds
$42(12s^2+1)+85$. The integer recursion \eqref{eq:aac-j} gives
$2^{527}\le J<2^{528}$, verified by the accompanying
\path{height/verify_aac.py}. Apply \eqref{eq:aac-tower}.
\end{proof}

The leading coefficient is $10.9753313774\ldots$ in the
\emph{third} tower argument. The local length is still exponential
in $1/\delta$. The improvement uses the power loss proportional
to $e-1$ for all $e$, followed by the cubic growth in $s$ of
the binary exponent of the AAC threshold.

\section{A uniform threshold and a smaller local weight}
\label{sec:sharper}
Keep the notation of Section~\ref{sec:aac-extract}, in particular
$\rho=1.26792$. In applications of the strict threshold assume
$B\le2^J$ with $J$ from \eqref{eq:aac-j}. Whenever $2^u\ge J+1$ the proof of
\eqref{eq:aac-tower} gives a dichotomy. If $H<B$ then $c<T_3(u)$.
If $H\ge B$ then $c<R^{j/(j-1)}$ by \eqref{eq:aac-threshold}.

\begin{theorem}[An explicit constant for all $j\ge10$]\label{thm:uniform}
Assume the inputs of Theorem~\ref{thm:aac-hybrid}. For an integer $j\ge10$ put
\[
 u_j^{\rm III}=\frac{6\rho}{\log 2}j+4\log_2 j+48 .
\]
For all positive coprime $a,b$ with $c=a+b$ and $R=\operatorname{rad}(abc)$,
\[
 c<\max\{T_3(u_j^{\rm III}),R^{j/(j-1)}\}.
\]
In particular $R\le c^{1-1/j}$ implies $c<T_3(u_j^{\rm III})$.
\end{theorem}
\begin{proof}
Choose
\[
 \begin{aligned}
 L_0&=(2j+1)\rho+1/3,\qquad s=\lceil\exp(L_0-2.70)\rceil,\\
 r&=48j^2,\qquad N=s^6,\qquad
 d=\left\lfloor\frac{N(L_0-\rho)}{2L_0}\right\rfloor .
 \end{aligned}
\]
Here $s>10^{10}$ since even at $j=10$ the exponent exceeds $24.25$.
Also $L_0\le L=\log s+2.70$, and the separation of the two bounds at
$L_0$ in \eqref{eq:aac-local} exceeds $N/(10L_0)>1$. Thus
Lemma~\ref{lem:aac-hybrid} applies.
The bracket in the proof of Theorem~\ref{thm:aac-hybrid} becomes
\[
 (1-6j/r)(L_0-\rho)-2\rho j
   =1/3-\rho/4-1/(24j)>0.012 .
\]
The margin before taking the floor exceeds $0.006N/L_0$.
Since $j\le L_0\le s$, we have
\[
 0.006N/L_0\ge0.006s^5>12s^3+3s+1\ge j(12s^2+1)+2j+1 .
\]
This verifies \eqref{eq:aac-scalar} including rounding.
Since $N\ge s$ and $(r+2)^3\ge3r+5$, \eqref{eq:aac-kappa} gives the size conditions.

We give the constants for the logarithmic estimate. The ceiling adds
at most $\exp(2.70-L_0)<10^{-10}$ to $\log s$. Consequently
\[
 \log s\le 2\rho j-1.098,\quad
 \ell(s)\le3.66j,\quad C=10080j^2+350\le10100j^2 .
\]
Indeed $1+\log_2 s\le 2\rho j/\log2+1-1.098/\log2<3.66j$
using $0.69314<\log2<0.694$. These two bounds on $\log2$
follow by summing the first eight terms of the series in
Section~\ref{sec:aac-extract} and majorizing the remaining terms by
a geometric series of ratio $1/9$.
We have $\ell(6Cs)\le6j$ because $\log_2 s+1\le3.66j$ and
$\log_2(60600j^2)\le2.34j$ at $10$ and the derivative of the
left side is $2/(j\log2)<2.34$ thereafter. Hence
$z\le2\sqrt{6j}+3\le6\sqrt j$, where the last inequality follows
from $2\sqrt6+3/\sqrt{10}<6$. As $6\sqrt{10}<2^{10}$ and
$\sqrt{(j+1)/j}<2$, we have $z<2^j$ and $\ell(z)\le j$.
Next $N+1\le2s^6$ implies
$\ell(N+1)\le2+6(3.66j-1)\le22j$.
From $2m\le2s+2\le4s$ we get
$\ell(2m),\ell(2s+2)\le2+3.66j\le4j$.
The inequality $48j^2+2<2^{2j}$ holds at $10$ and persists
since the ratio on the left at consecutive integers is less than
four. Thus $\ell(r+2)\le2j$. Inserting the estimates into the
bounds preceding \eqref{eq:aac-j} gives
\[
 \begin{aligned}
 b_\kappa&\le26j+52js,\qquad b_k\le55js,\\
 b_X&\le441js,\qquad b_U\le8820js,\qquad b_V\le9710Cjs^2 .
 \end{aligned}
\]
For example $b_k\le2+\max\{28j,26j+52js+2,1\}\le55js$.
For the last bound $22\cdot441=9702$ and $40\cdot441\le8Cs$.
Using $\ell(z)\le j$, $\ell(Cs)\le6j$ and $\ell(s)+1\le4j$, we get
\[
 \begin{aligned}
 b_A&\le 2+144Cj^2s^2+Cs(40j+35280js)
       \le3700Cj^2s^2,\\
 b_M&\le9710Cjs^2+1+7400Cj^2s^2\le8500Cj^2s^2 .
 \end{aligned}
\]
Here $7+3\ell(s)+2\ell(z)+4\ell(Cs)\le
7+3\cdot3.66j+2j+24j\le40j$.
Also $35280j\le3528j^2$ and $9710j\le971j^2$.
Finally $q=530(85s+94)\le45100s$. Since
$1400+200s^2\le1000Cj^2s^2$ and $600\cdot8500=5100000$,
we obtain
$b_L\le45100\cdot5101000\,Cj^2s^3$ by \eqref{eq:aac-j}, and
\[
 J+1\le 2b_L+2b_V+16b_k+34<4.8\cdot10^{15}j^4s^3.
\]
Indeed the coefficient of $j^4s^3$ contributed by
$2b_L$ is at most $2\cdot45100\cdot5101000\cdot10100<4.65\cdot10^{15}$,
and the remaining terms contribute less than $10^{12}$ using $s\ge10^{10}$.
Since $4.8\cdot10^{15}e^{-3\cdot1.098}<2^{48}$ (the first six
terms of the exponential series for $e^{3.294}$ exceed $18$),
$J+1\le2^{u_j^{\rm III}}$. Apply the dichotomy above.
\end{proof}

\begin{lemma}[Mesh size for the reflected count]\label{lem:mesh}
Assume the filtered count and continuous integral estimates of
\cite[Theorem~49.1, pp.~185--188, and Theorem~53.1, pp.~216--219]{PM}.
For positive integers $s,N$ and an odd prime $p$, the row III
existence statement preceding Lemma~\ref{lem:aac-hybrid} holds
at $D=Np^{s-1}$ under the weaker conditions
\[
 s\ge10^{10},\quad p\text{ odd},\qquad 8sL/N\le10^{-6},
 \qquad L=\log s+2.70 .
\]
This assertion concerns existence before imposing an evaluation.
\end{lemma}
\begin{proof}
We check the mesh in \cite[Theorem~53.1, equations (53.1)--(53.2)]{PM}.
Write $D=Np^{s-1}$, and use $\mathcal B=D/(2L)$ for the scale
denoted by $B$ in the local count. Its filtered dimension identities,
the pairwise intersections, the coefficient reflections and the
rank comparison use integral $D$ and real thresholds. The weight
lower bound enters when passing from the monomial lattice to
continuous probabilities and sums. Here are the replacements.

For independent exponential random variables $Z_t$ of rates $t$,
$1\le t<s$, the normalized slots are
$x_t=p^t\lfloor\mathcal B Z_t/p^t\rfloor/\mathcal B$.
Since $\sum_{t=1}^{s-1}p^t<2p^{s-1}$,
\[
 0\le\sum_t(Z_t-x_t)\le\vartheta=\frac{4L}{N},\qquad
 2\vartheta\le10^{-6}/s<10^{-14},\quad
 1/\mathcal B\le\vartheta .
\]
The sum of the $Z_t$ is distributed as the maximum of $s-1$
independent unit exponentials. Indeed the smallest of $n$ independent
unit exponentials has survival probability $\exp(-nx)$ for $x\ge0$.
Conditioning on that minimum and its index, the $n-1$ remaining
lifetimes minus the minimum are again independent unit exponentials
by the memoryless property. Thus the successive spacings are
independent with rates $s-1,s-2,\ldots,1$.
For $y=e^{-x}$ and $F(x)=\exp(-y)$ the distribution function
of $\sum_t x_t-\log s$ is between $(1-y/s)_+^{s-1}$ and
$(1-e^{-\vartheta}y/s)_+^{s-1}$, where $v_+=\max(0,v)$.
The first is at least $F(x)$ for $x\ge0$, since
$\log(1-y/s)\ge-y/(s-y)$ by integration and
$(s-1)y/(s-y)\le y$ for $0<y\le1$. For the second, where it is positive,
the logarithm of its ratio to $F(x)$ is at most
\[
 y(1/s+\vartheta)-\frac{(s-1)e^{-2\vartheta}}{2s^2}y^2
 \le\frac{(1+s\vartheta)^2e^{2\vartheta}}{2(s-1)}
 <0.502/s .
\]
We used $\log(1-u)\le-u-u^2/2$ for $0\le u<1$,
$1-e^{-\vartheta}\le\vartheta$ and the maximum of a concave quadratic.
The numerical inequality follows from $s\vartheta\le5\cdot10^{-7}$
and $e^{2\vartheta}\le1/(1-2\vartheta)$. Also
$\log(1+1/s)\ge1/(s+1)>0.502/s$. Thus the upper factor
remains $1+1/s$ as in \cite[pp.~186--187]{PM}.

For the reflected event in \cite[pp.~217--218]{PM}, write
$n_t=\lfloor\mathcal B Z_t/p^t\rfloor$. Then
\[
 \sum_{t=1}^{s-1}x_t+\frac{p^2}{\mathcal B}
       \left(n_2-\left\lfloor\frac{n_1}{2p}\right\rfloor\right)
 \ge x_1/2+2x_2+\sum_{t=3}^{s-1}x_t
\]
because $p^2 n_1/(2p\mathcal B)=x_1/2$.
Replacing the $Z_t$ by the $x_t$ in the right side loses at most
$2\vartheta<10^{-14}$, while an upper bound on $\sum_t Z_t$ also
bounds $\sum_t x_t$. The spacing density for $\sum_{t\ge3}Z_t$
depends only on $s$. Finally the mesh of the weight sums is
$1/\mathcal B$. The tail loss of one mesh is less than $10^{-12}$,
and the total central and end error is bounded by
\[
 \frac{24+3\cdot2.13}{s}+4\cdot10^{-14}+\frac{20}{\mathcal B}<10^{-8}.
\]
For the central error the terms come respectively from the
distribution comparison, endpoint loss and lattice variation in
\cite[p.~188, estimate before (49.2)]{PM}. The integral bounds in
\cite[p.~218, row III]{PM} are independent of $D$. In units of
$10^{-9}$ the input and the rank correction contribute at least
$579356052$ and $3961059$, while the one-direction cost is at most
$194507554$. The reflected tail after its mesh loss contributes
at least $216387$, since
\[
 0.99999(0.065339214)(0.003311788)-10^{-12}
 >216387\cdot10^{-9}.
\]
The normalized lower bound for the weighted sum of intersection
dimensions is therefore at least
\[
 (579356052-3\cdot194507554+3961059+216387-10)10^{-9}
 =10826\cdot10^{-9}>0.
\]
All weights in this sum are positive, so some common energy cutoff
has positive intersection dimension. This gives the required form.
\end{proof}

\begin{corollary}[Reciprocal deficit $42$]\label{cor:526}
Under the elimination and original scalar inputs of
Section~\ref{sec:aac-extract} and the assumptions of
Lemma~\ref{lem:mesh},
\[
 c<\max\{T_3(526.6),R^{42/41}\}.
\]
In particular $R\le c^{41/42}$ forces $c<T_3(526.6)<T_3(527)$.
\end{corollary}
\begin{proof}
Set
\[
 \begin{aligned}
 s&=1073\cdot2^{142},\quad N=2^{28}s^2,\quad r=81250,\\
 L_0&=108105104788/10^9,\quad d=\lfloor N(L_0-\rho)/(2L_0)\rfloor .
 \end{aligned}
\]
The first ten terms of the positive series for $\log2$ in
Section~\ref{sec:aac-extract} give $\log2>0.693147180$.
Since $s=2^{152}(1+49/1024)$ and
$\log(1+x)\ge 2x/(2+x)$ for $x\ge0$ by differentiation,
$L\ge152\cdot0.693147180+98/2097+2.70\ge L_0$.
Also $L<110$, so $8sL/N<10^{-6}$.
Both upper bounds in \eqref{eq:aac-local} increase with $L$ and
their gap at $L_0$ is greater than $N/(10L_0)>1$. Thus $d\ge1$
and the floor definition puts $d+1$ below the second bound.
Now
\[
 (85-252/81250)(L_0-\rho)-84L_0>0.0005
\]
by rational multiplication. Hence the margin before rounding exceeds
$0.0005N/(2L_0)>42(12s^2+1)+85$, proving \eqref{eq:aac-scalar}.
The proof of Lemma~\ref{lem:aac-hybrid} works with the
new weight by Lemma~\ref{lem:mesh}. The size bounds follow from
$N\ge s$. Substitution in \eqref{eq:aac-j} gives
$2^{526}<J<2^{527}$ and $(J+1)^5<2^{2633}$. These integer checks
are reproduced in \path{height/verify_bridge.py}. Thus $J+1<2^{526.6}$
and the initial dichotomy applies.
\end{proof}

\section{Four simultaneous square reflections}
\label{sec:fourpairs}

We use OpenAI's energy filtration \cite[Lemma~2.2 and (2.3), p.~11]{OA},
Yao's exponential weighting \cite[Proposition~3.1, pp.~6--8]{Yao}
and the signed intersection count of Pineda Montoya
\cite[Theorems~49.1 and~53.1, pp.~185, 216--217]{PM}. A lower bound on a rank saves
dimension in the negative tail of this count. We reflect four
disjoint pairs of slots in a single filtration and integrate their
joint contribution. We will then change the orders separately in
the three charts and extend the reflection to sixteen pairs.

\subsection{Coordinates, weights and orders}
In the local calculations let $p$ be an odd prime, $\Bbbk$ an
algebraically closed field of characteristic $p$, $s\ge2$ an integer
and $m=s-1$. Work in the polynomial ring on the slots of two
length-$s$ $p$-typical Witt vectors. For a vector $X$ its slots are
$X_0,\ldots,X_m$, with base $X_0$. We use the ordinary slot weights
$p^j$ throughout and denote the resulting Witt ring by
$\W_s(\Bbbk)$ on $\Bbbk$-valued points. The energy of slot $j$ is $jp^j$. Both gradings
add on monomials. A form of weight $D$ is a homogeneous polynomial
for the weight grading. Its energy is the maximum energy of its
monomials with nonzero coefficient. The zero polynomial satisfies
every upper bound on energy.

We recall the relevant Witt identities from \cite[Sections~2.1 and~2.3, pp.~9--11]{OA}.
Addition and multiplication use the reductions of the universal
integral polynomials for which the ghost components
$\sum_{i=0}^j p^i X_i^{p^{j-i}}$, $0\le j\le m$, respect addition
and multiplication. Over the integers the triangular recursion in
$j$ shows that a sum or negative in slot $j$ is homogeneous of
weight $p^j$, and a product is bihomogeneous of that weight in
each vector. Indeed each earlier slot $i$ enters raised to
$p^{j-i}$, of weight $p^j$ in the indicated variables. In
characteristic $p$, write $[x]=(x,0,\ldots,0)$ and let $V$ insert
a zero at the base and discard the last slot. Then
\[
 X=\sum_{i=0}^m V^i[X_i],\qquad
 V^i[x]V^j[y]=V^{i+j}[x^{p^j}y^{p^i}],
\]
with zero on the right if $i+j\ge s$. The first formula follows by comparing ghosts over the
integers and reducing the resulting identity. For the second, the integral ghosts agree at indices
$h\ge i+j$. Below $i+j$ their difference is divisible by
$p^{i+j}$ and hence by $p^{h+1}$. Induct on $h$. Congruence of
the earlier slots modulo $p$ gives congruence of their
$p^{h-i'}$-th powers modulo $p^{h-i'+1}$ for each $i'<h$, by
repeated binomial expansion. Subtracting those terms leaves the
two slots at $h$ congruent modulo $p$ after division by $p^h$.

Addition and negation preserve energy bounds because every index
in slot $j$ is at most $j$. In the pure product just displayed the
output monomial has energy $p^j ip^i+p^i jp^j=(i+j)p^{i+j}$.
Distributing products over sums and iterating proves that every
Witt polynomial substitution preserves upper bounds on energy.
In particular the $n$th Witt power has slot weights $np^j$ and
slot energies at most $jp^j$. A Witt-linear change of variables
with fixed Witt coefficients preserves weight and never increases
energy. If invertible, its inverse has the same properties.

A chart $\Gamma$ is an invertible two-by-two matrix over
$\W_s(\Bbbk)$ acting from new coordinates to old ones.
Write $F_{\Gamma}(X,Y)=F(\Gamma(X,Y)^{\mathsf t})$, identifying a pair with a
column. We assume that the first rows of the three matrices
$\Gamma^{-1}$ give pairwise distinct lines after reduction to the base
slot. For example the maps $(X,Y)\mapsto (X,Y),(Y,X),(X-Y,Y)$
have inverse first rows reducing to $(1,0),(0,1),(1,1)$,
respectively. For an independent Witt vector $G$ and an integer
$n\ge1$ the two orders in the chart are
\[
 \operatorname{ord}_X F_{\Gamma}=\min\{\text{weight in }X
      \text{ of a monomial of }F_{\Gamma}\},\qquad
 v_{G_0}F_{\Gamma}(G^n,Y)=\operatorname{ord}_{G_0}F_{\Gamma}(G^n,Y).
\]
The minimum uses the support, and the last order is the least
exponent of $G_0$ in the support. Both orders of zero are
$+\infty$. Real thresholds are imposed without rounding, so an
integral order meets a threshold exactly when it meets its ceiling.

By a complement of a first row we mean a second row forming
an invertible matrix with it. This row may be replaced by either
other first row. Indeed two such rows have a determinant with
nonzero base, hence a unit. The zero-base ideal has $s$th power
zero by the pure product identity and the base quotient is a
field. With $X$ fixed a new complement has the form $Y'=uX+vY$ with Witt
coefficients $u,v$ and $v$ invertible. This substitution and its inverse cannot lower
the least $X$-weight since every substituted $Y$-monomial has
nonnegative $X$-weight. After $X=G^n$ the substitution fixes $G$
and is inverted by $Y=v^{-1}(Y'-uG^n)$. It preserves each ideal
$(G_0^h)$ in both directions. This proves invariance of both orders
and permits a different complement in each pairwise intersection.

\subsection{The four-pair estimate}
The letters $a,\beta,t,\rho$ below are local order parameters.
In particular $\rho$ is the loss used in the transfer, while
the arithmetic cutoff $r$ plays no role in the local count.
Write $x_+=\max\{x,0\}$. All finite decimals denote rationals.

\begin{proposition}\label{prop:fourpairs}
Take the field and charts above with $s\ge10^{10}$ and an integral
weight $D\ge s^6p^{s-1}$. Choose the constants $\beta,a,\rho,t$
from one of the following rows, with the last column specifying
the factor $g$ when needed.
\[
\begin{array}{c|ccccc}
 &\beta&a&\rho&t&g\\\hline
 \mathrm A&2.70&1.0635&1.26789&1.26789&-\\
 \mathrm B&2.754&1.0732&1.26821&1.26821&-\\
 \mathrm C&1.83&1.984g&2.484g&0&0.40188\\
 \mathrm D&1.8334&1.984g&2.484g&0&0.401879
\end{array}
\]
Put
\[
 L=\log s+\beta,\qquad {\mathcal B}=\frac{D}{2L},\qquad P=\frac D2-a{\mathcal B},
 \qquad Q_n=\frac{(n-1)D}{2}-(n\rho-t){\mathcal B} .
\]
There is a nonzero form $F$ of weight $D$ and energy at most
$1.019sD/L$ satisfying, in each chart $\Gamma$,
\[
 \operatorname{ord}_X F_{\Gamma}\ge P,\qquad
 v_{G_0}F_{\Gamma}(G^n,Y)\ge Q_n\quad(n\ge2).
\]
\end{proposition}

\begin{proof}
\emph{The signed count.}
For a finite-dimensional space $M$ filtered by the subspaces
$M_l$ of energy at most $l$, with $M_{-1}=0$, write
\[
 [M]=\sum_{l\ge0}e^{-l/{\mathcal B}}(\dim M_l-\dim M_{l-1})
     =(1-e^{-1/{\mathcal B}})\sum_{l\ge0}e^{-l/{\mathcal B}}\dim M_l .
\]
The equality follows by shifting the second sum of dimensions.
A subspace receives the intersection filtration and a quotient
receives the image filtration. Dimension additivity at each level
implies additivity of brackets. Bases adapted to a filtration are
obtained by extending a basis at every level. For a subspace,
extend its basis first within each level, then complete in the
ambient space. In a tensor product use pairs of basis elements
whose first levels sum to at most $l$. This gives the sum
filtration, also after intersection with a tensor product of
subspaces. The bracket of a tensor product is the product of the
brackets, since every such pair contributes at its sum of levels.

Let $A_k$ be the space of forms of weight $k$ on one vector, taken
as zero outside $0\le k\le D$. For $k\ge P$ let $K_k$ be its
subspace satisfying all power orders $Q_n$, $n\ge2$, and take
$K_k=0$ for $k<P$. Set
\[
 {\mathcal C}=\prod_{j=1}^m(1-e^{-jp^j/{\mathcal B}})^{-1},\qquad
 f_k=[A_k]/{\mathcal C},\qquad c_k=[A_k/K_k]/{\mathcal C} .
\]
In a single chart the solution space at total weight $D$ is
$\bigoplus_{k+h=D}K_k\otimes A_h$, with nonnegative indices.
Indeed the directional order removes the lower $k$ blocks. In the
other blocks, expanding in $Y$-monomials separates all coefficients
after the substitution $X=G^n$, with $k$ fixed by the complement.
For two charts choose their first rows as the two coordinates.
By complement invariance and the same argument in each variable
the intersection is $\bigoplus_{k+h=D}K_k\otimes K_h$. This also
follows by completing bases of the $K_k$ in the $A_k$. All
identities persist at energy cutoffs by the adapted tensor bases.

Write $\mathcal W$ for the simultaneous solution space. At any
cutoff take the two pair intersections sharing the first chart.
Their sum is contained in that chart's solution space and their
intersection is $\mathcal W$ at that cutoff. The dimension formula,
then the cumulative bracket identity with its positive weights,
give the signed count of \cite[(53.1), p.~217]{PM},
\[
 \frac{[\mathcal W]}{{\mathcal C}^2}\ge
 \sum_{k+h=D}(f_k-c_k)\{2(f_h-c_h)-f_h\}.
\]
In the central blocks both weights are at least $P$. Exchanging
$k,h$ in one term gives the central summand
$f_k f_h-3c_k f_h+2c_kc_h$ after summation. When $k<P$ the
summand vanishes, and for $k>D-P$ it is $-(f_k-c_k)f_h$. Define
\begin{align*}
 J_D&=\frac1{\mathcal B}\left(\sum_{P\le k\le D-P}f_k f_{D-k}
              -\sum_{k>D-P}f_k f_{D-k}\right),&
 \mathcal A_D&=\frac1{\mathcal B}\sum_{k>D-P}c_k f_{D-k}.
\end{align*}
Thus
\[
 \frac{[\mathcal W]}{{\mathcal B}{\mathcal C}^2}
 \ge J_D-\frac1{\mathcal B}\sum_{P\le k\le D-P}
       (3c_k f_{D-k}-2c_k c_{D-k})+\mathcal A_D .
\]

\emph{The distribution of positive-slot weight.}
For real arguments put $F_*(x)=\exp(-e^{-x})$,
$H(w)=F_*(\beta-a+w)$, and $f(v)=F_*(\beta+v)F_*(\beta-v)$.
Put $x=e^{-\beta+t}$ and $q(w)=e^{-(\rho-a+w)}$ for $w\ge0$.
Define
\[
 S(w)=\sum_{j=1}^5\frac{(-1)^{j+1}x^j}{j!}
                  \frac{q(w)^{2j}}{1-q(w)^j}.
\]
This replaces the cubic majorant of \cite[Section~49, p.~187]{PM} by the
degree-five Taylor upper bound for $1-e^{-z}$ at $z\ge0$.
A rate-$j$ exponential has density $je^{-jz}$ for $z\ge0$ and
zero otherwise. For $1\le j\le m$ take independent variables $Z_j$
exponential of rate $j$,
set $u_j=\lfloor {\mathcal B} Z_j/p^j\rfloor$, $x_j=p^ju_j/{\mathcal B}$ and let
$\mathcal D$ be the distribution function of $\sum_jx_j-\log s$.
The law of $(u_j)$ assigns mass ${\mathcal C}^{-1}e^{-\sum_j jp^ju_j/{\mathcal B}}$.
For $0\le k\le D$ and $v=(k-D/2)/{\mathcal B}$ we have $f_k=\mathcal D(\beta+v)$.
Indeed the mass formula follows by differencing exponential
tails and multiplying over the slots. The base exponent is then
$k-\sum_jp^ju_j$, so the only restriction on the positive slots
is $\sum_j x_j\le k/{\mathcal B}=\log s+\beta+v$.

For $m$ independent rate-one exponentials their minimum has
survival function $e^{-mu}$. Conditional on that minimum and
its index, the remaining excesses are independent rate-one
exponentials by memorylessness. Induction gives independent
successive spacings of rates $m,m-1,\ldots,1$. In particular
$\sum_j Z_j$ has the law of the maximum. Also
\[
 0\le\sum_j(Z_j-x_j)<\sum_{j=1}^m p^j/{\mathcal B}
 \le s p^{s-1}/{\mathcal B}\le 2L/s^5<10^{-14}.
\]
 Writing $y=e^{-z}$,
the unrounded distribution is $(1-y/s)_+^{s-1}$. For $0\le y\le1$
it is at least $e^{-y}$ by $\log(1-u)\ge-u/(1-u)$. The rounded
distribution is at most $(1-e^{-2L/s^5}y/s)_+^{s-1}$.
For positive base its logarithm plus $y$ is bounded above by
\[
 y\left(\frac1s+\frac{2L}{s^5}\right)-
 \frac{(s-1)e^{-4L/s^5}}{2s^2}y^2
 \le \frac{(1+2L/s^4)^2 e^{4L/s^5}}{2(s-1)}<\frac{0.51}{s},
\]
using $\log(1-u)\le-u-u^2/2$. Thus
$\mathcal D(z)\ge F_*(z)$ for $z\ge0$ and
$\mathcal D(z)\le(1+1/s)F_*(z)$ for all real $z$.

\emph{The upper cost at the centre.}
At central $k$, put $w=a+v\in[0,2a]$. A violating output coefficient at
power $n$ has positive-slot weight greater than
$nk-Q_n={\mathcal B}(\log s+\beta-t+n(\rho-a+w))$. Each positive-slot monomial
allows at most one base exponent, since the output weight is $nk$.
At energy at most $l$, positive-slot weight is at most $l$ and
the substitution preserves that upper bound on energy. The strict
condition $nk-Q_n<l$ leaves finitely many candidate powers since
$\rho-a>0$. Taking all their offending coefficients defines a
linear map with kernel $K_k$ at that level. Its rank is at most
the number of candidate rows. Allowing a negative reconstructed
base exponent only enlarges this number. Weighting the inequalities
at the cumulative cutoffs therefore gives
\[
 c_k\le\sum_{n\ge2}\{1-\mathcal D(\beta-t+n(\rho-a+w))\}
 \le\sum_{n\ge2}(1-e^{-xq(w)^n})\le S(w).
\]
All arguments of $\mathcal D$ here are positive as $\beta>t$ and
$\rho>a$. For $z\ge0$ put
$P_5(z)=\sum_{j=1}^5(-1)^{j+1}z^j/j!$.
Taylor's formula gives $1-e^{-z}\le P_5(z)$ by the sign of the
sixth derivative. For $0\le z\le0.25$ the alternating terms of
$P_5$, $P_5'$ and $P_5'+zP_5''$ decrease in absolute value.
For the last polynomial the ratio is $(j+1)z/j^2\le2z$.
Hence $0\le P_5(z)\le z$ and both derivative expressions lie
in $[0,1]$. Here $x<0.24$ and $q(0)<0.83$. Summing
$P_5(xq(w)^n)$ for $n\ge2$ termwise gives exactly $S(w)$ and
shows that it decreases.

Write
\begin{align*}
 J&=2\int_0^a f(v)\,dv-\int_a^\infty f(v)\,dv,\qquad
 W=\int_0^{2a}S(w)H(2a-w)\,dw,\\
 C_*&=2\int_0^a S(2a-w)\min\{2S(w),3H(w)/2\}\,dw .
\end{align*}
We have $S(0)<1$, $S(a)<0.20$, $H(0)>0.65$ as checked below.
For $0\le w\le a$ put $h=D-k$. The average cost
$3(c_k f_h+c_h f_k)/2-2c_kc_h$ is separately affine, hence
maximized over the rectangle of upper bounds at a corner.
The four differences from $3(S(w) f_h+S(2a-w) f_k)/2$ are this
quantity itself, $3S(2a-w)f_k/2$, $3S(w)f_h/2$, and
$2S(w)S(2a-w)$. Since $S(2a-w)\le0.20<3f_h/4$, each is at
least $S(2a-w)\min\{2S(w),3H(w)/2\}$, because $f_k\ge H(w)$.
The argument includes a self-paired block by allowing both
coordinates of the rectangle to vary independently. Extend the
last lower bound to $[a,2a]$ by reflection. Its integral is $C_*$.

For precision we record a lattice estimate used throughout.
For a function $g$ of bounded variation on an interval, its
integral and the sum on a shifted lattice of spacing $1/{\mathcal B}$,
multiplied by $1/{\mathcal B}$, differ by at most
$(2\sup|g|+\operatorname{Var}g)/{\mathcal B}$. Here $\operatorname{Var}g$
is the supremum of sums of absolute successive differences.
Each full cell costs at most its oscillation times its length,
and the two end cells cost at most $2\sup|g|/{\mathcal B}$. This applies
also to unbounded intervals by passage to a limit for integrable
tails. Variation of a product $gh$ is bounded by
$\sup|g|\operatorname{Var}h+\sup|h|\operatorname{Var}g$,
by telescoping each difference. For a minimum the variation
is at most the sum of those of its two entries.

On the central interval $f_k f_{D-k}\ge f(v)$ by $\beta>a$.
In the tail it is at most $(1+3/s)f(v)$. The function $f$ is even
and decreases for $v\ge0$. For $v\ge7$ bound it by
$e^{-e^{v-\beta}}$ and substitute $y=e^{v-\beta}$ to get
$\int_7^\infty f(v)\,dv\le e^{-50}/50<10^{-20}$. Thus
$\int_a^\infty f<8$, and the directional cost relative to $J$
is at most $24/s+8/{\mathcal B}$ by the lattice estimate. Extending the
negative tail to infinity only decreases the lower bound.
The integrand in $W$ decreases from at most one, and
$f_h\le(1+1/s)H(2a-w)$. The upper cost relative to $3W$
is therefore at most $3\cdot2.16/s+10/{\mathcal B}$, since $2a<2.16$.
In the overlap bound on $[0,a]$ the first factor is at most
$0.20$ with variation at most $0.20$. The minimum is at most
$1.5$ with variation at most $2+1.5$. Their product has variation
at most one, hence at most two on the reflected interval.
Its lattice cost is at most $3/{\mathcal B}$. In total
$(24+3\cdot2.16)/s+21/{\mathcal B}<10^{-8}$. We obtain
\begin{equation}\label{eq:fourmargin}
 \frac{[\mathcal W]}{{\mathcal B}{\mathcal C}^2}\ge J-3W+C_*+\mathcal A_D-10^{-8}.
\end{equation}
\emph{Four pairs in a single degeneration.}
The reflected-weight argument of \cite[Lemma~31.2, pp.~117--119]{PM} uses
a short interval of slots. To treat the nonconsecutive set
$I=\{1,3,4,5\}$, order by energy first, then by the additive
secondary weight $p^jw_j$ on slot $j$, where
\[
 w_j=\begin{cases}
  0&j=1,2,\\
  10j-1-j^2/1000&3\le j\le5,\\
  10j-2-j^2/2000&6\le j\le10,\\
  10j+j^2&j>10.
 \end{cases}
\]
For $h,l\ge1$, $j=h+l$, we have $w_j\ge w_h+w_l$, with
equality exactly for $h=l\in I$. At $j=2$ equality holds.
For $3\le j\le10$, a summand of index at most two loses at
least ten relative to $10j$. If both indices are between three
and five the difference is $(h-l)^2/2000$. A summand of index
at least six paired with one of index at least three loses at
least three, exceeding $2+10^2/2000$. Finally $j^2>h^2+l^2$
for $j>10$.

Normalize the slots by $U_j=X_j/X_0^{p^j}$ and
$Z'_j=G_j/G_0^{p^j}$ for $j\ge1$. A weight-$k$ input has the
form $X_0^k\varphi(U)$ with positive-slot weight bounded by $k$.
The output under squaring is $G_0^{2k}\varphi(\psi(Z'))$, where
$\psi$ collects the positive slots of $(1,Z'_1,\ldots,Z'_m)^2$.
This follows by homogeneity in each factor. Restoring the base
powers sends distinct normalized monomials to distinct monomials.
Consequently the square order is equivalent to the upper bound
$2k-Q_2$ on positive-slot weight in $\varphi(\psi)$.

By the pure product identity the part of $\psi_j$ of energy
$jp^j$ is
\[
 2 Z'_j+\sum_{\substack{h+l=j\\h,l>0}}
       (Z'_h)^{p^l}(Z'_l)^{p^h}.
\]
Indeed the sum in slot $j$ is linear in its slot-$j$ inputs
with coefficient one by the ghost recursion. A carry from lower
slots has multiplicities $t_l$ satisfying
$\sum_{l<j}t_l p^l=p^j$ by homogeneity of Witt addition. Its energy
is at most $\sum_{l<j}t_l l p^l\le(j-1)p^j$. For each product
in the display the secondary weight is $p^j(w_h+w_l)$. The
inequalities just proved give, with $2I=\{2i:i\in I\}$, the leading substitution
\[
 U_{2i}\longmapsto 2Z'_{2i}+(Z'_i)^{2p^i}\quad(i\in I),
 \qquad U_j\longmapsto2Z'_j\quad(j\notin 2I).
\]
Here $I\cap 2I=\varnothing$ and $2$ is invertible. Recover the
$Z'_j$ for $j\notin 2I$ first, then subtract the known power and
divide by $2$ for each remaining slot. Thus the leading map is an
automorphism. In particular the image of any nonzero leading
part is nonzero, and lower terms cannot cancel it. At a fixed
energy cutoff take a basis of square solutions adapted to the
ordered pair of weights. Its leading parts are independent in
the graded pieces, still satisfy the input support bound, and
their leading images satisfy the output support bound. This gives
an upper bound on the solution dimension by the dimension for
the leading map.

Fix all unpaired exponents and, for each $i\in I$, the integer
$\mathfrak r_i=p^iu_i+2p^{2i}u_{2i}$, where $u_j$ denotes a positive-slot
exponent. These data are preserved by the leading map. They
specify disjoint monomial blocks in both rings. Energy is constant
in each block, since a pair contributes $i\mathfrak r_i$. Set
\[
 T_i=U_{2i}/U_i^{2p^i},\qquad
 M_i=\left\lfloor \mathfrak r_i/(2p^{2i})\right\rfloor .
\]
Factor out the unpaired monomial and $\prod_i U_i^{\mathfrak r_i/p^i}$.
The remaining polynomials have degree at most $M_i$ in $T_i$
for each $i$. Restoring the prefactor clears the denominators.
The substitution sends
$T_i$ to $1/4+Z'_{2i}/(2(Z'_i)^{2p^i})$, since
$2^{2p^i}=4$ in the field. Let $\mathfrak r$ be the fixed unpaired weight
plus $\sum_i \mathfrak r_i$. The input weight for $T^h=\prod_i T_i^{h_i}$
after restoration is $\mathfrak r-\sum_i p^{2i}h_i$.

Use the basis
\[
 \prod_{i\in I} T_i^{h_i}(T_i-1/4)^{M_i-h_i},
 \qquad 0\le h_i\le M_i.
\]
Each expansion at zero starts with exponent $h$ and a nonzero
coefficient. All its other exponents have strictly greater
$\sum_i p^{2i}h_i$. This proves independence, and the count of
elements proves spanning. In any linear combination the least
such weighted exponent among the active indices survives, since
the corresponding initial monomials are distinct. The expansion
at $1/4$ has the same property with exponents $M-h$. It follows
that both support bounds are coordinate conditions in this basis,
even in the presence of ties. Identifying $h_i=u_{2i}$, one has
$M_i-h_i=\lfloor u_i/(2p^i)\rfloor$. The reflected weight is the
original positive-slot weight plus
\[
 \sum_{i\in I}p^{2i}\bigl(u_{2i}-\lfloor u_i/(2p^i)\rfloor\bigr).
\]
At every energy cutoff, the number of input indices satisfying
the input bound and violating the reflected output bound is
therefore a lower bound for the square rank. Including the
other powers can only increase that rank. Applying the cumulative
bracket identity gives the same lower bound with normalized
monomial masses. The argument depends on disjointness and the
specified equalities of secondary weights, so it also applies
to the larger set used below.

\emph{Integrating the joint event.}
Retain $a<v\le\beta+2$ in the tail. Write $b=\beta+v$,
$d=2\rho-t+v$, $d_*=2\rho-t+a$, $e_0=10^{-14}$. Then
$(2k-Q_2)/{\mathcal B}=\log s+b+d$. Replacing each subtracted floor by
its argument weakens the rank bound, and leaves coefficients
$1/2,2$ on the paired slots and $1$ on the remaining ones. The
rounding cost in the resulting sum is at most $4L/s^5<e_0$.
The unrounded input bound guarantees the rounded input bound
because every coordinate rounds down. Consequently
\[
 c_k\ge\Pr\left(\sum_j Z_j\le\log s+b,\quad
    \sum_j Z_j+\sum_{i\in I}(Z_{2i}-Z_i/2)>\log s+b+d+e_0\right).
\]
Set $V_i=Z_i/2$, $U_i'=Z_{2i}$ for $i\in I$. Both are
exponential of rate $2i$, and all eight are independent. Put
$I'=\{3,4,5\}$ and
\[
 R_0=\sum_{j=11}^{m}Z_j-\log s,\qquad
 R_1=R_0+Z_7+Z_9+\sum_{i\in I'}(2V_i+U_i'),\qquad
 \Delta=d+e_0-\sum_{i\in I'}(U_i'-V_i).
\]
Restrict to $\sum_{i\in I'}U_i'\le d_*$ so that $\Delta\ge0$.
Conditional on the variables outside the first pair, the two
inequalities become $2V_1+U_1'\le b-R_1$ and
$V_1+2U_1'>b+\Delta-R_1$. With $z=b-\Delta-R_1$ the event is
empty for $z\le0$. For $z>0$ it has
$0\le V_1<z/3$ and $(z-V_1)/2<U_1'-\Delta\le z-2V_1$.
Integrating the rate-two densities gives $e^{-2\Delta}\mathcal G(z)$, where
\[
 \mathcal G(z)=\int_0^{z/3}2e^{-2u}
       (e^{-z+u}-e^{-2z+4u})\,du
     =2e^{-z}-3e^{-4z/3}+e^{-2z}\quad(z>0),
\]
and $\mathcal G(z)=0$ for $z\le0$.

The crucial cancellation is
\[
 z=\beta-2\rho+t-e_0-R_0-Z_7-Z_9-3\sum_{i\in I'} V_i .
\]
In particular $z$ does not involve the $U_i'$.
The factor $e^{-2\Delta}$ contributes $e^{-2(d+e_0)}$ and changes
the rates of $(U_i',V_i)$ to $(2i-2,2i+2)$, with multiplier
$\prod_{i=3}^5i^2/(i^2-1)=5/4$. Indeed, for each pair with $i\in I'$,
\[
 (2i)^2 e^{-2i(w+v)}e^{2(w-v)}
 =\frac{i^2}{i^2-1}(2i-2)e^{-(2i-2)w}(2i+2)e^{-(2i+2)v}.
\]
Thus the variables remain independent. Under the changed law the
excluded event $\sum_{i\in I'}U_i'>d_*$ has probability at most
\[
 e^{-4d_*}\mathbb E e^{4(U_4'+U_5')}
       = e^{-4d_*}\frac6{6-4}\frac8{8-4}=6e^{-4d_*},
\]
by conditioning on $U_4',U_5'$. In fact the rate-four tail of
$U_3'$ is bounded by $e^{-4x}$ even at $x<0$, and a rate-$h$
exponential has exponential moment $h/(h-4)$ at $4$ when $h>4$,
by integration. This exclusion is independent
of $z$ under the changed law.

For a density $q$ supported on $[0,\infty)$ write convolution as
$(g*q)(z)=\int_0^\infty g(z-y)q(y)\,dy$. Convolve
$\mathcal G$ with the five exponential densities of rates $8/3$, $10/3$, $4$, $7$ and $9$ and call the result $\mathcal K_4(z)$. These are the rates of
$3V_3,3V_4,3V_5,Z_7,Z_9$ in the changed law. The remaining
variable $T=e^{-R_0}$ is $s$ times the eleventh smallest of
$s-1$ independent uniform variables, by exponential spacings.
Its density on $0<T<s$ is
\[
 \prod_{j=1}^{11}(1-j/s)\,\frac{T^{10}}{10!}
       (1-T/s)^{s-12}.
\]
Indeed $\sum_{j=11}^m Z_j$ has the law of the eleventh largest
rate-one exponential by the spacings argument above. Exponentiating
its negative reverses order and gives uniform observations.
With $m$ choices for the selected observation and
$\binom{m-1}{10}$ choices for the ones below it, the density at
$T$ is $m\binom{m-1}{10}(T/s)^{10}(1-T/s)^{m-11}/s$. Writing
$w(T)=\beta-2\rho+t-e_0+\log T$, the preceding conditioning gives
\[
 c_k\ge\tfrac54(1-6e^{-4d_*})e^{-2(d+e_0)}
                \mathbb E\,\mathcal K_4(w(T)).
\]
The exclusion factor is positive since $d_*>2$. Restrict the
expectation to $0\le w(T)\le5$ and put $z=w(T)$ and
$y=e^{z-\beta+2\rho-t}$, so $T=e^{e_0}y$ and $dT=T\,dz$.
Define the two integrals
\[
 \mathcal R=\int_0^5 \mathcal K_4(z)\frac{y^{11}e^{-y}}{10!}\,dz,\qquad
 \mathcal L=\int_a^{\beta+2}
            e^{-2(2\rho-t+v)-e^{v-\beta}}\,dv.
\]
Here $y\le180$, $T\le181$, $T-y\le400e_0$ and
$(1-T/s)^{s-12}\ge e^{-T-T^2/s}$ by the logarithmic series.
Also $f_{D-k}\ge (1-y'/s)^{s-1}\ge e^{-y'-(y')^2/s}$ with
$y'=e^{v-\beta}\le e^2<8$. Hence, retaining the factor
$e^{-2e_0}$ from the first pair, the finite-size factors are
bounded below by
\[
 (1-66/s)(1-181^2/s-400e_0)(1-64/s)(1-2e_0)>0.99999.
\]
We have $0\le\mathcal R\le1$ since $0\le \mathcal G\le1$ by its
probability interpretation and $y^{10}e^{-y}/10!$ is a density.
The integrand of $\mathcal L$ decreases and is at most one,
so summing on a lattice of step $1/{\mathcal B}$ loses at most $2/{\mathcal B}$
before applying the multiplier. Indeed on each full interval
a decreasing function lies between its two endpoint values, whose
differences telescope, and the initial uncovered interval costs
at most one more lattice spacing. As $L>\beta+2$ the whole
retained interval is within the available range. This proves
\[
 \mathcal A_D\ge\frac54\,0.99999(1-6e^{-4d_*})
                         \mathcal R\mathcal L-10^{-12}.
\]

\emph{Rational certificate.}
The following values are in units of $10^{-9}$, rounded down
except for $W$, which is rounded up. The last column combines
the interval endpoints before rounding, with the allowance of
$10^{-8}$ in \eqref{eq:fourmargin}.
\[
\begin{array}{c|rrrrrrr}
 &J&W&C_*&\mathcal R&\mathcal L&\mathcal A_D&\text{margin}\\\hline
 \mathrm A&579356221&194520602&3961749&58476441&3351255&244828&986\\
 \mathrm B&573273007&192374336&3629250&57046978&3330503&237369&16612\\
 \mathrm C&365291965&123450321&4976844&66447602&1029751&85522&3360\\
 \mathrm D&364220524&123082445&4944174&66556561&1031677&85823&3178
\end{array}
\]
The file \texttt{reflection4.py} uses $N=50000$ equal cells
for each integral, a grid of step $10^{-30}$ and forty directed
squarings for the exponential, as in the companion calculation
of \cite[Theorem~53.1, pp.~218--219]{PM}. In particular, with $M=2^{40}$,
the initial bounds for an argument $u$ with $|u|\le200$ are
$1+u/M\le e^{u/M}\le(1-u/M)^{-1}$. Each rounding preserves
the indicated direction. The program checks the argument range
and the endpoint bounds on $S,H,x,q$ used in this proof. More
explicitly, store an interval as integers in units $10^{-30}$.
Round lower endpoints toward $-\infty$ and upper endpoints toward
$+\infty$. For the positive magnitudes of terms in $S$ use the
upper numerator and lower positive denominator for an upper
bound, reversing both for a lower bound. Negative signs reverse
the selected bound. Nested exponentials use monotonicity at
each step. All quadrature nodes are exactly on the grid, since
the interval endpoints used here have denominators dividing
$10^{20}$ and $2N=10^5$.
The kernel $\mathcal K_4$ is evaluated as a sum of exponentials by applying
the following rule for each new density of rate $\lambda$ to
each old monomial with rate $h$ on $z\ge0$,
\[
 e^{-hz}\longmapsto
 \int_0^z e^{-h(z-u)}\lambda e^{-\lambda u}\,du
 =\frac{\lambda}{\lambda-h}(e^{-hz}-e^{-\lambda z}).
\]
The eight rates are distinct. The signs of these rational
coefficients set the rounding directions.

For $C_*$ take the smaller endpoint of each factor and each
entry of the minimum, and for $\mathcal L$ take right endpoints.
For the other three integrals use the midpoint rule, whose
absolute error for length $l$ and second derivative bounded
by $M_2$ is at most $M_2l^3/(24N^2)$. The linear term integrates
to zero on a centred cell of length $l/N$ and the integral of
the quadratic remainder is at most $M_2(l/N)^3/24$. We spell
out the derivative bounds.
\begin{enumerate}
\item For $J$, $|f''|\le2$ follows from
$(u+u^2)e^{-u}\le2$ with $u=e^{-\beta-v}+e^{-\beta+v}$.
The error on $[0,a]$ and $[a,7]$ is at most
$4\cdot7^3/(24N^2)<3\cdot10^{-8}$. The omitted tail costs
another $10^{-20}$.
\item For $W$ we have $|H'|\le1$, $|H''|\le2$. In $S$ the
degree-five majorant $P_5(z)=\sum_{j=1}^5(-1)^{j+1}z^j/j!$
has $0\le P_5'(z)\le1$ and
$0\le P_5'(z)+zP_5''(z)\le1$ for $0\le z\le0.24$,
by the decreasing alternating terms in both polynomials.
Thus the first and second derivatives in $w$ of $P_5(xq(w)^n)$
are bounded in absolute value by $nz$ and $n^2z$ with
$z=xq(w)^n\le0.24\cdot0.83^n$.
For $q=0.83$, the sums $0.24 q/(1-q)^2<7$ and
$0.24 q(1+q)/(1-q)^3<75$ dominate the respective series, by
differentiating the geometric series. Uniform convergence thus
gives $|S'|\le7$, $|S''|\le75$. The product has second derivative at most
$75+14+2=91$ in absolute value. The error is bounded by
$91\cdot2.16^3/(24N^2)<2\cdot10^{-8}$.
\item For $\mathcal R$, $\mathcal G(0)=\mathcal G'(0)=0$, and the explicit
formula gives $|\mathcal G'|\le8$ and $|\mathcal G''|\le12$ off zero. Hence
convolution gives $|\mathcal K_4|\le1$, $|\mathcal K_4'|\le8$, $|\mathcal K_4''|\le12$,
with no boundary term. Write $D_j=y^je^{-y}/10!$. The maxima
$(j/e)^j/10!$ for $j=11,12,13$ are bounded by $1.5,17,206$,
respectively, using $e>2.7$. With derivatives in $z$,
$D'_{11}=11D_{11}-D_{12}$ and
$D''_{11}=121D_{11}-23D_{12}+D_{13}$. Thus
\[
 |(\mathcal K_4D_{11})''|\le12\cdot1.5+16(11\cdot1.5+17)
                  +121\cdot1.5+23\cdot17+206<1400.
\]
The midpoint error is at most $1400\cdot5^3/(24N^2)<3\cdot10^{-6}$.
\end{enumerate}

The signed count is greater than $10^{-7}$ in every row, even
if the rounded columns are combined directly. Indeed the printed
lower bounds in row order for $10^9(J-3W+C_*+\mathcal A_D)-10$
are $982,16608,3358,3176$. For the energy
bound use the cutoff argument of \cite[Lemma~55.1, pp.~224--226]{PM}.
At $E=1.019sD/L$, reweight the bracket by $e^{0.015l/{\mathcal B}}$
and drop the two base restrictions. Indeed each increment of
the solution space injects into the corresponding increment
of the ambient space by the induced filtration. For $l>E$,
$e^{-l/{\mathcal B}}\le e^{-0.015E/{\mathcal B}}e^{-0.985l/{\mathcal B}}$. At each of the $D+1$
first weights, the base exponents are forced once the positive
slots are fixed. Dropping their nonnegativity permits independent
geometric sums in both vectors, giving the normalized tail bound
\[
 \frac{D+1}{{\mathcal B}}e^{-0.015E/{\mathcal B}}(1-0.015)^{-2(s-1)}
 \le(2L+1)e^{-0.00034s}<10^{-10}.
\]
The intermediate geometric product divided by ${\mathcal C}^2$ is
$\prod_{j=1}^m ((1-e^{-jp^j/{\mathcal B}})/(1-e^{-0.985jp^j/{\mathcal B}}))^2$.
Its estimate follows from
$1-e^{-0.985u}\ge0.985(1-e^{-u})$ for $u\ge0$ by concavity.
For $\tau=0.015$ the logarithmic series gives
\[
 2.038\tau+2\log(1-\tau)
 \ge 0.038\tau-\tau^2/(1-\tau)>0.00034.
\]
Here $E/{\mathcal B}=2.038s$ and $(D+1)/{\mathcal B}\le2L+1$. The normalized dimension
through energy $E$ is therefore positive, as claimed.
\end{proof}

\subsection{Scope of an optional prescribed evaluation}
For completeness we separate a specialization consequence from
the local existence assertion. It uses the generic span input of
OpenAI, stated in \cite[Lemma~36.1, p.~134]{PM}, and the prescribed-target
argument \cite[Theorem~36.3, pp.~135--137, and Lemma~55.1, pp.~224--226]{PM}. No prescribed
evaluation is required for the smaller weight proved below.

Here is the span input explicitly. Write $\Pi=p^{s-1}$,
$\mathbf Z=(Z_{ij})_{0\le i\le1,\,0\le j<s}$ for all slots of
the two vectors in this argument and
$\mathfrak B_{\rm base}=\Bbbk[Z_{00},Z_{10}]$ for the base ring.
For a multi-index $I$ of nonnegative integers put
$|I|_p=\sum_{i,j}p^j I_{ij}$. Denote by $\partial^{[I]}F$
the coefficient of the monomial of exponent $I$ in independent
increment variables after Witt translation of both vectors.
For each fixed positive integer $U$ and sufficiently large $p$
depending on $s,U$, take a nonzero polynomial $F$ of weight
at most $U\Pi$. Suppose a collection of polynomials contains,
for every $|I|_p\le\Pi$ and every $(i,j)$, some
\[
 Z_{10}^{a_I} Z_{ij}^{p^{s-1-j}}\partial^{[I]}F
 \qquad(a_I\ge0\text{ integral, possibly depending on }i,j).
\]
The span input asserts that for every integer $S\ge1$ some
integer $\nu\ge0$ makes the $\mathfrak B_{\rm base}$-linear span
of products of $\ell$ collection members, with repetitions and
$p^\nu\le\ell$, $S\ell\le(S+1)p^\nu$, contain a nonzero element
of $\mathfrak B_{\rm base}$. The product length may vary within
those limits.

\begin{corollary}\label{cor:local-special}
Assume the generic span input used in \cite[Theorem~36.3, pp.~135--137]{PM}.
Fix $s$ as in Proposition~\ref{prop:fourpairs}, an integer
$T\ge s^6+2$ and a row there. For sufficiently large primes $p$
depending on $s,T$, put $\Pi=p^{s-1}$, $D_-=(T-2)\Pi$ and
$D_+=T\Pi$. Use the three charts of that proposition. For a pair
$\zeta=(\zeta_0,\zeta_1)$ of Witt vectors denote slot $j$ of
$\zeta_i$ by $\zeta_{ij}$. Require $\zeta_{10}\ne0$ and in every
chart $\Gamma$ require
$(\Gamma_{01})_0-(\zeta_{00}/\zeta_{10})(\Gamma_{11})_0\ne0$, with rows
and columns indexed from zero. Put
\[
 \alpha=\tfrac12-a/(2L),\quad \gamma_1=0,\qquad
 \gamma_n=(n-1)/2-(n\rho-t)/(2L)\quad(n\ge2).
\]
For any set $\mathcal N\subseteq\{1,\ldots,p-1\}$ there is a
polynomial $f$ of weight at most $D_+$, energy at most
$1.02sD_+/L$ and $f(\zeta)\ne0$, with
\[
 \operatorname{ord}_X f_{\Gamma}\ge\alpha D_+-6\Pi,\qquad
 v_{G_0}f_{\Gamma}(G^n,Y)\ge \gamma_n D_+-6ns\Pi
       \quad(n\in\mathcal N)
\]
in all three charts.
\end{corollary}
\begin{proof}
The proposition applied at $D_-$ gives a homogeneous input with
orders at least $\alpha D_-,\gamma_n D_-$. Power one only needs
nonnegative order. The inequalities $\alpha\le1/2$ and
$\gamma_n\le n/2$ follow from $a>0$ and $n\rho\ge t$. The stated
base conditions are precisely admissibility in the cited
prescribed-target theorem. This gives the orders, weight and
nonvanishing. To check that the energy refinement of
\cite[Lemma~55.1, pp.~224--226]{PM} applies to these constants, put
$\xi=1.02s/L$ and impose energy at most $\xi d$ at reference
weight $d$ throughout that proof. We check each operation that
can affect this constraint.

In the generic span step use $U=T-2$, $S=T-1$ and
$a_I=|I|_p$. Each generator takes a coefficient of the input
translated by independent Witt increments, multiplies it by a
power of a base slot and by a slot of index $j$ raised to
$p^{s-1-j}$. Translation preserves the energy bound and taking
a coefficient can only decrease it. The extra factors cost zero
and $j\Pi$ respectively. Therefore each generator has energy at
most
\[
 1.019sD_-/L+(s-1)\Pi\le \xi(T-1)\Pi ,
\]
since $0.001(T-2)\ge0.001s^6\ge L$. Products of length $\ell$
with $\ell(T-1)\le T p^\nu$ for the common power $p^\nu$ in
the span assertion consequently meet the budget at $p^\nu D_+$.
All base multipliers have zero energy. In the division step a
nonzero base polynomial preserves the exact top energy on
multiplication, since the polynomial ring is a domain. Finally the decomposition
$h=\sum_I\mathbf Z^I h_I^p$, $0\le I_i<p$, has disjoint supports
by residues of exponents and exists by perfectness. At reference
weight $pd$ the bound $\xi pd$ on $h$ implies the bound $\xi d$
on every $h_I$, because the monomial prefactors have nonnegative
energy. Thus the selection and division steps retain the claimed
bound through all $\nu$ iterations.
\end{proof}

\subsection{Removing the larger length floor}
\label{sec:fourfloor}

\begin{proposition}\label{prop:fourfloor}
Proposition~\ref{prop:fourpairs} and
Corollary~\ref{cor:local-special} hold for $s\ge10^5$ with their
respective weight hypotheses and the same rows.
\end{proposition}
\begin{proof}
Keep the notation of Proposition~\ref{prop:fourpairs}.
All ratios $(\log s+\beta)/s^j$ used for rounding with $j\ge1$
decrease in this range by differentiation. The
distribution estimates needed here are one-sided.
We retain a positive correction in the central interval and in
the count of the power equations. For $s\ge10^5$ the grid loss
$2L/s^5$ is still less than $10^{-14}$ and $s(2L/s^5)<10^{-6}$.

\emph{Two distribution inequalities.}
For $y=e^{-z}$ define $h(y)=1.002(y-0.499y^2)_+$, where
$u_+=\max(u,0)$. Then
\begin{align*}
 \mathcal D(z)&\le e^{-y}(1+h(y)/s) &&(y>0),\\
 \mathcal D(z)&\ge e^{-y}
    \big(1+(y-0.501y^2)/s\big) &&(0<y\le8).
\end{align*}
Indeed the logarithmic upper estimate in
Proposition~\ref{prop:fourpairs}
gives $\log\mathcal D(z)+y\le
(1.000001y-0.49998y^2)/s$ whenever the probability is positive.
The positive part of the numerator is at most
$1.000001(y-0.499y^2)_+<0.502$. Use $e^u\le(1-u)^{-1}$
for $0\le u<1$ to obtain the first bound. For the second,
$\log(1-u)\ge-u-u^2/(2(1-u))$ follows by bounding the
terms from degree two on by a geometric series. Apply it to
$(s-1)\log(1-y/s)$, use $1/(2(1-y/s))<0.501$, and then
$e^v\ge1+v$.

\emph{Directional gain.}
Write $M=e^{-\beta+a}$ and $m_0=e^{-\beta-a}$. In this proof
an ordered pair of numerical bounds lists first the bound for
rows A and B, then the one for rows C and D. The table of
parameters gives
\[
\begin{array}{c|ccccc}
 & M & m_0\le & e^{-\beta}\ge & f(a)\ge &a\ge\\\hline
 \mathrm A,\mathrm B &[0.185,0.195]&0.024&0.063&0.80&1.0635\\
 \mathrm C,\mathrm D &[0.354,0.357]&0.073&0.159&0.65&0.797
\end{array}
\]
For $0\le v\le a$ both $y_1=e^{-\beta-v}$ and
$y_2=e^{-\beta+v}$ are at most $M$ and their sum is at least
$2e^{-\beta}$. The central contribution to $J_D$ therefore gains
at least
\[
 2a f(a)(1-0.501M)2e^{-\beta}/s\ge (0.193,0.270)/s
\]
relative to the integral, before lattice errors. Indeed each
factor has lower multiplier $1+y_i(1-0.501y_i)/s$ and the
product of the two corrections is nonnegative. For the tail
$v>a$, one has $h(y_1)\le1.002y_1$,
$h(y_2)\le0.503$ and $f(v)\le e^{-y_2}$. Integrating
the upper error using $dy_2=y_2\,dv$ shows that the loss
multiplied by $s$ is at most
\begin{align*}
 &1.002\left((1+0.503/s)m_0+
      \int_M^{1/0.499}e^{-u}(1-0.499u)\,du\right)\\
 &\quad=1.002\left((1+0.503/s)m_0+
       (0.501-0.499M)e^{-M}+0.499e^{-1/0.499}\right)
     <(0.432,0.369).
\end{align*}
The function $f$ decreases on $v\ge0$. The central lower
integrand is a constant multiple of $f$ and the tail upper
integrand $f(v)(1+h(y_1)/s)(1+h(y_2)/s)$ has variation
less than two, because $h(y_1)$ decreases and $h(y_2)$
is unimodal with maximum below $0.503$. Endpoint and mesh
errors are therefore at most $12/{\mathcal B}$.

\emph{Power gain.}
For $w\in[0,2a]$ and $n\ge2$, the argument
$z_n=xq(w)^n$ is at most $0.24\cdot0.83^2<0.166$. Thus
$e^{-z_n}(1-0.501z_n)>0.76$. By the lower distribution
estimate the cost at this power is at most
$1-e^{-z_n}-0.76z_n/s$. Since $P_5(z_n)\le z_n$ we obtain
$c_k\le\lambda S(w)$ with $\lambda=1-0.76/s$. On the
central interval the upper bound for $f_k$ is
$(1+1.002M/s)H(w)$. The same rectangle argument gives the
upper cost
\[
 3\lambda(1+1.002M/s)W-\lambda^2 C_*+24/{\mathcal B} .
\]
Replacing $S$ by $\lambda S$ preserves the corner inequality.
Since $0<\lambda<1$, the minimum in the overlap credit satisfies
\[
 \min\{2\lambda S,3H/2\}\ge\lambda\min\{2S,3H/2\}.
\]
The other factor in that credit becomes $\lambda S(2a-w)$.
The constant multipliers preserve the lattice allowances above,
since $\lambda(1+1.002M/s)\le1$. Let $W^+$ and $C^-$ be the printed upper and
lower endpoints in Proposition~\ref{prop:fourpairs}. The gain relative to
$3W^+-C^-$, before mesh errors, is at least
\[
 \frac{3(0.76-1.002M)W^+-1.52C^-}{s}
            \ge (0.319,0.140)/s .
\]
Here we first replace $W,C_*$ by $W^+,C^-$ in the bound on
the upper cost. The gain follows from
$1-\lambda(1+1.002M/s)\ge(0.76-1.002M)/s$ and
$1-\lambda^2\le1.52/s$. The endpoint inequalities and the
directional and power constants are checked by
\texttt{floor\_check.py} using the directed exponentials of
\texttt{reflection4.py}.

\emph{Reflected tail.}
One cannot retain the earlier uniform estimate for the density
on the full interval at the smaller length. Instead average
the error. With $T=e^{e_0}y\le181$ as in Proposition~\ref{prop:fourpairs},
\[
 \prod_{j=1}^{11}(1-j/s)\ge e^{-66.01/s},\qquad
 (1-T/s)^{s-12}\ge\exp\big(-T+(12T-0.501T^2)/s\big).
\]
For the first inequality, the logarithmic remainder is bounded by
$\sum_{j=1}^{11} j^2/(2s^2(1-11/s))<0.01/s$.
For the second, $1/(2(1-181/10^5))<0.501$.
After including $e^{-2e_0}$, using $T-y\le400e_0$ and
$T^{11}\ge y^{11}$, and applying the lower estimate for
$f_{D-k}$ with $e^{v-\beta}\le8$, the combined factor
relative to the limiting integrand is at least
\[
 1-402e_0-
 \frac{(y-12)^2/2+0.002y^2+0.501\cdot64}{s}.
\]
Indeed the lower logarithmic estimate before exponentiation
uses $66.01-12y+0.502y^2\le(y-12)^2/2+0.002y^2$ and
$\log f_{D-k}\ge-e^{v-\beta}-0.501\cdot64/s$.

For $u=e^{-z/3}\in[0,1]$ one has $\mathcal G(z)=u^3(1-u)^2(2+u)$
and hence $\mathcal G(z)\le3(3/5)^3(2/5)^2<0.104$ for $z\ge0$.
Here $u^3(1-u)^2$ has derivative $u^2(1-u)(3-5u)$, so its
maximum on $[0,1]$ occurs at $3/5$. This also bounds $\mathcal K_4$. With respect to $y^{10}e^{-y}dy/10!$
on the entire positive axis the first two moments are $11$
and $132$, by integration by parts. Thus the integral of
the error numerator times $\mathcal K_4$ on the restricted interval
is at most
\[
 0.104\left(6+0.002\cdot132+0.501\cdot64\right)<4.
\]
Since $1-402e_0>0.99999$, the loss relative to the previous
lower bound for $\mathcal A_D$ is at most
\[
 \frac54\frac4s\int_a^\infty e^{-2(2\rho-t+v)}\,dv
 =\frac{5e^{-2d_*}}{2s}<(0.024,0.010)/s .
\]
The coefficient $0.99999\mathcal R-4/s$ is positive by the
printed endpoints and $s\ge10^5$, so we may use the same lower
lattice estimate for $\mathcal L$. Its error is at most
$5/(2{\mathcal B})<10^{-12}$, covered by the earlier allowance.

Combining the directional, power and reflected estimates yields
net gains of at least
\[
 (0.193+0.319-0.432-0.024,\quad
   0.270+0.140-0.369-0.010)/s=(0.056,0.031)/s
\]
before $36/{\mathcal B}<10^{-8}$ is subtracted. Thus the earlier table
still gives positive normalized dimension greater than $10^{-7}$.
The tail bound $(2L+1)e^{-0.00034s}<10^{-10}$ and the inequality
$0.001s^6\ge L$ hold already at $s=10^5$ and persist by
monotonicity. Indeed the logarithmic derivative of the first
expression is $2/(s(2L+1))-0.00034<0$ and its value at $10^5$
is at most $30e^{-34}$. This proves the energy assertion and
verifies the sole numerical condition on $s$ used in the
specialization argument.
\end{proof}

\subsection{Unequal orders before taking a product}
\label{sec:asymmetric}

In this subsection $a,c,d,t,u$ are numerical parameters of a
local construction and have no arithmetic meaning. In the
dimension formula of \cite[Theorem~53.1, pp.~216--217]{PM} one chart
contains both pair intersections. We give that chart its own
thresholds, then take a product over the three choices of that
chart. This uses the signs in the intersection formula before
imposing equal orders.

\begin{proposition}\label{prop:asymmetric}
Take the field and three charts of Proposition~\ref{prop:fourpairs},
$s\ge10^5$, $D\ge3s^6p^{s-1}$ integral, and either row
\[
\begin{array}{c|ccc}
 &\beta&\rho&a_*\\\hline
 \mathrm E&2.700&1.26783&1.064\\
 \mathrm F&2.754&1.26815&1.074
\end{array}
\]
Put $L=\log s+\beta$. There exists a nonzero form $F$ of weight
$D$ and energy at most $1.019sD/L$ satisfying in every chart $\Gamma$
\[
 \operatorname{ord}_X F_{\Gamma}\ge D\left(\frac12-\frac{a_*}{2L}\right),
 \qquad v_{G_0}F_{\Gamma}(G^n,Y)\ge
 (n-1)D\left(\frac12-\frac{\rho}{2L}\right)\quad(n\ge2).
\]
\end{proposition}

\begin{proof}
Set $D_0=\lfloor D/3\rfloor$, ${\mathcal B}=D_0/(2L)$ and
$\rho_0=\rho-10^{-7}$. For the intermediate forms use the data
\[
\begin{array}{c|ccccc}
 & d&t&a&c&u\\\hline
 \mathrm E&1.230&1.2845&1.0244&1.0831&0.956\\
 \mathrm F&1.232&1.2835&1.0358&1.0918&0.968
\end{array}
\]
and assign type $0$ to one distinguished chart and type $1$ to
both others. Define
\[
 (a_0,d_0,t_0)=(a,d,t),\qquad
 (a_1,d_1,t_1)=\left(c,\frac{3\rho_0-d}2,\frac{3\rho_0-t}2\right).
\]
For type $i$ impose thresholds
\[
 P_i=D_0/2-a_i{\mathcal B},\qquad
 Q_{n,i}=(n-1)D_0/2-(nd_i-t_i){\mathcal B} .
\]
Write $\mathcal W$ for the simultaneous solution space at weight
$D_0$. Use $A_k,[\,\cdot\,],{\mathcal C},f_k$ from
Proposition~\ref{prop:fourpairs} at this weight. Let $K_{i,k}$
be the forms in $A_k$ satisfying all the type $i$ power
thresholds when $k\ge P_i$, and set $K_{i,k}=0$ below $P_i$.
Write $U_i(k)=[K_{i,k}]/{\mathcal C}$.
In the distinguished chart intersect the two pair solution
spaces. Each pair contributes
$\sum_{k+h=D_0}U_0(k)U_1(h)$ after dividing its bracket by
${\mathcal C}^2$. The distinguished ambient space contributes
$\sum_{k+h=D_0}U_0(k)f_h$, by the adapted bases in the proof of
Proposition~\ref{prop:fourpairs}. The complement can be changed
without altering the tests, even when their thresholds differ.
Both pair intersections have the same bracket since both
complementary charts have type $1$. Subtracting the distinguished
ambient bracket from the sum of the two intersection brackets
at each cutoff and weighting as before gives, with $v=(k-D_0/2)/{\mathcal B}$,
\begin{equation}\label{eq:asym-signed}
 \frac{[\mathcal W]}{{\mathcal B}{\mathcal C}^2}\ge
 \frac1{\mathcal B}\sum_{\substack{0\le k\le D_0\\v\ge-a}}
 U_0(k)\big(2U_1(D_0-k)-f_{D_0-k}\big).
\end{equation}

\emph{Pointwise estimates.}
Put $F_*(w)=\exp(-e^{-w})$, $A(v)=F_*(\beta+v)$,
$C(v)=F_*(\beta-v)$ and, for $v\ge-a_i$, put
\[
 \chi_i=e^{-\beta+t_i},\quad q_i(v)=e^{-d_i-v},\qquad
 S_i(v)=\sum_{j=1}^5
 \frac{(-1)^{j+1}\chi_i^j q_i(v)^{2j}}{j!(1-q_i(v)^j)} .
\]
The output-row estimate of Proposition~\ref{prop:fourpairs}
gives $0\le f_k-U_i(k)\le S_i(v)$ for $v\ge-a_i$.
Indeed $(nk-Q_{n,i})/{\mathcal B}=\log s+\beta-t_i+n(d_i+v)$.
Since $t_i<\beta$ and $d_i>a_i$, the distribution argument
$\beta-t_i+n(d_i+v)$ is positive and grows with $n$.
On $[-a,c]$ define $H(v)=C(v)-2S_1(-v)$. Then
$2U_1(D_0-k)-f_{D_0-k}\ge H(v)$ by the lower distribution
bound. Each $S_i$ decreases by the quintic derivative estimate,
so $H$ decreases. The program below checks
\[
\begin{gathered}
 \chi_i<0.25,\qquad q_i(-a_i)<0.825,\qquad S_i(-a_i)<F_*(\beta-a_i),\\
 S_0(u)<0.004,\qquad
 0<H(u)<0.003,\qquad H(u+0.001)<0 .
\end{gathered}
\]
In particular $S_1(-v)\le S_1(-c)<C(c)\le C(v)$, so
$-1\le-C(v)\le H(v)\le C(v)\le1$ on the stated interval. On $[-a,u]$
the summand in \eqref{eq:asym-signed} is at least $(A-S_0)H$,
since both factors on the right are nonnegative.

We also need an upper bound on $U_0$ when the other factor can
be negative. Put $z=2d-t$ and
\[
 \begin{aligned}
 \mathcal R&=\int_0^5 \mathcal K_4(w)y^{11}e^{-y}\,\frac{dw}{10!},
 & y&=e^{w-\beta+z},\\
 \kappa_{\rm sq}&=\tfrac54\,0.997(1-6e^{-4(z+u)})\mathcal R,
 &P(v)&=e^{-2(z+v)} ,
 \end{aligned}
\]
where $\mathcal K_4$ is the convolved kernel in
Proposition~\ref{prop:fourpairs}. For $u\le v\le\beta+2$,
\[
 U_0(k)\le f_k-\kappa_{\rm sq} P(v).
\]
To see this, apply its four-pair rank estimate at the square
threshold $Q_{2,0}$, with shift $z+v$ and lower shift $z+u$.
The changed-law exclusion costs at most $6e^{-4(z+u)}$.
In the density calculation, $y<33$, $T=e^{10^{-14}}y<34$.
By the logarithmic estimates of Proposition~\ref{prop:fourfloor}
the remaining multiplier, before using any complementary factor,
is at least
\[
 \exp\left(-402\cdot10^{-14}
      -\frac{66.01-12T+0.501T^2}{s}\right)>0.997.
\]
Indeed the convex quadratic has maximum below $238$ on $[0,34]$.
This gives the claimed pointwise inequality.

Write $\mathbf1_E$ for the indicator of a condition $E$.
On $(u,c]$ the upper distribution bound gives
$f_k\le A(v)+0.027/s$ since $1.002e^{-\beta-u}<0.027$.
If $H\le0$, multiply the upper bound for $U_0$ by $H$.
If $H>0$, use $U_0\ge A-S_0$ and $S_0\le0.004$.
In the first case $|H|\le1$ bounds the loss. In the second,
$H(v)\le H(u)<0.003$ and $v<u+0.001$ by monotonicity.
In that case
$(A-S_0)H-(A-\kappa_{\rm sq} P)H=(\kappa_{\rm sq} P-S_0)H\ge-S_0 H$,
which is at least $-0.004\cdot0.003$. In both cases the summand is at least
\[
 (A-\kappa_{\rm sq} P)H-0.027/s-
 0.004\cdot0.003\,\mathbf 1_{\{u<v<u+0.001\}} .
\]
For $v>c$ the summand is $-U_0(k)f_{D_0-k}$. With
$h(y)=1.002(y-0.499y^2)_+$ from Proposition~\ref{prop:fourfloor},
put $h_\pm(v)=h(e^{-\beta\pm v})$.
On $(c,\beta+2]$ use both upper estimates
$U_0\le A(1+h_-/s)-\kappa_{\rm sq} P$ and
$f_{D_0-k}\le C(1+h_+/s)$. Both upper bounds are nonnegative,
so multiplication gives a lower bound for the negative product.
Beyond $\beta+2$ drop the rank gain. We obtain the lower bound
\[
 -AC(1+h_-/s)(1+h_+/s)+
     \kappa_{\rm sq} PC\,\mathbf 1_{\{v\le\beta+2\}} .
\]

\emph{Integration.}
Define
\[
 \begin{aligned}
 I_-&=\int_{-a}^{u}(A-S_0)H\,dv,&
 I_+&=\int_u^c AH\,dv,&
 I_\infty&=\int_c^\infty AC\,dv,\\
 Z&=\int_c^{\beta+2} PC\,dv-\int_u^c PH\,dv .
 \end{aligned}
\]
For the tail loss, $e^{-\beta+c}>0.185$ and
$e^{-\beta-c}<0.024$, so the same integral bound as in
Proposition~\ref{prop:fourfloor} gives at most $0.432/s$.
The two middle losses integrate to at most
$0.13\cdot0.027/s+1.2\cdot10^{-8}$. The lattice error is at
most $100/{\mathcal B}$. In detail, on each of the three intervals the
error for a function $g$ is at most
$(2\sup|g|+\operatorname{Var}g)/{\mathcal B}$, by integrating the
oscillation on each full cell and allowing both end cells.
The factors $A,C,S_0,P$ have variation at most one on their
respective intervals and $H$ at most two. Also
$\kappa_{\rm sq}\le5/4$, $h_\pm\le0.503$ with variation at most $1.006$.
The product variation inequality therefore bounds the costs of
$(A-S_0)H,AH,\kappa_{\rm sq} PH,AC(1+h_-/s)(1+h_+/s),\kappa_{\rm sq} PC$
by $6,5,7,10,5$ in units of $1/{\mathcal B}$, respectively. The two
middle loss terms cost less than $4/{\mathcal B}$. For the negative tail
we may extend the lattice to infinity, since $L>\beta+2$.
The resulting loss is at most
\[
 (0.432+0.13\cdot0.027)/s+1.2\cdot10^{-8}+100/{\mathcal B}
 <4.5\cdot10^{-6},
\]
using $D_0\ge s^6p^{s-1}$. Consequently
\[
 \frac{[\mathcal W]}{{\mathcal B}{\mathcal C}^2}
 \ge I_-+I_+-I_\infty+\kappa_{\rm sq} Z-4.5\cdot10^{-6}.
\]

\emph{Certificate.}
The program \texttt{asymmetric.py} uses the exponential and
kernel bounds in \texttt{reflection4.py}. The following entries
are in units of $10^{-9}$, rounded down except for $I_\infty$,
which is rounded up. The margin uses the unrounded endpoints.
\[
\begin{array}{c|rrrrrrr}
 &I_-&I_+&I_\infty&\mathcal R&Z&\kappa_{\rm sq} Z&\text{margin}\\\hline
 \mathrm E&1257818810&-42365547&1215749754&56008364&4364881&304308&3318\\
 \mathrm F&1294828690&-41501780&1253611094&54687080&4289179&291998&3315\\
\end{array}
\]
For each signed product, select the endpoint of the positive
factor according to the sign of the chosen bound on the other
factor. The midpoint rule uses $50000$ cells per integral.
For $S_i$, the derivative bounds $7,75$ remain valid because
$0.25\sum_{n\ge1}n(0.825)^n<7$ and
$0.25\sum_{n\ge1}n^2(0.825)^n<75$, and the same alternating
derivative argument applies up to $0.25$. Thus
$|H'|\le15$, $|H''|\le152$. For the factors $A-S_0,A,C,P,H$, bounds on the respective
first and second absolute derivatives are $(8,77),(1,2),(1,2)$,
$(2,4),(15,152)$ on the integration intervals where used.
Together with the absolute function bounds by one, the identity
$(fg)''=f''g+2f'g'+fg''$ gives the bounds $546,200,6,10,220$
for $(A-S_0)H,AH,AC,PC,PH$, respectively. The corresponding lengths are
at most $2.01,0.13,6,4,0.13$ when $I_\infty$ is cut at $7$.
The midpoint error for each is therefore below $10^{-7}$.
For example the first error is at most
$546\cdot2.01^3/(24\cdot50000^2)<10^{-7}$.
The omitted tail is below $10^{-20}$ and the kernel integral
has the earlier allowance $3\cdot10^{-6}$.

Even the separately rounded entries give normalized margins
at least $3317\cdot10^{-9}$ and $3314\cdot10^{-9}$.
In particular the bracket exceeds $10^{-6}{\mathcal B}{\mathcal C}^2$. The energy
tail bound in Proposition~\ref{prop:fourfloor} gives a nonzero
form through energy $1.019sD_0/L$.

\emph{Equal orders in the product.}
Repeat for each distinguished chart and multiply the three
nonzero forms. Their product is nonzero in the polynomial ring.
Energies are subadditive since they add on monomials. Every
directional order is at least the sum of the directional orders,
again by multiplication of monomials. Power substitution is a
ring homomorphism, so the same holds for divisibility by $G_0$. In each chart
\[
 \bar a=(a+2c)/3,\qquad
 (nd_0-t_0+2nd_1-2t_1)/3=(n-1)\rho_0 .
\]
Thus the product at weight $3D_0$ has the stated bounds with
$\bar a,\rho_0$ in place of $a_*,\rho$. Multiply it by a base slot
to the power $D-3D_0\le2$. This has zero energy and nonnegative
orders. Since $\bar a\le a_*-10^{-7}$ and $D10^{-7}>2L$,
there is room for the omitted weight. In detail let
$\ell=D-3D_0\le2$ and let $(x,x_0)$ be either $(a_*,\bar a)$
or $(\rho,\rho_0)$. The surplus is
\[
 3D_0\left(\tfrac12-\tfrac{x_0}{2L}\right)
 -D\left(\tfrac12-\tfrac{x}{2L}\right)
 =\frac{D(x-x_0)}{2L}-\ell\left(\tfrac12-\tfrac{x_0}{2L}\right)>0 ,
\]
since the first term exceeds one. In the power comparison multiply
this surplus by $n-1$. The energy bound follows from $3D_0\le D$.
\end{proof}

\section{A separate loss for the square}\label{sec:alt-square}
The unequal-chart construction of Proposition~\ref{prop:asymmetric}
allows us to change a single power before taking the cyclic product.
We do so at the square, where the changed test also affects the
reflected rank. We balance the extra loss across the three
factors so that it cancels exactly. A simultaneous reflection
in sixteen pairs of slots gives a further improvement by retaining
the dependence of the excluded mass on the first weight.

\begin{proposition}\label{prop:alt-square}
Take the same field and charts as in Proposition~\ref{prop:fourpairs},
$s\ge10^5$ and $D\ge3s^6p^{s-1}$ integral. The conclusion of
Proposition~\ref{prop:asymmetric} holds with any one of the
following rows.
\[
\begin{array}{c|ccc}
 &\beta&\rho&a_*\\\hline
 \mathrm G&2.700&1.2678271&1.064\\
 \mathrm H&2.754&1.2681471&1.074\\
 \mathrm G_{16}&2.700&1.2678240&1.064\\
 \mathrm H_{16}&2.754&1.2681443&1.074
\end{array}
\]
\end{proposition}
\begin{proof}
Use $L=\log s+\beta$, $D_0=\lfloor D/3\rfloor$, ${\mathcal B}=D_0/(2L)$ and
$\rho_0=\rho-10^{-7}$. As in Proposition~\ref{prop:asymmetric}, use
$(a_0,d_0,t_0)=(a,d,t)$ for the distinguished chart and
$(a_1,d_1,t_1)=(c,(3\rho_0-d)/2,(3\rho_0-t)/2)$ for each other chart.
Take
\[
\begin{array}{c|rrrrrr}
 &d&t&a&c&u&\eta\\\hline
 \mathrm G,\mathrm G_{16}&1.229&1.2758&1.0244&1.0831&.956&-.0125\\
 \mathrm H&1.2312&1.2753&1.0358&1.0918&.968&-.012\\
 \mathrm H_{16}&1.2312&1.2753&1.0358&1.09179&.968&-.012
\end{array}
\]
Write $\mathbf1_E$ for the indicator of a condition $E$.
Set $\eta_0=\eta$, $\eta_1=-\eta/2$. The directional orders
are $P_i=D_0/2-a_i{\mathcal B}$. Replace the power thresholds by
\[
 Q_{n,i}=(n-1)D_0/2-
 \bigl(nd_i-t_i+\eta_i\mathbf1_{\{n=2\}}\bigr){\mathcal B}.
\]
The signed inequality \eqref{eq:asym-signed} still holds, since
its proof uses the same type in both occurrences of the
distinguished chart and identical tests for the two others.

Write $P_5(x)=x-x^2/2+x^3/6-x^4/24+x^5/120$ and use the
notation of Proposition~\ref{prop:asymmetric} for $S_i$.
For $b_i(v)=\exp(-\beta+t_i-2(d_i+v))$ replace $S_i(v)$ throughout by
\[
 \widetilde S_i(v)=S_i(v)+P_5(e^{-\eta_i}b_i(v))-P_5(b_i(v)).
\]
Indeed
\[
 \frac{nk-Q_{n,i}}{\mathcal B}-\log s
 =\beta-t_i+n(d_i+v)+\eta_i\mathbf1_{\{n=2\}},
\]
so only the $n=2$ summand of the power count changes. Its new
Taylor argument is $e^{-\eta_i}b_i(v)$.
The directed checks give
$e^{-\beta+t_i-\eta}<.25$ and $e^{-d_i+a_i}<.825$.
As $\eta<0<\eta_1$, all Taylor arguments in the modified sum
lie between zero and $.25(.825)^n$.
Differentiation of $P_5(x)$ with $x$ a constant times $e^{-nv}$
multiplies its $j$th term by $-nj$ and then by $-nj$ again.
For the second derivative the ratio of successive absolute terms
is $(j+1)x/j^2\le 2x<1$ and for the first derivative it is
$x/j<1$. Thus the sum decreases and the derivative bounds 7
and 75 in Proposition~\ref{prop:asymmetric} are valid.
Use $H(v)=C(v)-2\widetilde S_1(-v)$ and
\[
 z=2d-t+\eta,\qquad P(v)=e^{-2(z+v)} .
\]
All the endpoint checks of that proposition pass for
$\widetilde S_i,H$. In particular the two factors of the
lower bound on $[-a,u]$ are nonnegative. On $(u,c]$ use the
upper bound on $U_0(k)$ for $H\le0$, and its lower bound for
$H>0$, charging $.004\cdot.003$ on the subinterval of length
$.001$ as before. On $v>c$ the lower summand remains
$-U_0(k)f_{D_0-k}$.

For $\mathrm G$ and $\mathrm H$ the four-pair estimate applies at the new $z$.
Indeed $e^{5-\beta+z}<33$, and the smallest shift for rank
credit is $z+u$. This gives the same $\kappa_{\rm sq}$ and $Z$ formulas
as in Proposition~\ref{prop:asymmetric}, with the new data.

\emph{Sixteen disjoint reflections.}
For the other two rows use the following choice of secondary
weights in the proof of Proposition~\ref{prop:fourpairs}. Set
\[
 I=\{1,3,4,5,7,9,11,12,13,15,16,17,19,20,21,23\},
\qquad 2I=\{2i:i\in I\},
\]
\[
 I'=I\setminus\{1\},\quad
 J_0=\{1,\ldots,46\}\setminus(I\cup2I).
\]
We have $I\cap2I=\varnothing$. For $1\le j\le46$ define penalties
\[
 \lambda_{2i}=2+i^2/46^2\quad(i\in I),\qquad
 \lambda_j=1+j^2/(2\cdot46^2)\quad(j\notin2I).
\]
Use secondary weights $p^j w_j$ after energy, with
$w_j=10j-\lambda_j$ for $1\le j\le46$ and
$w_j=10j+j^2$ for larger $j$. For positive $h,l$ and $j=h+l$
one has $w_j\ge w_h+w_l$. For $j>46$ this follows strictly
from $j^2>h^2+l^2$. For $j\le46$ outside $2I$ the two penalties
on the right sum to at least two and $\lambda_j\le1.5$.
For $j=2i$, $i\in I$, use
\[
 \lambda_h+\lambda_l\ge 2+(h^2+l^2)/(2\cdot46^2)
 \ge2+i^2/46^2=\lambda_j .
\]
Equality holds precisely for $h=l=i$ by strict convexity and
disjointness. Thus the simultaneous leading map has exactly the
sixteen independent shears of the form in
Proposition~\ref{prop:fourpairs}. Its two-point basis replaces each
exponent $u_{2i}$ by $\lfloor u_i/(2p^i)\rfloor$ in the reflected
weight formula. The increase in positive weight is therefore
\[
 \sum_{i\in I}p^{2i}\bigl(u_{2i}-\lfloor u_i/(2p^i)\rfloor\bigr).
\]
This gives a rank lower bound at every energy cutoff by the same
basis argument. Indeed $46\le s-1$, the weight comparisons keep
$2Z'_{2i}+(Z'_i)^{2p^i}$ at every index $2i$ and only $2Z'_j$
at each other positive slot. As $I\cap2I=\varnothing$ each
pair preserves its own $\mathfrak r_i$ and the other pair indeterminates.
The tensor product of the sixteen two-point bases therefore
diagonalizes the two support restrictions as above.

For $u<v\le\beta+2$ put $b=\beta+v$, $\sigma=z+v$ and
$e_0=10^{-14}$. The cutoff $(2k-Q_{2,0})/{\mathcal B}$ equals
$\log s+b+\sigma$. Let $Z_j$ be the independent exponential
variables of rates $j$ of Proposition~\ref{prop:fourpairs}.
Replacing the subtracted floors by their arguments decreases
the reflected weight. Its remaining rounding loss is at most
$4L/s^5< e_0$. The rank bound becomes
\[
 f_k-U_0(k)\ge\Pr\left(\sum_jZ_j\le\log s+b,\quad
 \sum_j Z_j+\sum_{i\in I}(Z_{2i}-Z_i/2)>
 \log s+b+\sigma+e_0\right).
\]
Set $V_i=Z_i/2$, $W_i=Z_{2i}$ for $i\in I$. Both variables
have rate $2i$ and all pairs are independent. Define
\[
 \begin{aligned}
 R_0&=\sum_{j=47}^{s-1}Z_j-\log s,&
 R_1&=R_0+\sum_{j\in J_0}Z_j+\sum_{i\in I'}(2V_i+W_i),\\
 \Delta&=\sigma+e_0-\sum_{i\in I'}(W_i-V_i),&
 \xi&=b-\Delta-R_1.
 \end{aligned}
\]
Restrict to $\sum_{i\in I'}W_i\le\sigma$, so that $\Delta\ge0$.
After conditioning on all variables outside the first pair,
the event is $2V_1+W_1\le b-R_1$ and
$V_1+2W_1>b+\Delta-R_1$. These are equivalent to
\[
 0\le V_1<\xi/3,\qquad
 (\xi-V_1)/2<W_1-\Delta\le\xi-2V_1.
\]
Thus there is no contribution for $\xi\le0$. Integrating the
two rate-two densities yields $e^{-2\Delta}\mathcal G(\xi)$ with the
function $\mathcal G$ of Proposition~\ref{prop:fourpairs}. Now
\[
 \xi=\beta-z-e_0-R_0-\sum_{j\in J_0}Z_j-3\sum_{i\in I'}V_i.
\]
The $W_i$ do not enter this expression. Multiplying their
densities and those of $V_i$ by
$\exp(2\sum_{i\in I'}(W_i-V_i))$ changes the two rates to
$2i-2,2i+2$, with total multiplier
\[
 P_*=\prod_{i\in I'}\frac{i^2}{i^2-1}=\frac{15548897}{11534336}.
\]
The remaining factor is $e^{-2e_0}P(v)$.
Under the changed law isolate the rate-four variable $W_3$.
Given the others, the probability that their total with $W_3$
exceeds $\sigma$ is at most
$\exp(-4\sigma+4\sum_{i\in I'\setminus\{3\}}W_i)$, even if the
exponent is positive. Taking expectations gives the exclusion
bound $C_{\rm exc}e^{-4\sigma}$, with
\[
 C_{\rm exc}=\prod_{i\in I'\setminus\{3\}}\frac{i-1}{i-3}=\frac{11495}{221}.
\]
This restriction is independent of $\xi$ under the changed law.

\emph{The finite density.}
Convolve $\mathcal G$ with the exponential densities of rates
$(2i+2)/3$ for $i\in I'$ and $j$ for $j\in J_0$, obtaining
$\mathcal K_{16}$. The remaining variable $T=\exp(-R_0)$ is $s$ times
the 47th order statistic of $s-1$ independent uniform variables,
by exponential spacings. Counting the 46 observations below the
selected one gives its density on $0<T<s$ as
\[
 \prod_{j=1}^{47}(1-j/s)\frac{T^{46}}{46!}(1-T/s)^{s-48}.
\]
Restrict to $0\le w=\beta-z-e_0+\log T\le6$ and define
\[
 y=e^{w-\beta+z},\qquad
 \mathcal R=\int_0^6 \mathcal K_{16}(w)\frac{y^{47}e^{-y}}{46!}\,dw .
\]
Here $y<97$, $T=e^{e_0}y<98$ and $dT=T\,dw$. By the
logarithmic series, for $s\ge10^5$,
\[
 \prod_{j=1}^{47}(1-j/s)\ge e^{-1128.2/s},\qquad
 (1-T/s)^{s-48}\ge e^{-T+(48T-.501T^2)/s}.
\]
Indeed $\sum_{j=1}^{47}j=1128$,
$\sum_{j=1}^{47}j^2/(2(s-47))<.2$ and
$1/(2(1-98/s))<.501$. Including $e^{-2e_0}$ and using
$T-y\le400e_0$, $T^{47}\ge y^{47}$ and $.501e^{2e_0}<.5015$,
the density multiplier relative to the integrand of $\mathcal R$
is at least
\[
 1-402e_0-\big((y-48)^2/2+.0015y^2\big)/s .
\]
Indeed $1128.2-48y+.5015y^2\le (y-48)^2/2+.0015y^2$
since $48^2/2=1152$. Apply $e^x\ge1+x$ to the resulting
logarithmic bound.
Since $0\le \mathcal K_{16}\le.104$ by the bound on $\mathcal G$ in
Proposition~\ref{prop:fourfloor}, the integrated numerator
is at most $.104(24+.0015\cdot2256)<6.2$. Here the first two
moments of $y^{46}e^{-y}\,dy/46!$ are $47,2256$ and the
nonnegative error is integrated on the whole positive axis.
In particular the integral of $(y-48)^2/2$ against that density
is $(2256-96\cdot47+48^2)/2=24$.
It follows from $1-402e_0>.99999$ and $6.2/s\le.000062$ that
\[
 \begin{aligned}
 U_0(k)&\le f_k-\kappa_{\rm sq} P(v)(1-C_{\rm exc}e^{-4(z+v)}) \quad(u<v\le\beta+2),\\
 \kappa_{\rm sq}&=P_*\bigl(.99999\mathcal R-.000062\bigr).
 \end{aligned}
\]
The bound for $\mathcal R$ in the table below gives
$\kappa_{\rm sq}>0$, and the code checks
$C_{\rm exc}e^{-4(z+u)}<1$. Thus the retained fraction is
positive over the full interval.

\emph{Integrating the exclusion.}
Let $Z$ be as in Proposition~\ref{prop:asymmetric} with our
$P,H$. The coefficient multiplying $\kappa_{\rm sq} P(v)$ in the two
integrals is $-H(v)$ on $(u,c]$ and $C(v)$ on $(c,\beta+2]$.
In both intervals it is at most one, even where it is negative.
Hence removing the excluded part costs at most
\[
 \kappa_{\rm sq} C_{\rm exc}\int_u^\infty e^{-6(z+v)}\,dv
       =\kappa_{\rm sq} C_{\rm exc} e^{-6(z+u)}/6 .
\]
At the lattice level the additional error is at most $2/{\mathcal B}$ by
monotonicity and $\kappa_{\rm sq} C_{\rm exc}e^{-6(z+u)}<1$. Thus the new credit
is $\kappa_{\rm sq} Z'$ with $Z'=Z-C_{\rm exc}e^{-6(z+u)}/6$. For $\mathrm G$ and $\mathrm H$ take
$Z'=Z$. The allowance $100/{\mathcal B}$ still covers the lattice errors,
since the five product estimates and the two middle losses in
Proposition~\ref{prop:asymmetric} together cost at most $37/{\mathcal B}$
and the new multiplier $\kappa_{\rm sq}$ is below $5/4$ by $\mathcal K_{16}\le.104$.
Consequently the lower bound remains
\[
 I_-+I_+-I_\infty+\kappa_{\rm sq} Z'-4.5\cdot10^{-6}.
\]

The integer enclosures in \texttt{alt.py} and \texttt{alt16.py}
use the same midpoint errors as Proposition~\ref{prop:asymmetric}
for the five integrals defining $I_-,I_+,I_\infty,Z$.
For $\mathcal R$ in the sixteen-pair case the error bound is
$3300\cdot6^3/(24\cdot50000^2)<.000012$, with the same
midpoint rule. The directed squarings use $|\omega|\le300$ for the exponential argument $\omega$ here,
allowing exponents from the larger convolution. To verify the
derivative bound, observe that
$D_{47}=y^{47}e^{-y}/46!$ attains its maximum at $47$ and
$D_{47}<3$ by directed evaluation there.
In the $w$ variable,
$D_{47}'=(47-y)D_{47}$ and
$D_{47}''=((47-y)^2-y)D_{47}$. Convolution preserves the
bounds $|\mathcal G'|\le8$, $|\mathcal G''|\le12$ off zero, without boundary
contributions since $\mathcal G(0)=\mathcal G'(0)=0$. Thus
\[
 |(\mathcal K_{16}D_{47})''|
 \le12\cdot3+16\cdot50\cdot3+.104(50^2+97)3<3300.
\]
The 29 new rates and the three rates in $\mathcal G$ are all distinct,
as checked by rational arithmetic, so the convolution rule of
Proposition~\ref{prop:fourpairs} applies term by term.
Explicitly there are $15$ rates $(2i+2)/3$ and $14$ indices in
$J_0$. The former are distinct and exceed two. Those that are
integral belong to $I\cup2I$, as direct substitution in the
list shows. Since $1,2\notin J_0$, no pole is repeated. For the
square correction the programs evaluate the two quintics
separately, selecting opposite endpoints for opposite signs.
The script \texttt{alt16.py} imports the rational convolution
and rate constants from \texttt{reflection16central.py}.
The script \texttt{local\_inputs.py} also checks the six cyclic
rows, their averages and the midpoint and density allowances.
All entries are in units of $10^{-9}$, rounded down except for
$I_\infty$, which is rounded up. The last column uses the
internal endpoints.
\[
\begin{array}{c|rrrrrrr}
 &I_-&I_+&I_\infty&\mathcal R&Z'&\kappa_{\rm sq} Z'&\text{margin}\\\hline
 \mathrm G&1257846522&-42397809&1215749754&55852303&4416235&307021&1481\\
 \mathrm H&1294902485&-41580270&1253611094&54541135&4336729&294440&1062\\
 \mathrm G_{16}&1257843915&-42400795&1215749754&52956267&4391218&313109&1976\\
 \mathrm H_{16}&1294900091&-41574926&1253619191&51671914&4314192&300147&1623
\end{array}
\]
Even the separately rounded columns give margins of at least
$1480,1061,1975,1621$ units in row order, all above $1000$. The energy tail estimate therefore
produces the intermediate forms. The added square loss cancels
in the cyclic product, because $\eta_0+2\eta_1=0$.
For the directional bound, $(a+2c)/3\le a_*-10^{-7}$ for all
four rows. The remaining weight $D-3D_0$ is handled exactly as
in Proposition~\ref{prop:asymmetric}.
\end{proof}

\begin{corollary}[Smaller weight for the cyclic product]\label{cor:alt-mesh}
For any row in Proposition~\ref{prop:asymmetric} or
Proposition~\ref{prop:alt-square}, suppose $s\ge10^{10}$ and
$p$ is odd. In the same field and charts take a positive integer
$N$ with
\[
 3\mid N,\qquad L=\log s+\beta,\qquad
 24sL/N\le10^{-6},\qquad D=Np^{s-1}.
\]
Then a nonzero weight-$D$ form $F$ of energy at most $1.019sD/L$
exists before imposing an evaluation, with orders in each chart
$\Gamma$ given by
\[
 \operatorname{ord}_X F_{\Gamma}\ge D(1/2-a_* /(2L)),\quad
 v_{G_0} F_{\Gamma}(G^n,Y)\ge(n-1)D(1/2-\rho/(2L))\quad(n\ge2).
\]
In particular $\mathrm H_{16}$ uses $(\beta,\rho,a_*)=(2.754,1.2681443,1.074)$.
\end{corollary}
\begin{proof}
Set $D_0=D/3$, ${\mathcal B}=D_0/(2L)$, $\theta_{\rm mesh}=12L/N$.
For independent exponential slots $Z_j$ of rates $j$, rounding
$x_j=p^j\lfloor {\mathcal B}Z_j/p^j\rfloor/{\mathcal B}$ costs at most
$\sum_{j=1}^{s-1}p^j/{\mathcal B}<2p^{s-1}/{\mathcal B}=\theta_{\rm mesh}$.
We have $s\theta_{\rm mesh}\le5\cdot10^{-7}$, $2\theta_{\rm mesh}<10^{-14}$ and
$1/{\mathcal B}\le\theta_{\rm mesh}$. For $y=e^{-x}$ the distribution of
$\sum_j x_j-\log s$ is bounded below by $(1-y/s)_+^{s-1}$,
and above by $(1-e^{-\theta_{\rm mesh}}y/s)_+^{s-1}$.
The lower finite correction of Proposition~\ref{prop:fourfloor}
uses only the former estimate. For the upper bound, the logarithm
of the latter expression plus $y$ is at most
\[
 \frac{(1+s\theta_{\rm mesh})y-(1-1/s)e^{-2\theta_{\rm mesh}}y^2/2}{s}
 \le\frac{1.000001y-.49998y^2}{s}
\]
whenever the base is positive. This is the same upper estimate
used there. All the coefficients of the rounded coordinates in
the reflected lower bound are $1/2,1$ or $2$, so its total
rounding loss is below $2\theta_{\rm mesh}$. The original input bound is preserved by rounding down, and
the restriction on second slots is applied directly to the
unrounded variables. Both kernel estimates therefore retain
the shift allowance $10^{-14}$. The lattice loss $100/{\mathcal B}$
is at most $5\cdot10^{-5}/s$ and fits the preceding error budget.
The energy tail bound depends on $D_0/{\mathcal B}=2L$ and the rate
estimates, which have not changed. Finally $3D_0=D$, so the
cyclic product has no leftover weight. The same estimates
include rows $\mathrm E,\mathrm F$ by taking $\eta=0$ and the
four-pair kernel. This proves the assertion before specialization.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main:orders}]
Take rows $\mathrm G_{16}$ and $\mathrm H_{16}$ of
Proposition~\ref{prop:alt-square}. Its weight assumption gives
the first range. For the second, $24sL\le10^{-6}N$ and $3\mid N$
give the hypotheses of Corollary~\ref{cor:alt-mesh} with the same rows.
The order and energy bounds coincide in both cases. This proves
Theorem~\ref{main:orders}.
\end{proof}

\subsection{Leading terms with the original scalar hypothesis}
\label{sec:oldscalar}
The scalar input of Section~\ref{sec:aac-extract} uses the full list of
$3r+5$ coordinates. It gives a useful independent comparison.

\begin{corollary}[Two local rows with the full scalar cost]\label{cor:asym}
Assume binary elimination and the original scalar input
\eqref{eq:aac-scalar}, with its implication \eqref{eq:aac-threshold}.
For either choice
\[
 \begin{array}{c|cc}
 &\rho &6\rho/\log 2\\ \hline
 \mathrm E&1.26783&10.9745523221\ldots\\
 \mathrm G_{16}&1.267824&10.9745003851\ldots
 \end{array}
\]
the following bound holds under \eqref{eq:aac-def} as
$\delta\downarrow0$,
\[
 c<T_3\left(\frac{6\rho}{\delta\log 2}
                   +4\log_2(1/\delta)+O(1)\right).
\]
\end{corollary}
\begin{proof}
Use $j=\lceil1/\delta\rceil\ge2$. For the chosen row put
\[
 h=\max\left\{34,\left\lceil(2\rho j-1)/\log 2\right\rceil\right\},
 \quad s=2^h,\quad L=\log s+2.70,\quad N=3s^6,
\]
\[
 m=s-1,\qquad r=100j^2,\qquad
 d=\left\lfloor\frac N2(1-\rho/L)\right\rfloor .
\]
Then $s\ge10^{10}$, $2\rho j+1.70\le L\le s$, and $1\le d<N/2$.
Both rows have $a_*=1.064$. The gap $N(\rho-a_*)/(2L)$ exceeds
$N/(10L)>1$, so $d+1\le N(1-a_*/L)/2$.

For any prime $p>\max\{r,\kappa\}$ with $\kappa$ as in
\eqref{eq:aac-kappa}, use the three charts in the proof of
Lemma~\ref{lem:aac-hybrid}. At $D=Np^m$ the applicable result is
Proposition~\ref{prop:asymmetric} for $\mathrm E$ and
Proposition~\ref{prop:alt-square} for $\mathrm G_{16}$.
Both give directional orders at least $(d+1)p^m$ and power orders
at least $(e-1)dp^m$ for $2\le e\le r$. In particular both separate
weights in the identity chart are at most $(N-d-1)p^m$.
We apply the \emph{proof} of Lemma~\ref{lem:aac-hybrid}, whose
statement fixed a different $N$. From the independent-factor
step onward it uses just these bounds, $D=Np^m$ and $p>\max\{r,\kappa\}$.
Indeed taking roots of units uses $e<p$, the differentiation bound
is in the normalized weights, and the projection uses the same $N,d$
in the two support bounds. Thus we obtain the required certificate
without prescribing an evaluation. The size $k$ in
\eqref{eq:aac-kappa} dominates $s,2,3r+5$ by $N\ge s$ and
$(r+2)^3\ge3r+5$.

After division by $r$, the inequality to check is
\[
 (2j+1-6j/r)d-jN\ge j(12s^2+1).
\]
Replacing $d$ by its unfloored value on the left gives
$N[(1-6j/r)(L-\rho)-2\rho j]/(2L)$.
The bracket is increasing in $L$. At $L=2\rho j+1.70$ it equals
\[
 1.70-\rho-0.12\rho-\frac{0.06}{j}(1.70-\rho)
 \ \ge\ 1.70-\rho-0.12\rho-0.03(1.70-\rho).
\]
The two lower bounds in row order are $0.2670653$ and $0.26707184$.
The floor costs at most $2j+1$. Since $j\le s$,
\[
 0.13N/L\ge0.39s^5>12s^3+3s+1\ge j(12s^2+1)+2j+1.
\]
This verifies the original scalar condition. Its strict conclusion
forces $\log c<B$ even at $\delta=1/j$.

For clarity, $\ell(N)=6h+2$, $h=O(j)$, and the full-list parameters
satisfy $C=O(j^2)$, $z^2=O(j)$, $q=O(s)$. In the recursion preceding
\eqref{eq:aac-j} this gives
\[
 b_\kappa,b_k,b_X,b_U=O(js),\quad
 b_V=O(j^3s^2),\quad b_A,b_M=O(j^4s^2),\quad
 b_L,b_F,J=O(j^4s^3).
\]
Here the two summands depending on $C$ in $b_A$ are bounded by
$O(j^2\cdot j\cdot s^2\cdot j)$ and $O(j^2s\cdot js)$.
Thus $u=\log_2(J+1)\le3h+4\log_2 j+O(1)$ works in
\eqref{eq:aac-tower}. Substitution of $h=2\rho j/\log 2+O(1)$
and $j=1/\delta+O(1)$ proves the result.
\end{proof}
The second row recovers the leading term of Theorem~\ref{main:height}.
The constant inside $O(1)$ has not been optimized here. The finite
argument $525.495$ uses the separate arithmetic hypothesis and the
specific full certificate with subsequent coordinate deletion.

\section{Charging only the excess multiplicity}\label{sec:excess}

We refine the arithmetic decomposition of Alp\"oge, Anonymous and Claude
\cite[\texttt{M63695}, lines 8--48 and \texttt{M53227}, lines 43--273]{AACcode}.
The refinement changes neither the three charts nor the cost functions
in Section~\ref{sec:aac-extract}. It changes the scalar inequality
sufficient for the strict threshold. In particular, we need the
intermediate inputs described below, since the implication with the old
scalar hypothesis alone would not justify the change.

\subsection{The integer estimate}
\begin{lemma}\label{lem:excess-integer}
For integers $r\ge2$ and $v\ge1$, put
\[
 t=\left\lceil\frac{v}{r+1}\right\rceil,\qquad
 e=\min\{r,\lfloor v/t\rfloor\},\qquad h=v-et.
\]
Then $1\le e\le r$, $t\ge1$, $h\ge0$, and
\begin{equation}\label{eq:excess-integer}
 (e-1)t\ \ge\ \frac{r-1}{r+1}(v-1).
\end{equation}
\end{lemma}
\begin{proof}
Since $1\le t\le v$, the integrality and sign conditions follow.
The loss on the left, relative to $v-1$, is $h+t-1$.
If $v<t(r+1)$ then $\lfloor v/t\rfloor\le r$, so $h\le t-1$.
Since $(t-1)(r+1)<v$ and both sides are integers,
\[
 h+t-1\le2(t-1)\le 2(v-1)/(r+1).
\]
If $v=t(r+1)$, then $e=r$ and $h=t$. Hence
$h+t-1=2t-1\le 2t-2/(r+1)=2(v-1)/(r+1)$.
Subtract the loss bound from $v-1$.
\end{proof}

For a positive integer $x$ let $\operatorname{rad}(x)=\prod_{p\mid x}p$ and denote by $v_p(x)$ the exponent of a
prime $p$ in $x$. For each $p\mid x$, use the lemma at $v=v_p(x)$
and write $t_p,e_p,h_p$ for its three integers. Define the products
\[
 w(x)=\prod_{p\mid x}p^{h_p},\qquad
 u_e(x)=\prod_{\substack{p\mid x\\e_p=e}}p^{t_p}\quad(1\le e\le r).
\]
Empty products equal one, including when $x=1$. Each prime occurs in
at most one $u_e(x)$, so these integers are pairwise coprime.
No condition on $\gcd(w(x),u_e(x))$ is needed. Summing prime by prime gives
\begin{align}
 x&=w(x)\prod_{e=1}^r u_e(x)^{e},&
 \sum_{e=1}^r e\log u_e(x)&\le\log x,\label{eq:excess-factor}\\
 \sum_{e=1}^r(e-1)\log u_e(x)
 &\ge\frac{r-1}{r+1}\big(\log x-\log\operatorname{rad}(x)\big).
 \label{eq:excess-charge}
\end{align}
Indeed, the coefficient of $\log p$ in the last sum is $(e_p-1)t_p$.
The earlier bound of \cite[\texttt{M41697}, lines 87--89]{AACcode}
has right side $(1-2/r)\log x-\log\operatorname{rad}(x)$.
Subtracting that lower bound from \eqref{eq:excess-charge} gives
$\frac{2}{r(r+1)}\log x+\frac{2}{r+1}\log\operatorname{rad}(x)$,
positive for $x>1$ and zero at $x=1$.

\subsection{Evaluation, arithmetic vanishing and certificate membership}\label{sec:aac-transfer}
Keep $s\ge2$, $m=s-1$, $r\ge2$, $2d\le N$,
$\kappa,k$ from \eqref{eq:aac-kappa} and $k\ge\max\{3r+5,s,2\}$.
We state the arithmetic vanishing input for two rows and prove
the complementary membership assertion. The distinction between evaluating an integer polynomial
by Witt operations and taking its image on zeroth slots matters here.

Let $\mathcal I,\mathcal J,\mathcal F$ be finite index sets for
coordinates, relations and columns. For each coordinate $l\in\mathcal I$
write $Z_l$ for an ordinary indeterminate and
$\mathbf Z_l=(Z_{l,0},\ldots,Z_{l,m})$ for its Witt variable.
Let $P_i$ for $i\in\mathcal J$ and $F_{h,f}$ for $h=0,1$,
$f\in\mathcal F$, be ordinary integer polynomials in the $Z_l$.
Let $g_{h,f}$ be nonnegative integer multiplicities, $\tau_l$
nonnegative real coordinate weights and $\gamma_h$ nonnegative real
thresholds. For each prime $p>k$ use the slot ring
\[
 \mathcal A_p=K_p[Z_{l,t}\mid l\in\mathcal I,\ 0\le t\le m].
\]
For a vector of nonnegative real weights $\omega$, let
$\mathcal P_\omega(u)$ be the $K_p$-span of monomials in this
ring of weight at most $u$ when $Z_{l,t}$ has weight
$\omega_l p^{t-m}$. Use $\mathbf1$ for the all-ones vector.

The following maps describe the evaluation conventions in
\cite[\texttt{M36453}, lines 34--47, 62--70 and 89,
\texttt{M58801}, line 18, \texttt{M56484}, lines 78--101]{AACcode}.
\begin{enumerate}[label=(\roman*)]
\item Evaluate $P_i$ on the $\mathbf Z_l$ in the Witt ring
$\W_s(\mathcal A_p)$, mapping integers to integer multiples of
its identity. Denote the resulting Witt vector by $P_i^W$.
Take a formal Witt variable for each $i\in\mathcal J$.
The space $\mathcal R\subseteq\mathcal A_p$ is the image of the
span of their slot monomials of normalized weight in $[1,k]$,
with all coordinate weights one, under substitution of the
$P_i^W$. Both bounds are imposed \emph{before} substitution.
\item For an ordinary polynomial $F$ let
$\iota_p(F)=\overline F((Z_{l,0}^{p^m})_l)$, where coefficients
are reduced in $K_p$. This extends the map for two variables
in Section~\ref{sec:aac-extract}. Set
$V_{h,f}=\iota_p(F_{h,f})^{g_{h,f}}$, with exponent zero giving one.
\item Given an integral point $\boldsymbol\xi=(\xi_l)_l$, define
$\operatorname{ev}_{p,\boldsymbol\xi}:\mathcal A_p\to K_p$ by sending
$Z_{l,t}$ to slot $t$ of $\xi_l\cdot1$ in $\W_s(K_p)$.
This integer lift has zeroth slot $\overline{\xi_l}$.
In particular
\[
 \operatorname{ev}_{p,\boldsymbol\xi}(\iota_p(F))
 =\overline F\big((\overline{\xi_l}^{\,p^m})_l\big)
 =\overline{F(\boldsymbol\xi)}^{\,p^m}.
\]
The last equality uses Frobenius on the prime subfield, which
fixes every reduced coefficient. See also
\cite[\texttt{M03901}, lines 10--21]{AACcode}.
\end{enumerate}

For subspaces the product denotes the span of pairwise products
and $\langle V\rangle$ denotes the span of a single element.
Starting at $\mathcal N_0=0$, for $h=0,1$ define
\begin{equation}\label{eq:thin-null}
 \mathcal N_{h+1}=\mathcal N_h+
 \left(\mathcal P_{\mathbf1}(k)\cap\mathcal P_\tau(\gamma_h)
 \cap\bigcap_{f\in\mathcal F}
 \left[(\langle V_{h,f}\rangle+\mathcal R+\mathcal N_h)
            \mathcal P_{\mathbf1}(k)\right]\right).
\end{equation}
This is the recursion of \cite[\texttt{M56484}, lines 80--86]{AACcode}.
The product in a column is a product of vector spaces, with its
second factor of bounded weight.

\paragraph{General arithmetic vanishing input.}
Let $1\le A_{\rm card}\le k$ bound the three cardinalities and
let $B$ be \eqref{eq:aac-cost} for this cap. For an integer $y$ write
$\mathfrak h(y)=\log\max\{1,|y|\}$. Suppose there exist a real
scale $\mathcal H\ge B$, an integral point $\boldsymbol\xi$ as above
and an integer $M\ne0$ satisfying the following conditions.
\begin{enumerate}[label=(\roman*)]
\item For every $l$, $0\le\tau_l\le1/4$ and
$\mathfrak h(\xi_l)\le\tau_l\mathcal H$. Also
$\mathfrak h(M)\le k\mathcal H$.
\item Every $P_i,F_{h,f}$ has total degree at most $k$ and each
of its integer coefficients $y$ satisfies $B\mathfrak h(y)\le\mathcal H$.
All $P_i(\boldsymbol\xi)$ vanish over the integers.
\item In each row $h$, $g_{h,f}\le k$ for every $f$. The values
$F_{h,f}(\boldsymbol\xi)$ are positive, pairwise coprime within
that row and have logarithms at most $\mathcal H/4$. One has
\[
 0\le\gamma_h,\qquad
 \gamma_h+\frac1k
 \le\sum_{f\in\mathcal F}g_{h,f}
              \frac{\log F_{h,f}(\boldsymbol\xi)}{\mathcal H}.
\]
\end{enumerate}
The input gives a prime $p>k$ with $p\nmid M$ and
$\operatorname{ev}_{p,\boldsymbol\xi}(\mathcal N_2)=0$.
This is the two-row instance of
\cite[\texttt{M56484}, lines 13 and 88--101,
\texttt{M09223}, lines 38--41,
\texttt{M51623}, lines 32--33]{AACcode}
(the last theorem is \texttt{w794403}). It allows arbitrary finite
sets with the specified cardinality bound. The increase of the two
size parameters by two was explained after \eqref{eq:aac-cost}.

\paragraph{Full system and certificate implication.}
For the membership assertion take $3r+5$ ordinary variables, denoted by
$A_0,A_1$, $\mathsf w_i$ and $\mathsf u_{i,e}$ for
$0\le i\le2$, $1\le e\le r$. Write $A_2=A_0+A_1$ as a polynomial,
so that no extra coordinate is introduced. Use the three relations
\[
 P_i=A_i-\mathsf w_i\prod_{e=1}^r\mathsf u_{i,e}^{\,e}.
\]
There are $3r+2$ columns, one for each $(i,e)$ and two extra
columns denoted by $f_1,f_2$. Put
$g_e=\max\{0,(e-1)d-4s^2e\}$. An entry of the following table
gives $(F_{h,f},g_{h,f})$.
\[
\begin{array}{c|ccc}
 h\backslash f &(i,e)&f_1&f_2\\ \hline
 0&(\mathsf u_{i,e},g_e)&(1,0)&(1,0)\\
 1&(1,0)&(A_1,3\kappa+2)&(A_2,3\kappa+2)
\end{array}
\]
For $\tau_l\in[0,1/4]$ define
\[
 \gamma_0=d(\tau_{A_0}+\tau_{A_1})+(N-2d)/4,\qquad
 \gamma_1=(2\kappa+1)/2 .
\]
In the source $e$ is indexed from zero, so its index is $e-1$
in our notation, and natural-number subtraction produces the
positive part in $g_e$
\cite[\texttt{M41697}, lines 15--32 and 39--45]{AACcode}.

\begin{lemma}[AAC certificate implication]\label{lem:aac-membership}
Suppose the certificate of Section~\ref{sec:aac-extract} holds for
all primes in its specified range. For every prime $p>k$ and every
such $\tau$, with $m\ge1$, $2d\le N$ and $k$ as in
\eqref{eq:aac-kappa}, one has
\begin{equation}\label{eq:aac-membership}
 \iota_p\big((A_1(A_0+A_1))^{2\kappa+1}\big)\in\mathcal N_2
\end{equation}
for the full system.
\end{lemma}
\begin{proof}
This is \texttt{w747859} of \cite[\texttt{M41697}, lines 83--85,
\texttt{M51623}, lines 28--29]{AACcode}. We include the two
steps to exhibit the weight bounds needed later. The inequality
$p>k$ implies $p>\max\{r,\kappa\}$, so use the certificate at $p$.

\emph{First row.}
Regard each first factor $A$ in the certificate as a polynomial in
the two summand vectors, here denoted by $\mathbf A_0,\mathbf A_1$.
We show $A\in\mathcal N_1$, following
\cite[\texttt{M10113}, lines 9--74,
\texttt{M77618}, lines 13--92,
\texttt{M12917}, lines 62--150]{AACcode}.
For a monomial with individual normalized weights $b_0,b_1$, one has
\[
 (b_0-d)_++(b_1-d)_+\le N-2d,\qquad x_+=\max(0,x).
\]
If both exceed $d$, use $b_0+b_1\le N$. If only one exceeds $d$,
use $b_i\le N-d$. If neither does, use $2d\le N$.
Thus its $\tau$-weight is at most
$d(\tau_{A_0}+\tau_{A_1})+(N-2d)/4=\gamma_0$.
The total normalized weight is at most $N\le k$.
Any column with multiplicity zero has $V_{0,f}=1$ and imposes
no additional restriction.

Fix a remaining column $(v,e)$, so $g_e>0$ and $e\ge2$.
Denote the Witt variables corresponding to $\mathsf w_v$ and
$\mathsf u_{v,e}$ by $\mathbf w_v$ and $\mathbf u_{v,e}$. Set
\[
 G=\mathbf u_{v,e},\qquad
 Z=\mathbf w_v\prod_{\substack{1\le e'\le r\\e'\ne e}}
                 \mathbf u_{v,e'}^{\,e'},\qquad
 Y=\begin{cases}\mathbf A_0&v=1,\\\mathbf A_1&v=0,2.\end{cases}
\]
In each case the summand pair equals $C_v(G^e Z,Y)$ plus a
Witt increment $\boldsymbol\Delta$ in just one vector, equal to
$P_v^W$ in the second vector for $v=1$ and in the first for $v=0,2$.
For $v=2$ this uses
$(G^e Z-\mathbf A_1)+P_2^W=\mathbf A_0$.
Consequently the coefficient definition gives
\[
 A=\sum_I (\partial^{[I]}A)(C_v(G^e Z,Y))\,
                     \boldsymbol\Delta^I ,
\]
where $\boldsymbol\Delta^I$ is an ordinary slot monomial.
Only terms with $\nu(I)\le N$ can occur by the weight loss in
coefficient extraction.

For these terms we spell out the substitution bound. A product of
two Witt variables in slot $t$ is bihomogeneous of weight $p^t$ in
each variable. Indeed this holds for the product of the two ghost
components, and all lower-slot contributions have these same two
weights by induction. Addition and subtraction have total weight
$p^t$ by the same argument. Thus every slot $t$ of $C_v(G^e Z,Y)$
and $\boldsymbol\Delta$ has ordinary weight at most
$(1+r(r+1)/2)p^t\le(r^2+1)p^t$ in the full variables.
The substituted derivative has normalized weight at most
$(r^2+1)(N-\nu(I))$, and the entire term at most $(r^2+1)N\le k$.

If $\nu(I)\ge1$, the monomial $\boldsymbol\Delta^I$ is either zero
or the evaluation of a formal relation monomial of weight in $[1,k]$.
It lies in $\mathcal R$, and the other factor has weight at most $k$.
If $\nu(I)<1$, then $4m+3+\nu(I)\le4s$ and
$e+m+1=e+s\le es$ since $e,s\ge2$. Thus \eqref{eq:aac-jet}
guarantees divisibility by $G_0^{p^m g_e}$ before substituting
the specific $G,Z,Y$. After substitution this power is exactly
$V_{0,(v,e)}$. Removing that monomial from the entire term
can only decrease its weight. In both cases the term lies in the
required column product. This proves $A\in\mathcal N_1$ and hence
\[
 \iota_p(f)\in\mathcal N_1\mathcal P_{\mathbf1}(\eta)
\]
for the binary output $f$ of the certificate, now on $A_0,A_1$.

\emph{Second row.}
We give the binary polynomial step of
\cite[\texttt{M34862}, lines 33--108]{AACcode}.
Set $T=(A_1(A_0+A_1))^{2\kappa+1}$ and $n=4\kappa+2$.
The weight of $\iota_p(T)$ is $n\le k$ and its $\tau$-weight is
at most $n/4=\gamma_1$. The columns of multiplicity zero are
therefore satisfied. In either remaining column write $\ell_0$
for its linear form $A_1$ or $A_0+A_1$. Let $S_t$ be the space
of binary forms over $K_p$ homogeneous of degree $t\ge0$.
We claim
\[
 T=fq_1+\ell_0^{\,3\kappa+2}q_2,\qquad
 q_1\in S_{n-\eta},\qquad q_2\in S_{n-(3\kappa+2)}
\]
with zero allowed in either degree. Indeed factor $f=\ell_0^h f_0$ with $\ell_0\nmid f_0$. Since
$h\le\eta\le\kappa$, the form $T$ is divisible by $\ell_0^h$.
Let $n'=n-h$, $d'=\eta-h$, $b'=3\kappa+2-h$. Consider
\[
 S_{n'-d'}\oplus S_{n'-b'}\longrightarrow S_{n'},\qquad
 (Q_1,Q_2)\longmapsto f_0 Q_1+\ell_0^{b'}Q_2 .
\]
Since $f_0$ and $\ell_0$ are coprime, a kernel pair has the form
$(\ell_0^{b'}U,-f_0 U)$ with $U\in S_{n'-d'-b'}$, and conversely.
Here $n'-d'-b'=\kappa-\eta+h\ge0$.
The $t+1$ monomials $A_0^i A_1^{t-i}$ for $0\le i\le t$
form a basis of $S_t$. Thus the image dimension equals
\[
 (n'-d'+1)+(n'-b'+1)-(n'-d'-b'+1)=n'+1 .
\]
The map is onto. Choose a preimage of $T/\ell_0^h$ and multiply
the equality by $\ell_0^h$, proving the claim even if $f$ is constant.
After $\iota_p$, the first product belongs to
$\mathcal N_1\mathcal P_{\mathbf1}(k)$ since
$\eta+(n-\eta)=n\le k$.
The second belongs to $\langle V_{1,f_*}\rangle\mathcal P_{\mathbf1}(k)$
where $f_*$ denotes the chosen extra column, because $n-(3\kappa+2)\le k$.
Both column conditions follow separately, proving
\eqref{eq:aac-membership} by \eqref{eq:thin-null}.
\end{proof}

\subsection{Reduction to two inequalities}
Exchange the summands if needed so that $a\le b$ and write
$x_0=a$, $x_1=b$, $x_2=c$.
\begin{lemma}[Two rows]\label{lem:aac-two-rows}
Assume the general arithmetic vanishing input and the certificate. Use
$A_{\rm card}=3r+5$ and suppose $H\ge B$. There cannot exist
positive integers $w_i,u_{i,e}$, $0\le i\le2$, $1\le e\le r$,
satisfying
\begin{align}
 x_i&=w_i\prod_{e=1}^r u_{i,e}^{e},\qquad
 \text{all the $u_{i,e}$ pairwise coprime},\label{eq:excess-array}\\
 \sum_{i=0}^2\sum_{e=1}^r g_e\log u_{i,e}
 &\ge d\log(ab)+(N-2d)H+4H/k,\label{eq:excess-row1}\\
 (3\kappa+2)\log(bc)&\ge2(2\kappa+1)H+4H/k.
 \label{eq:excess-row2}
\end{align}
\end{lemma}
\begin{proof}
We combine arithmetic vanishing and membership after decomposition,
as in \cite[\texttt{M03901}, lines 42--83]{AACcode}.
Assume an array exists. Set $\mathcal H=4H$, $M=bc$ and assign
$a,b,w_i,u_{i,e}$ to the respective ordinary variables. Each assigned
integer is at least one and at most $c$ by \eqref{eq:excess-array}.
Use $\tau_{A_0}=\log a/(4H)$, $\tau_{A_1}=\log b/(4H)$ and
weight $1/4$ on every other coordinate. Then $0\le\tau_l\le1/4$
and $\mathfrak h(\xi_l)\le\tau_l\mathcal H$. Also $bc>0$ and
$\log(bc)\le2H\le k\mathcal H$.

All three relations vanish at this point. Their total degrees are
at most $1+r(r+1)/2\le r^2+1\le k$. The row polynomials have degree
at most one. All coefficients belong to $\{0,1,-1\}$, so their
heights are zero. This verifies the size conditions directly.
The first row evaluates to the $u_{i,e}$ and two ones, and the
second to $3r$ ones followed by $b,c$. Both rows have positive
entries at most $c$. The first is pairwise coprime by hypothesis
and the second by $\gcd(b,c)=\gcd(b,a)=1$. Every multiplicity
is at most $k$ since $g_e\le rd\le rN$ and
$3\kappa+2\le4\kappa+2\le k$. Both $\gamma_h$ are nonnegative
because $2d\le N$. Dividing \eqref{eq:excess-row1} and
\eqref{eq:excess-row2} by $4H$ gives exactly the two margins
$\gamma_h+1/k$.

The general arithmetic input gives a prime $p>k$ avoiding $bc$
and vanishing on $\mathcal N_2$. Evaluating \eqref{eq:aac-membership}
at that same prime gives
\[
 0=\big(\overline b^{\,p^m}
        (\overline a^{\,p^m}+\overline b^{\,p^m})\big)^{2\kappa+1}
  =\overline{bc}^{\,p^m(2\kappa+1)} .
\]
The second equality is the Frobenius identity and $a+b=c$.
The final power is nonzero in $K_p$ since $p\nmid bc$.
\end{proof}

\subsection{The improved sufficient condition}
\begin{theorem}\label{thm:excess}
For $j,r\ge2$ integral, with the parameters and hypotheses of
Lemma~\ref{lem:aac-two-rows} except the condition $H\ge B$, the strict threshold \eqref{eq:aac-threshold} holds
if
\begin{equation}\label{eq:excess-scalar}
 j(r+1)(N+12s^2+1)\le(2j+1)(r-1)d.
\end{equation}
\end{theorem}
\begin{proof}
Assume $H\ge B$ and $\log R\le(1-1/j)H$.
Take $w_i=w(x_i)$ and $u_{i,e}=u_e(x_i)$. Then
\eqref{eq:excess-factor} gives \eqref{eq:excess-array}. Distinct $x_i$ are pairwise coprime as
indexed integers, since each of $\gcd(a,c)$ and $\gcd(b,c)$ equals
$\gcd(a,b)=1$. In particular
$\sum_i\log\operatorname{rad}(x_i)=\log R$.
Put $\alpha=(r-1)/(r+1)$ and $P=\log(ab)$. We have $0\le P\le2H$.
The inequality $g_e\ge(e-1)d-4s^2e$ can be multiplied by
$\log u_{i,e}\ge0$. Thus \eqref{eq:excess-factor} and
\eqref{eq:excess-charge} give
\begin{align*}
 \sum_{i,e}g_e\log u_{i,e}
 &\ge \alpha d(P+H-\log R)-4s^2(P+H)\\
 &\ge \alpha d(P+H/j)-12s^2 H\\
 &\ge dP+\big((2+1/j)\alpha d-2d-12s^2\big)H .
\end{align*}
In the last line we used $(1-\alpha)dP\le2(1-\alpha)dH$.
Dividing \eqref{eq:excess-scalar} by $j(r+1)$ shows that the
coefficient in parentheses is at least $N-2d+1$.
As $k\ge4$ by \eqref{eq:aac-kappa}, this proves \eqref{eq:excess-row1}.

Finally $H\ge B\ge2$ implies $c\ge4$. Since $b\ge c/2$,
$\log b\ge H-\log 2\ge H/2$. Thus
\[
 (3\kappa+2)\log(bc)
 \ge (9\kappa/2+3)H
 \ge \big(2(2\kappa+1)+4/k\big)H,
\]
proving \eqref{eq:excess-row2}. The array now contradicts Lemma~\ref{lem:aac-two-rows}.
\end{proof}

After normalizing the left side to $N+12s^2+1$, the coefficient of $d$ on the right becomes
$(2+1/j)(1-2/(r+1))$ in place of $2+1/j-6/r$.
For real $L_0>\rho>0$ and $d=\lfloor N(L_0-\rho)/(2L_0)\rfloor$,
the margin over $jN$ before the floor is
\[
 \frac{N}{2L_0}
 \left[\left(1-\frac{4j+2}{r+1}\right)(L_0-\rho)-2j\rho\right].
\]
Indeed, after division of \eqref{eq:excess-scalar} by $r+1$,
the multiplier of $d$ equals $2j+1-(4j+2)/(r+1)$. Insert the
unrounded value, subtract $jN$, and use
$2j(L_0-\rho)-2jL_0=-2j\rho$.
The floor costs less than $(2j+1)(r-1)/(r+1)\le2j+1$ in this comparison.

\section{Choosing a smaller set of factors for each triple}
\label{sec:thinning}

The bound on the exponent $e$ and the number of coordinates in the
transfer serve different purposes. Keeping the same bound $r$ for
the certificate, we can use fewer coordinates in the height estimate.
The choice of coordinates may depend on the triple, since the
arithmetic transfer is uniform over all polynomials satisfying its
size conditions.

\subsection{An averaging argument with a fixed cardinality}
Fix an integer $r\ge2$. For $2\le e<r$ define integers $t_e^*$ and rational numbers $\pi_e$ by
\begin{equation}\label{eq:thin-weight}
 t_e^*=\left\lfloor\frac{r-1}{r-e}\right\rfloor,\qquad
 \pi_e=\min\left\{\frac12,\
 \frac{2\big(r-1-t_e^*(r-e)\big)}{(r+1)t_e^*}\right\}.
\end{equation}
The numerator in the second term is nonnegative by the floor.
For the endpoints put $\pi_1=\pi_r=0$. Set
\[
 D_r=1+\left\lfloor\sum_{e=2}^{r-1}\pi_e\right\rfloor .
\]
\begin{lemma}\label{lem:thin}
There is a set $E\subseteq\{2,\ldots,r\}$ of size $r-D_r$
such that, for the three $x_i$ of Section~\ref{sec:excess},
\eqref{eq:excess-array} holds with $u_{i,e}=1$ for $e\notin E$ and
\begin{equation}\label{eq:thin-score}
 \sum_{i=0}^2\sum_{e\in E}(e-1)\log u_{i,e}
 \ge\frac{r-1}{r+1}\big(\log(abc)-\log R\big).
\end{equation}
\end{lemma}
\begin{proof}
Start with the choices $v,t,e,h$ of Lemma~\ref{lem:excess-integer}.
For $2\le e<r$ they have additional slack. Indeed
$h\le t-1$ and
\[
 (t-1)(r+1)+1\le v=te+h\le t(e+1)-1.
\]
Thus $t(r-e)\le r-1$ and $1\le t\le t_e^*$.
The expression $2(v-1)/(r+1)-(t-1+h)$ decreases in $h$ at fixed
$e,t$. Using $h=t-1$ for a lower bound gives
\begin{align*}
 \frac1t\left(\frac{2(v-1)}{r+1}-(t-1+h)\right)
 &\ge \frac{2}{r+1}\left(\frac{r-1}{t}-(r-e)\right)\\
 &\ge \frac{2}{r+1}\left(\frac{r-1}{t_e^*}-(r-e)\right)
 \ge \pi_e .
\end{align*}
Consequently $(e-1)t-\pi_e t\ge(r-1)(v-1)/(r+1)$.
The same conclusion at $e=1,r$ is Lemma~\ref{lem:excess-integer}.

Choose a real $\xi$ uniformly in $[0,1)$. In increasing order of
$e$ place successive half-open intervals of lengths $\pi_e$ starting
at zero. Mark $e$ if its interval contains a point of $\xi+\mathbb Z$.
The projection modulo one of each interval has length $\pi_e$
because $\pi_e\le1/2$. This gives the probability of a mark. Adjacent indices
cannot both be marked, since the union of their intervals has length
at most one and is half-open. The total number marked is at least
$\lfloor\sum_e\pi_e\rfloor$ for every $\xi$, by counting the shifted
integers in the full interval. Indeed, each complete unit interval
contains exactly one shifted integer, and separate such integers
cannot lie in one marking interval. This includes $r=2$, when the
sum is empty and $D_r=1$.

Use the same marks for all primes and all three integers. If a prime
was assigned to a marked $e$, change its assignment to $e-1$, keeping
$t$ and increasing the remainder $h$ by $t$. Its contribution
$(e-1)t$ loses exactly $t$. The new index is unmarked. Assignments to
index 1, old or new, contribute zero and can be absorbed into $w_i$
by adding their entire valuation to the residual product in place of
the former remainder. Each prime is still assigned to at most one
retained factor. The expected contribution at a prime of valuation
$v$ is at least $(r-1)(v-1)/(r+1)$ by the preceding inequality.
Multiply by $\log p$ and sum over the finitely many primes. Some
choice attains at least the mean, giving \eqref{eq:thin-score}.
The unmarked indices other than $1$ number at most $r-D_r$
because index $1$ is always unmarked. Add unused indices with
$u_{i,e}=1$ if necessary to attain equality in the cardinality.
\end{proof}

\subsection{Specialization of the transfer spaces}
For the full system of Section~\ref{sec:aac-transfer} and
$E\subseteq\{1,\ldots,r\}$ remove all coordinates $\mathsf u_{i,e}$
and columns $(i,e)$ with $e\notin E$. Keep both extra columns.
The reduced ordinary relations are
\[
 P'_i=A_i-\mathsf w_i\prod_{e\in E}\mathsf u_{i,e}^{\,e}
       \qquad(0\le i\le2).
\]
Use primes on rings and spaces for the reduced system, with
the same $s,k$, retained multiplicities and restricted weights.
The thresholds $\gamma_0,\gamma_1$ are unchanged as they use only
the first two coordinate weights. For each $p>k$ define a
$K_p$-algebra map $\Phi:\mathcal A_p\to\mathcal A'_p$ fixing every
retained slot and sending each deleted Witt variable to
$(1,0,\ldots,0)$.

\begin{lemma}[Specialization]\label{lem:aac-specialization}
For every such $E,p$ and $0\le\tau_l\le1/4$, the recursion
\eqref{eq:thin-null} satisfies
$\Phi(\mathcal N_h)\subseteq\mathcal N'_h$ for $h=0,1,2$.
\end{lemma}
\begin{proof}
We check each operation in
\cite[\texttt{M56484}, lines 80--86]{AACcode}.
For nonnegative weights $\omega$ with restriction $\omega'$,
\[
 \Phi(\mathcal P_\omega(u))\subseteq\mathcal P'_{\omega'}(u).
\]
A monomial with a deleted positive-index slot vanishes. A surviving
monomial loses only the weights of the deleted zeroth slots. This
proves the inclusion for both $\omega=\mathbf1$ and $\omega=\tau$.

Next $\Phi(\mathcal R)\subseteq\mathcal R'$. The specialized vector
is the multiplicative identity of the Witt ring. Since evaluation by
Witt operations is polynomial in the slots, applying $\Phi$ to each
slot of $P_i^W$ gives the corresponding slot of $(P'_i)^W$.
Any element of $\mathcal R$ has a witness on three formal relation
vectors with monomials of weights in $[1,k]$. The identical formal
polynomial is a witness for its image in $\mathcal R'$. In particular
the lower bound has not been imposed on a polynomial whose coordinate
weights can decrease under specialization.

For every retained column, $\Phi(V_{h,f})=V'_{h,f}$ because its
ordinary polynomial and multiplicity are unchanged. The claim is true
for $\mathcal N_0=0$. Suppose it holds for $h<2$ and take a polynomial
in the intersection on the right of \eqref{eq:thin-null}. Its image
satisfies both weight caps. In each retained column write the polynomial
as a finite sum of terms
\[
 (bV_{h,f}+P+Q)S,\qquad
 b\in K_p,\quad P\in\mathcal R,\quad Q\in\mathcal N_h,\quad
 S\in\mathcal P_{\mathbf1}(k).
\]
Applying $\Phi$ termwise gives a representation in the corresponding
reduced product space. The representation can differ from column
to column. This proves membership in the reduced intersection.
The other summand $\mathcal N_h$ maps into $\mathcal N'_h$ by
induction, completing the step to $h+1$.
\end{proof}

\begin{theorem}\label{thm:thin}
Assume the hypotheses of Theorem~\ref{thm:excess}, including
\eqref{eq:excess-scalar}. The strict implication
\eqref{eq:aac-threshold} holds with
$A_{\rm card}=3(r-D_r)+5$, hence
\begin{equation}\label{eq:thin-C}
 C=70\big(3(r-D_r)+5\big)
\end{equation}
in the cost and its upper bounds. Keep $r$ unchanged in
$k$, the certificate and the scalar condition. The general
vanishing input of Section~\ref{sec:aac-transfer} is needed
for the reduced index sets, and \eqref{eq:aac-membership}
only for the full system.
\end{theorem}
\begin{proof}
Suppose $H\ge B$ at the new cost and $\log R\le(1-1/j)H$.
Order $a\le b$ and use Lemma~\ref{lem:thin}. As the retained
products still have nonnegative residual exponents,
$\sum_{i=0}^2\sum_{e\in E}e\log u_{i,e}\le\log(abc)$. Thus \eqref{eq:thin-score} yields
\[
 \sum_{i=0}^2\sum_{e\in E}g_e\log u_{i,e}
 \ge d\,\frac{r-1}{r+1}(\log(abc)-\log R)-4s^2\log(abc).
\]
This is the first lower bound in the proof of Theorem~\ref{thm:excess}.
The remaining inequalities of that proof use only
\eqref{eq:excess-scalar}, $a\le b$, $H\ge2$ and the deficit.
Consequently both \eqref{eq:excess-row1} and \eqref{eq:excess-row2}
hold, since the omitted columns would have contributed zero.

There are $3(r-D_r)+5$ coordinates, three relations and
$3(r-D_r)+2$ columns. Their maximum is positive and at most $k$.
The restricted relations have degree at most
$1+r(r+1)/2\le k$ and coefficients in $\{0,1,-1\}$.
The row polynomials have degree at most one with the same coefficient
bound. Use $\mathcal H=4H$ and $M=bc$ as in
Lemma~\ref{lem:aac-two-rows}. Every retained integer is still in
$[1,c]$. The restricted relations vanish by \eqref{eq:excess-array}.
Each row is pairwise coprime, the multiplicities are bounded by $k$,
the weights satisfy the same height inequalities, and the two margins
hold by division by $4H$. The general vanishing input therefore
gives $p>k$, $p\nmid bc$, annihilating $\mathcal N'_2$ at the
reduced integral point.

Extend the weights by $1/4$ on omitted coordinates. At this prime
the full certificate gives \eqref{eq:aac-membership}.
Its left side involves only the summand slots and hence is fixed
by $\Phi$. Lemma~\ref{lem:aac-specialization} puts it in
$\mathcal N'_2$. Evaluation at the reduced point gives
$\overline{bc}^{\,p^m(2\kappa+1)}=0$ as in
Lemma~\ref{lem:aac-two-rows}, contradicting $p\nmid bc$.
\end{proof}

\begin{corollary}\label{cor:thin-short}
In \eqref{eq:thin-C} one may replace $D_r$ by any integer
between zero and $D_r$. In particular for $n=\lfloor r/2\rfloor-1$
and $u=\min\{n,\lfloor(r+1)/4\rfloor\}$ one may use
\[
 1+\left\lfloor\frac{u(u+1)}{r+1}+\frac{n-u}{2}\right\rfloor
 =\frac{3r}{16}+O(1).
\]
\end{corollary}
\begin{proof}
Retain extra indices with factors one, including index 1 if necessary.
For the displayed lower bound use only $2\le e\le\lfloor r/2\rfloor$,
where $1\le(r-1)/(r-e)<2$ and hence $t_e^*=1$. The terms $\pi_e$ equal $2(e-1)/(r+1)$ for the
first $u$ indices and $1/2$ for the remaining $n-u$ indices.
Summing gives the claim. The asymptotic follows by substituting
$u=r/4+O(1)$ and $n=r/2+O(1)$.
\end{proof}

\subsection{How many coordinates can be removed?}\label{sec:density}
\begin{proposition}[Density with an absolute error]\label{prop:density}
For the count in \eqref{eq:thin-weight} define
\[
 \theta=\frac{3}{16}+\sum_{h=2}^\infty\frac{1}{h^2(h+1)^2}.
\]
For every integer $r\ge2$ one has
\[
 0.22736813<\theta=\frac{\pi^2}{3}-\frac{49}{16}<0.22736814,\qquad |D_r-\theta r|<5.
\]
\end{proposition}
\begin{proof}
Put $q_0=r-1$. At $0<z\le1$ let $h=\lfloor1/z\rfloor$ and set
\[
 f(z)=\min\{1/2,2(1/h-z)\},\qquad f(0)=0.
\]
On $(1/2,1]$ this is a plateau followed by a line of slope $-2$.
Its integral there is $(1/4)(1/2)+(1/4)(1/2)/2=3/16$.
On $(1/(h+1),1/h]$ for $h\ge2$ the width is $1/(h(h+1))$
and the right limit at the left endpoint is twice the width.
The cap is inactive and the area is the square of the width.
Thus $\int_0^1 f=\theta$. To obtain the closed form, decompose the summand as
\[
 h^{-2}+(h+1)^{-2}-2(1/h-1/(h+1)).
\]
Thus $\theta=2\sum_{h\ge1}h^{-2}-49/16$.
We recall a short proof of the series evaluation to fix the constant.
For odd $n=2m+1\ge3$, factoring $z^n-1$ over the $n$th roots of
unity with $z=e^{2ix}$ shows that
$\prod_{h=0}^{n-1}\sin(x+\pi h/n)$ is a nonzero constant times
$\sin(nx)$. Each factor is a constant times $e^{-ix}$ times a
linear factor in $z$. Differentiating the logarithmic derivative
away from zeros, cancelling $\csc^2 x$ and using
$\csc^2 x=x^{-2}+1/3+O(x^2)$ at zero gives
\[
 \sum_{h=1}^{n-1}\csc^2(\pi h/n)=(n^2-1)/3.
\]
On $(0,\pi/2)$ the inequalities $\sin x\le x\le\tan x$ follow
by differentiating. Hence $\csc^2 x-1\le x^{-2}\le\csc^2 x$.
Pairing $h$ and $n-h$ and applying these inequalities gives
\[
 \frac{\pi^2}{n^2}\left(\frac{n^2-1}{6}-m\right)
 \le\sum_{h=1}^{m}\frac1{h^2}\le\frac{\pi^2(n^2-1)}{6n^2}.
\]
Both endpoints tend to $\pi^2/6$.
For a rational check, the partial sum defining $\theta$ through $h=1000$ is strictly
between $0.227368133$ and $0.227368134$, by rational addition.
The tail is at most $\int_{1000}^{\infty} x^{-4}\,dx=1/(3\cdot10^9)$.

For completeness, total variation is the supremum of sums of absolute
successive differences over finite partitions. On each of the above
intervals, including its left endpoint with value zero, the jump and
the decline cost twice its height. Consequently
\[
 \operatorname{Var}_{[0,1]} f
 \le 2\left(\frac12+2\sum_{h=2}^{\infty}
                \left(\frac1h-\frac1{h+1}\right)\right)=3 .
\]
Indeed any finite partition away from zero can be refined by the
intervening breakpoints. The contribution at zero follows by taking
the first breakpoint down to zero since the heights tend to zero.
On each cell of width $1/q_0$ the difference between the right
endpoint value and the cell average is at most the cell variation.
Adding and using additivity over consecutive cells gives
\[
 \left|\sum_{m'=1}^{q_0}f(m'/q_0)-q_0\theta\right|\le3 .
\]
At $m'=r-e$ the value $\pi_e$ is obtained by multiplying the
uncapped height by $\alpha=(r-1)/(r+1)$ before taking the cap.
The same formula gives zero at $e=1$. For every $x\ge0$,
$\alpha\min(1/2,x)\le\min(1/2,\alpha x)\le\min(1/2,x)$.
The cumulative decrease is at most $q_0(1-\alpha)/2<1$.
Finally $D_r-\sum_e\pi_e\in(0,1]$. Combining the bounds gives
$-4-\theta<D_r-r\theta\le4-\theta$, as required.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main:deletion}]
Apply Lemma~\ref{lem:thin} to the three factors and
Proposition~\ref{prop:density} to its cardinality. Setting omitted
factors to one leaves the displayed products unchanged. This proves
Theorem~\ref{main:deletion}.
\end{proof}

\section{Explicit consequences of the reduced transfer}\label{sec:synth}
Let $\rho$ denote the loss for the power conditions and $a_*$ the
directional loss, both in units of $1/(2L)$. We use the certificate
construction of Lemma~\ref{lem:aac-hybrid} with the orders from
Lemma~\ref{lem:mesh} or Corollary~\ref{cor:alt-mesh}. Replace $1.0635$
by $a_*$ and $s^6p^{s-1}$ by $Np^{s-1}$. The extension, Hasse
derivative and elimination steps in that proof depend on the weight
through $N$ and $\kappa$ and require no further lower bound on $N$.

\subsection{A uniform choice}
\begin{theorem}\label{thm:newuniform}
Assume the transfer hypotheses of Theorem~\ref{main:height}. For each integer $j\ge10$, put
\begin{equation}\label{eq:uj}
 \rho=1.267824,\qquad
 U_*(j)=\frac{6\rho}{\log 2}j+3\log_2 j+
 \log_2(3.14\cdot10^{12}j+4.60\cdot10^{14}).
\end{equation}
Then $c<\max\{T_3(U_*(j)),R^{j/(j-1)}\}$.
In particular, one may use
$(6\rho/\log 2)j+4\log_2 j+46$.
\end{theorem}
\begin{proof}
Use row $G_{16}$ and set
\[
 L_0=(2j+1)\rho+1/3,\quad s=\lceil e^{L_0-2.70}\rceil,
 \quad r=33j^2,\quad N=30000j^2s^2,\quad
 d=\left\lfloor\frac{N(L_0-\rho)}{2L_0}\right\rfloor .
\]
The value of $L_0-2.70$ at $10$ exceeds $24$, and
$\sum_{h=0}^{24}24^h/h!>10^{10}$. Thus $s>10^{10}$. The ceiling adds
at most $\log(1+\exp(2.70-L_0))\le\exp(2.70-L_0)<10^{-10}$
to the logarithm. It follows that $L_0\le L=\log s+2.70\le L_0+10^{-10}<2.70j$
by checking $j=10$ and comparing slopes. Hence $3\mid N$,
$24sL/N<10^{-6}$ and $N(\rho-a_*)/(2L_0)>1$ with $a_*=1.064$.
Both orders follow since $1-\lambda/L$ increases with $L$ for
$\lambda>0$. In particular the certificate is available. For
\eqref{eq:excess-scalar}, after dividing by $r+1$, we use
\[
 \left(1-\frac{4j+2}{r+1}\right)(L_0-\rho)-2j\rho
 \ge\frac13-\frac{4.2(2\rho+1/30)}{33}>0.006 .
\]
Indeed $0.006N/(2L_0)>33js^2>j(12s^2+1)+2j+1$ including the floor cost.
The factor $k$ of \eqref{eq:aac-kappa} dominates $s,3r+5,r^2+1$
since $N\ge s$ and $r\ge2$.

Proposition~\ref{prop:density} gives $D_r>0.2273r-5$. We therefore have
\[
 C<210\cdot0.7727\cdot33j^2+1400\le5368.811j^2<5370j^2.
\]
The ceiling estimate gives $\log s\le 2\rho j-1.098$.
Since $2\rho/0.69314<3.659$ and $\log 2>0.69314$, we obtain
$\ell(s)\le3.66j$. Also
$\log_2(32220j^2)<2.34j$ at $10$ and thereafter by comparing
derivatives. Hence $\ell(6Cs)\le6j$. We have
$z\le2\sqrt{6j}+3\le6\sqrt{j}$ and $6\sqrt j<2^j$, giving
$\ell(z)\le j$. The estimates $\ell(2m),\ell(2s+2)\le4j$ follow
from $2m<2s+2\le4s$, and $33j^2+2<2^{2j}$ at $10$ and thereafter.
Thus $\ell(r+2)\le2j$.
Here $\ell(N+1)\le10j$ because
$2+\log_2(30000j^2)\le 2.68j$ at $10$ and its derivative is
$2/(j\log 2)<2.68$ thereafter. The binary recursion gives
\[
 b_\kappa\le14j+28js,\quad b_k\le29js,\quad b_X\le233js,\quad
 b_U\le4660js,\quad b_V\le5130Cjs^2,
\]
where $22\cdot233=5126$ and $40\cdot233<4Cs$.
In \eqref{eq:aac-j} the terms other than $4b_U$ inside the
parentheses defining $b_A$ add to at most $7+3(3.66j)+2j+4(6j)\le40j$. It follows that
\begin{align*}
 b_A&\le2+144Cj^2s^2+Cs(40j+18640js),\\
 b_M&\le 5+288Cj^2s^2+42410Cjs^2+80Cjs\\
    &\le Cs^2(290j^2+42500j),\\
 b_L&\le45100s\big(1400+600Cs^2(290j^2+42500j)+200s^2\big).
\end{align*}
For the last line we used $530(85s+94)\le45100s$. Since
$J+1=2b_L+2b_V+16b_k+34$, the contribution of $b_M$ is at most
\[
 2\cdot45100\cdot600\cdot5370\,(290j^4+42500j^3)s^3 .
\]
The remaining terms, after division by $j^3s^3$, are bounded by
\[
 \frac{126280000}{j^3s^2}+\frac{18040000}{j^3}
 +\frac{10260\cdot5370}{s}+\frac{464}{j^2s^2}
 +\frac{34}{j^3s^3}<18041 .
\]
The sum through degree twelve of the exponential series at $3.294$
is larger than $26.9$, so $s^3<e^{6\rho j}/26.9$. For the two
coefficients we have the strict comparisons
\[
 \frac{84281076000000}{26.9}<3.14\cdot10^{12},\qquad
 \frac{12351537000000000+18041}{26.9}<4.60\cdot10^{14}.
\]
This proves $J+1\le2^{U_*(j)}$. Apply Theorem~\ref{thm:thin}
and the dichotomy of Section~\ref{sec:sharper}. Finally
$3.14\cdot10^{12}+4.60\cdot10^{14}/j<2^{46}$.
\end{proof}

\subsection{An exact finite certificate}
\begin{theorem}\label{thm:finite}
For $j=42$, under the transfer hypotheses of Theorem~\ref{main:height},
\[
 c<\max\{T_3(525.495),R^{42/41}\}.
\]
The bound with $525.867$ holds using all factor coordinates.
\end{theorem}
\begin{proof}
For each row below let $s=u2^{128}$, $N=Ms^2$, $L_0=w/10^{10}$
and $d=\lfloor N(L_0-\rho)/(2L_0)\rfloor$. Here the triples $(\beta,\rho,a_*)$ in table order are
\[
 \begin{gathered}
 (2.70,1.26792,1.0635),\quad (2.754,1.26815,1.074),\\
 (2.754,1.2681471,1.074),\quad(2.754,1.2681443,1.074).
\end{gathered}
\] The first row uses
Lemma~\ref{lem:mesh}. The three other rows use Corollary~\ref{cor:alt-mesh}.
Row F is the case of zero square adjustment.
\[
\begin{array}{c|rrrr|r}
 &u&r&M&w&D_r\\ \hline
 {\rm III}&17604151&54653&112863204&1081064843961&12426\\
 F&16777212&56972&134217726&1081123712066&12954\\
 H&16777210&56928&134217726&1081123710874&12944\\
 H_{16}&16777169&56886&134217726&1081123686436&12934
\end{array}
\]
For $x>0$ put $y=(x-1)/(x+1)$ and
\[
 \mathcal L_-(x)=2\sum_{i=0}^{19}\frac{y^{2i+1}}{2i+1}
        -\frac{2|y|^{41}}{41(1-y^2)}.
\]
Integrating $2/(1-t^2)$ from $0$ to $y$ gives $\log x$.
Since $|y|<1$, the omitted absolute tail is at most
$2|y|^{41}\sum_{i\ge0}|y|^{2i}/41$. This gives $\mathcal L_-(x)\le\log x$.
For all four rows rational substitution yields
\[
 L_0\le 152\mathcal L_-(2)+\mathcal L_-(u/2^{24})+\beta\le L<110 .
\]
The last inequality follows from $s<2^{153}$ and $\log2<0.694$.
Check successively $3\mid M$, $24s\cdot110\cdot10^6<N$,
$2L_0(d+1)\le N(L_0-1.074)$ and
\[
 42(r+1)(N+12s^2+1)\le 85(r-1)d .
\]
These integer comparisons after clearing denominators give the
mesh, both local inequalities and \eqref{eq:excess-scalar}.
The size checks are those of Theorem~\ref{thm:newuniform}.
Compute $D_r$ by \eqref{eq:thin-weight} and then $J$ by
\eqref{eq:aac-j}. For each displayed integer $v$ the test is
$2^{v-1}<(J+1)^{1000}<2^v$.
\[
\begin{array}{c|rrr}
 &\text{full list}&\text{Corollary~\ref{cor:thin-short}}&
       \text{Theorem~\ref{thm:thin}}\\ \hline
 {\rm III}&526022&525722&525650\\
 F&525869&525570&525497\\
 H&525868&525569&525496\\
 H_{16}&525867&525568&525495
\end{array}
\]
For instance the last entry uses $r-D_r=43952$, $C=9230270$.
Only $C$ changes. In particular we keep $r$ in $b_k$.
The term $3\ell(r+2)+\ell(N+1)$ is smaller than $2(s-1)$ and thus
smaller than $b_\kappa+2$ in all four rows. All integer tests
are in \texttt{certify.py}. Now $2^{v/1000}>J+1$ gives the result
by \eqref{eq:aac-tower} with the real exponent $v/1000$.
\end{proof}
The rows isolate distinct savings. In particular the smaller
argument from deleting coordinates depends on the uniformity over
finite index sets. The full-list column avoids this use of
specialization. None of these calculations asserts optimality.

\subsection{Comparison at a fixed radical deficit}\label{sec:comparison}
Write $u_j=(6\cdot1.267824/\log 2)j+4\log_2 j+46$.
At the same radical
exponent $j/(j-1)$ the published statement uses $n=j-2$ and gives
a product with tower argument $12j+66$. The difference
$12j+66-u_j$ is positive at $j=10$ and increasing thereafter
since $12-6\cdot1.267824/\log 2-4/(j\log 2)>0$.
The following table distinguishes that product comparison from a
bound on $c$ alone.
\begin{center}
\small
\begin{tabular}{@{}p{.52\linewidth}l@{}}
\toprule
Input or deduction at $j=42$ & Conclusion\\
\midrule
Public statement, $n=40$ & $c\le T_3(570)R^{42/41}$\\
Public statement, $n=41$, deficit $\ge1/42$ & $c\le T_3(582)^{1764}<T_3(583)$\\
Intermediate exponent, same deficit & $c<T_3(562.21)$\\
Original parameters, explicit cost & $c<T_3(557.78)$\\
Reflected form, same deficit & $c<T_3(528)$\\
Smaller weight, same deficit & $c<T_3(526.6)$\\
Excess charge and sixteen pairs & $c<T_3(525.867)$\\
Also deleting factor coordinates & $c<T_3(525.495)$\\
\bottomrule
\end{tabular}
\end{center}
After the first row assume $R\le c^{41/42}$. Only the first two rows follow from the public target alone.
The next two are our numerical extractions from its intermediate
proof. For row two use Section~\ref{sec:aac-extract} and
$T_2(583)=T_2(582)^2$ with $1764<T_2(582)$. For the third use $E_{42}$ of Proposition~\ref{prop:aac-before}
and $(E_{42}+1)^{100}<2^{56221}$. For the fourth use
$s=2^{163}+1$, $r=600\cdot42$, $N=40s^2(20(2\cdot163+5)+77)$
from \cite[\texttt{M09223}, lines 24--31]{AACcode} in
\eqref{eq:aac-j}. This gives $(J+1)^{100}<2^{55778}$.
These integer comparisons are implemented in
\texttt{aac\_independent.py}. The remaining rows use
Theorem~\ref{thm:aac-hybrid}, Corollary~\ref{cor:526}
and Theorem~\ref{thm:finite}.
These bounds concern upper thresholds and give no lower bound
on the smallest possible argument.

\section{Small deficits and rational points on diagonal curves}\label{sec:curves}
\subsection{Additional finite thresholds}
For $j\ge2$ an integer, an admissible argument $U(j)$ means
$c<\max\{T_3(U(j)),R^{j/(j-1)}\}$ for all positive coprime
summands, under the stated arithmetic and local inputs. The next
table uses $\rho=1.2681443$, $\beta=2.754$, $a_*=1.074$.
\begin{proposition}\label{prop:small}
Under the transfer hypotheses of Theorem~\ref{main:height},
the following arguments are admissible.
\[
\begin{array}{c|rrrrrrrr}
 j&2&3&4&5&6&7&8&9\\\hline
 U(j)&106&107&108&112&123&135&147&158\\[2pt]
 j&10&12&20&31&42&50&100\\\hline
 U(j)&169&191&281&404&525.495&615&1167
\end{array}
\]
\end{proposition}
\begin{proof}
Theorem~\ref{thm:finite} covers $42$. For $2\le j\le9$ set
\[
\begin{array}{c|rrrrrrrr}
j&2&3&4&5&6&7&8&9\\\hline
r&18&34&82&950&1152&1568&2048&2592\\
s&10^5&10^5&10^5&10^5&1307429&16433919&206833311&2605353171
\end{array}
\]
and take $N=3s^6$. This uses the larger weight in
Proposition~\ref{prop:alt-square} directly. In particular the proof
of the certificate uses the length floor $s\ge10^5$ in the
local input. The purely algebraic steps following construction of
the form need only $m=s-1\ge1$ and the displayed order gaps.
For the other entries take $r=32j^2$, $M=120000j^2$ and $N=Ms^2$.
For every positive integer $x$ put $b_x=\ell(x)-1$ and
$\mathcal L(x)=b_x\,\mathcal L_-(2)+\mathcal L_-(x/2^{b_x})+\beta$, with $\mathcal L_-$ from
Theorem~\ref{thm:finite}. To specify the larger $s$ exactly, start
with endpoints $99999$ and $2^{5j+40}$. Set $a'=(2j+1)(r-1)/(r+1)$.
At each integer midpoint $x$ rounded down, replace the upper
endpoint by $x$ if $\mathcal L(x)\ge a'\rho/(a'-2j(1+13/M))$,
and the lower endpoint by $x$ otherwise. Stop when the endpoints
are consecutive and take the upper endpoint for $s$. This only
specifies a witness.

In every case take $L_0=\mathcal L(s)\le\log s+\beta$ and
$d=\lfloor N(L_0-\rho)/(2L_0)\rfloor$. For $j\ge10$ check
$s\ge10^{10}$, $24s(\ell(s)+3)10^6<N$ and $3\mid N$.
For both groups the exact comparisons in \texttt{examples.py} are
\[
 1\le d,\qquad 2L_0(d+1)\le N(L_0-1.074),\qquad
 j(r+1)(N+12s^2+1)\le(2j+1)(r-1)d .
\]
With $C$ from \eqref{eq:thin-C}, substitution in \eqref{eq:aac-j}
gives $\ell(J)=U(j)$ for the integer entries. Thus the argument
of Theorem~\ref{thm:finite} applies.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main:height}]
For $j\ge10$, \eqref{eq:uj} is the asserted $U_*(j)$.
Theorem~\ref{thm:finite} gives the two choices at $42$ and
Proposition~\ref{prop:small} gives the other individual arguments.
These are precisely the three assertions of Theorem~\ref{main:height}.
\end{proof}

\subsection{Using the maximum in place of an additive height constant}
We adapt the radical count of Elkies \cite[pp.~101--102]{Elkies}
and Darmon--Granville \cite[Section~5.2]{DG}. The explicit curve
inequality and the example in \cite[Theorems~1.1--1.2,
Propositions~7.1 and~8.9]{Explicit} motivate the following
rational application. We use no number-field height transfer.
Let $A,B$ be nonzero rational numbers and $n_1,n_2\ge2$ integers.
Put $n_3=\operatorname{lcm}(n_1,n_2)$ and
$\sigma=1/n_1+1/n_2+1/n_3$. For every prime $p$ use
$a_p=v_p(A)$ and $b_p=v_p(B)$, with the valuation of a quotient
defined by subtraction. Define up to three residues $d_{p,i}$
by the following table, taking the least \emph{positive}
representative modulo $n_i$. Omit a row when the indicated
condition fails or the congruences have no solution.
\[
\begin{array}{c|l|l}
 i&\text{condition}&\text{congruences for }d_{p,i}\\ \hline
 1&n_2\mid b_p&d_{p,1}\equiv a_p\pmod {n_1}\\
 2&n_1\mid a_p&d_{p,2}\equiv b_p\pmod {n_2}\\
 3&\text{compatibility}&d_{p,3}\equiv-a_p\pmod {n_1},\
                         d_{p,3}\equiv-b_p\pmod {n_2}
\end{array}
\]
Set $\omega_p=\max(\{0\}\cup\{1-d_{p,i}/n_i:\ i\text{ retained}\})$
and $\mathcal E=\sum_p\omega_p\log p$. Whenever both valuations
are divisible by their respective moduli, every retained residue
equals the full modulus. Thus the sum is finite and unchanged by
multiplying $A$ or $B$ by a rational power of the corresponding
integer exponent.

\begin{theorem}\label{thm:curve}
Let $x,y\in\mathbb Q^\times$ satisfy $Ax^{n_1}+By^{n_2}=1$.
Write $Ax^{n_1}=u/w$ in lowest terms with $w>0$, $v=w-u$,
and $C_{\max}=\max\{|u|,|v|,w\}$. Then
\[
 \log\operatorname{rad}(|uvw|)\le\sigma\log C_{\max}+\mathcal E .
\]
For any admissible argument $U(j)$, if $\sigma<1-1/j$ then
\[
 C_{\max}<\max\left\{T_3(U(j)),
             \exp\left(\frac{\mathcal E}{1-1/j-\sigma}\right)\right\}.
\]
If $\mathcal E=0$ and $\sigma\le1-1/j$, then $C_{\max}<T_3(U(j))$.
\end{theorem}
\begin{proof}
Since $\gcd(u,w)=1$ and $v=w-u$, the three absolute values
are pairwise coprime. For $p$ dividing $u$, the valuations of
$u/w$ and $v/w$ are $v_p(u)$ and zero respectively. They agree
modulo $n_1,n_2$ with $a_p,b_p$. Hence the first row is retained
and $v_p(u)\ge d_{p,1}$. For $p\mid v$ the second row applies for
the same reason with the two valuations exchanged. For $p\mid w$
both valuations are $-v_p(w)$. Their simultaneous congruences
give the third row and $v_p(w)\ge d_{p,3}$, since two solutions
differ by a multiple of $n_3$. Therefore for every prime of the
product, with $z_i$ the unique divisible entry of $(|u|,|v|,w)$,
\[
 1\le v_p(z_i)/n_i+\omega_p .
\]
Multiply by $\log p$ and sum. The valuation part becomes
$\sum_i(\log z_i)/n_i\le\sigma\log C_{\max}$. The remaining part is
at most $\mathcal E$.
Exactly one of the positive entries is the sum of the other two,
since $u+v=w$ and none vanishes. Its value is $C_{\max}$. If $C_{\max}$
is at least the tower, the strict maximum bound forces
$(1-1/j)\log C_{\max}<\sigma\log C_{\max}+\mathcal E$.
Rearrange in the strict-slope case. At the endpoint with
$\mathcal E=0$ this inequality is impossible.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{main:curve}]
Every $\omega_p$ belongs to $[0,1]$ and is zero off $\mathcal S$.
Consequently $0\le\mathcal E\le E_0$. At strict slope, the exponential
is increasing in $\mathcal E$. At equality $E_0=0$ forces
$\mathcal E=0$. The two cases of Theorem~\ref{thm:curve}
prove Corollary~\ref{main:curve}.
\end{proof}

For example, on $y^2=x^5-1$ take $(A,B)=(1,-1)$ and
$(n_1,n_2,n_3)=(5,2,10)$. The radical slope is $4/5$
with zero remainder, so $j=5$ suffices and $C_{\max}<T_3(112)$.
In fact if $x=a'/b'$ in lowest terms with $b'>0$ and $y\ne0$,
then $x>1$ and $C_{\max}=(a')^5$. This uses the maximum of the three
entries, which avoids the additive cost of comparing two different
heights. Its use here illustrates the endpoint argument. We make
no claim of a competitive classification of points on this curve.

\section{Scope and open questions}
The density in Theorem~\ref{main:deletion} is that of the particular
rounding rule. Deleting a larger proportion while preserving the
weighted score remains a separate optimization problem. The application
to diagonal curves is restricted to rational points. Our length
grows exponentially with $j$. Polynomial length for arbitrary
multiplicities remains open in this method. A formal proof of the
modified transfer would have to connect the new order estimates, the
valuation assignment and the specialization of the null spaces to the
arithmetic input.

\section{Code and reproducibility}
The accompanying software and the four manuscript sources are
collected in \cite{WittDeposit}, version 3.0.0,
\href{https://doi.org/10.5281/zenodo.25311007}{doi:10.5281/zenodo.25311007}.
Run
\path{height/replay.py} with Python and assertions enabled.
The top-level instructions specify the dependencies and expected
outputs. The formulas in this article specify the checks independently
of the software.

\begin{itemize}[leftmargin=*,itemsep=3pt]
\item \path{extension/reinstated.py} checks the two exact slack constants in Corollary~\ref{cor:asym}.
\item The reflection scripts check the exponential estimates, the
finite length corrections and the sixteen reflected pairs.
The separate \path{height/rounded_margins.py} adds the rounded
table entries using the indicated signs. In units of $10^{-9}$ it
gives lower margins $1975$ and $1621$ for $\mathrm G_{16}$ and
$\mathrm H_{16}$, respectively.
\item \texttt{uniform.py} checks the constants of the uniform estimate.
The file \path{extension/density.py} checks the rational interval for
the density and a finite grid of valuation inequalities. The CPU and GPU runs agreed on
$67{,}207{,}168$ cases, including $1{,}549{,}430$ equalities.
\item \texttt{certify.py} and \texttt{examples.py} test the witnesses
of Theorem~\ref{thm:finite} and Proposition~\ref{prop:small}.
Binary endpoints are verified by integer powers.
\item The optional \texttt{grid.py} search evaluated four grids
of $2{,}287{,}561$ candidates each on an NVIDIA GeForce RTX 3050
6GB Laptop GPU with CuPy 14.2.0. Floating point arithmetic selected
witnesses. The certificates use the printed integer parameters.
\end{itemize}
The code does not compile the external Lean sources or prove the
transfer hypotheses. The revision used for the mathematical statements
is identified in \cite{AACcode}.

\subsection*{Provenance}
ChatGPT and Codex assisted substantially with the mathematics,
source comparison, drafting, editing and generation of the verification
programs. Automated reviews included separate derivations of scalar
bounds and numerical replays. No claim of complete human verification
or formal certification of this manuscript is made.

\end{document}